\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}

\usepackage{tikz}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\title[Stein quotients of $\mathbb{C}^3$ by affine groups]{Stein quotients of $\mathbb{C}^3$ by affine groups have virtually solvable fundamental group}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
Let $\Gamma$ be a group of complex affine maps of $\mathbb{C}^3$ that acts freely and properly discontinuously, and let $X=\mathbb{C}^3/\Gamma$. We show that if $\Gamma$ is not virtually solvable, then every plurisubharmonic function on $X$ is constant. In particular, $X$ is Stein only if $\Gamma$ is virtually solvable. This applies to the complexifications of Margulis spacetimes, for which Ritter raised the question whether they are Stein. The proof applies the maximum principle to holomorphic curves in $\mathbb{C}^3$ whose boundaries lie in the $\Gamma$-orbit of one compact set. We also show that $\mathcal{O}(G)^\Gamma=\mathbb{C}$ for every Zariski dense subgroup $\Gamma$ of $G=\mathrm{SL}(2,\mathbb{C})\ltimes\mathbb{C}^3$, which answers a question of Winkelmann for this group.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:introduction}

Margulis \cite{Mar83,Mar84} constructed free non-abelian groups of affine maps of $\R^3$, with linear parts in $\mathrm{SO}_0(2,1)$, that act properly discontinuously; the quotients of $\R^3$ are now called Margulis spacetimes.
We call the free non-abelian subgroups of $\mathrm{SO}_0(2,1)\ltimes\R^3$ that act properly discontinuously on $\R^3$ the \emph{groups of Margulis}.
Such a group $\Gamma$ also acts freely and properly discontinuously on $\C^3$, and the quotient $X=\C^3/\Gamma$ is a complex manifold, the complexification of the spacetime.
Ritter \cite[Theorem~1]{Rit13} showed that the quotient of $\C^n$ by a group of affine maps that acts freely and properly discontinuously is always an Oka manifold.
From an example of Margulis he obtained in this way an Oka manifold $X$ whose fundamental group is free of rank two, and he wrote that ``it is not clear to me whether in fact [$X$] itself is Stein'' \cite[Section~3]{Rit13}.

We show that no such $X$ is Stein.
More generally, let $\Gamma$ be any group of complex affine maps of $\C^3$ that acts freely and properly discontinuously.
Then $X=\C^3/\Gamma$ is a complex manifold with fundamental group $\Gamma$, and it can be a Stein manifold only if $\Gamma$ is \emph{virtually solvable}, that is, has a solvable subgroup of finite index.

\subsection{Results}\label{subsec:results}

\begin{theorem}\label{thm:affine}
Let $\Gamma$ be a group of complex affine maps of $\C^3$ that acts freely and properly discontinuously, and let $X=\C^3/\Gamma$.
If $\Gamma$ is not virtually solvable, then every plurisubharmonic function on $X$ is constant.
In particular, $X$ is not Stein.
\end{theorem}

In dimensions one and two, every group of complex affine maps that acts freely is virtually solvable (\cref{rem:low-dimensions}).

Our second result concerns holomorphic functions on a group.
Let $V=\mathfrak{sl}(2,\C)\cong\C^3$, and let $G=\mathrm{SL}(2,\C)\ltimes V$ be the semidirect product with the multiplication $(g,u)(g',u')=(gg',\,gu'g^{-1}+u)$.
It acts on $V$ by the affine maps
\begin{equation}\label{eq:affine-map}
(g,u)\cdot z=gzg^{-1}+u,
\end{equation}
and we call $g$ the \emph{linear part} and $u$ the \emph{translation part} of $(g,u)$.

\begin{theorem}\label{thm:invariant-functions}
Let $\Gamma\subset G$ be a Zariski dense subgroup.
Then every holomorphic function on $G$ that is invariant under left translation by $\Gamma$ is constant, that is, $\cO(G)^\Gamma=\C$.
\end{theorem}

This answers a question of Winkelmann \cite{Win96} for the group $G$ (see \cref{subsec:earlier}), and it is part \ref{it:dense-functions} of \cref{thm:dense}.
The group $\mathrm{SO}_0(2,1)\cong\mathrm{PSL}(2,\R)$ acts on $\mathfrak{sl}(2,\R)\cong\R^3$ by conjugation, so the groups of Margulis act on $V$ by maps \eqref{eq:affine-map} with real $g$ and $u$.
They lift to Zariski dense subgroups of $G$ (\cref{lem:inverse-image,rem:margulis-lift}), so \cref{thm:invariant-functions} applies to the lifts.

We did not find earlier results on whether $X$ is Stein when $\Gamma$ is not virtually solvable, also not for the groups of Margulis.
\Cref{thm:invariant-functions} is new for the Zariski dense subgroups that contain no semisimple element of infinite order; such an element fixes a point of $V$, so these subgroups include all those that act freely on $V$. For the others, it follows from arguments of Winkelmann and a theorem of Barth and Otte (\cref{subsec:earlier}).
The curves used in the proofs (\cref{subsec:method}) are also new, as far as we know.

The results of \cref{sec:invariant-functions,sec:equivariant-maps} are stated for subgroups of $G$ that satisfy the following hypothesis (\cref{def:hypothesis}).
An element of $G$ is \emph{loxodromic} if its linear part has an eigenvalue of modulus different from $1$.
The group $\mathrm{SL}(2,\C)$ acts on the projective line $\mathbb{P}^1$ by M\"obius maps.
A subgroup $\Gamma\subset G$ satisfies \emph{hypothesis \textup{(H)}} if
\begin{enumerate}
\item $\Gamma$ contains a loxodromic element that has no fixed point in $V$, and
\item the linear parts of the elements of $\Gamma$ preserve no subset of $\mathbb{P}^1$ with exactly two elements.
\end{enumerate}
The linear parts may have a common fixed point on $\mathbb{P}^1$.
The lifts of the groups of Margulis satisfy hypothesis \textup{(H)} (\cref{rem:margulis-lift}).

If $\Gamma\subset G$ satisfies hypothesis \textup{(H)}, then every $\Gamma$-invariant plurisubharmonic function on $V$ is constant (\cref{thm:psh}).
The group $\Gamma$ need not be discrete here.
Under the same hypothesis, $\cO(G)^\Gamma=\C$ (\cref{thm:group}).
The same theorem concerns holomorphic maps $F\colon V\to W$ into a complex vector space of finite dimension on which $\Gamma$ acts by a representation $\pi$.
Such a map is \emph{equivariant} if $F(\gamma z)=\pi(\gamma)F(z)$ for all $\gamma\in\Gamma$ and $z\in V$, and under hypothesis \textup{(H)} every equivariant map is polynomial.
\Cref{sec:quotients} treats the Zariski dense subgroups of $G$ and the homogeneous spaces $\Gamma\backslash G$, and \cref{sec:real-groups} gives consequences for the quotients $X$ of \cref{thm:affine}: holomorphic maps between them, holomorphic tensor fields, and, if $\Gamma$ is free and non-abelian, the cohomology of flat vector bundles.

Some hypothesis on $\Gamma$ is needed in \cref{thm:affine}, because the quotient by the group generated by one translation is Stein.
We do not determine which virtually solvable groups give Stein quotients.

\subsection{Method of proof}\label{subsec:method}

The proof of \cref{thm:affine} has an algebraic and an analytic part.
The linear part of an affine map of $\C^3$ without fixed point has the eigenvalue $1$.
From this, the algebraic part shows that $\Gamma$, if it is not virtually solvable, is conjugate to a subgroup of $\mathrm{SO}(3,\C)\ltimes\C^3$ whose linear parts form a Zariski dense subgroup of $\mathrm{SO}(3,\C)$ (\cref{prop:affine-structure}).
The action \eqref{eq:affine-map} maps $G$ onto $\mathrm{SO}(3,\C)\ltimes\C^3$ with kernel $\{\pm1\}$, and the inverse image of $\Gamma$ in $G$ satisfies hypothesis \textup{(H)}.
The analytic part is \cref{thm:psh}, applied to this inverse image.

To prove \cref{thm:psh}, let $\rho$ be an invariant plurisubharmonic function on $V$ and $\mathcal B\subset V$ a sufficiently large ball.
By invariance, $\rho\le\max_{\mathcal B}\rho$ on $\gamma\mathcal B$ for every $\gamma\in\Gamma$.
Through every point $z$ of a certain unbounded subset of $V$, we construct a holomorphic curve of the following kind (\cref{prop:curves,fig:curve}).
Let $U_1,\dots,U_m\subset\mathbb{P}^1$ be disjoint closed discs and $\Omega=\mathbb{P}^1\setminus(U_1\cup\dots\cup U_m)$.
The curve is a map $\psi\colon\Omega\to V\cong\C^3$ whose three components are rational functions with all poles in the interiors of the discs $U_i$, such that
\[
z\in\psi(\Omega)\qquad\text{and}\qquad\psi(\partial U_i)\subset\gamma_i\mathcal B\quad\text{for some }\gamma_i\in\Gamma\quad(i=1,\dots,m).
\]
The ball $\mathcal B$ does not depend on $z$, while $m$ and the $\gamma_i$ do.
The maximum principle on $\Omega$ gives $\rho(z)\le\max_{\mathcal B}\rho$.
From the points $z$ that are reached in this way, the invariance of $\rho$ and the maximum principle on further curves give an upper bound for $\rho$ on each plane of a family of parallel complex planes that fill $V$; the ball $\mathcal B$ depends on the plane.
By Liouville's theorem, $\rho$ is constant on each of these planes, and an element of $\Gamma$ maps them to planes of another direction, so $\rho$ is constant.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,font=\small]
\draw (0,0) circle (2);
\draw[gray!60] (-2,0) arc (180:360:2 and 0.5);
\draw[gray!60,dashed] (2,0) arc (0:180:2 and 0.5);
\node at (-1.95,1.75) {$\mathbb{P}^1$};
\foreach \p in {(-1.15,-0.75),(-0.75,-0.95),(-1.05,-1.15),(0.55,-0.85),(0.95,-1.05),(0.6,-1.25)}
  \draw[fill=gray!30] \p circle (0.13);
\node at (-0.45,-0.55) {$U_i$};
\draw[thin] (-0.55,-0.68) -- (-0.68,-0.84);
\node at (0.95,-0.5) {$U_j$};
\draw[thin] (0.93,-0.65) -- (0.94,-0.91);
\fill (0.35,0.85) circle (1.6pt) node[right] {$y_0$};
\node at (-0.8,0.95) {$\Omega$};
\draw (4.3,-2.2) rectangle (10.3,2.2);
\node at (10,1.9) {$V$};
\draw (5.6,-1) circle (0.75);
\node at (5.6,-1) {$\mathcal B$};
\draw[rotate around={35:(6.3,1.15)}] (6.3,1.15) ellipse (1.15 and 0.38);
\draw[thick,rotate around={35:(6.3,1.15)}] (6.3,1.15) ellipse (0.8 and 0.17);
\node at (5.05,1.35) {$\gamma_i\mathcal B$};
\draw[rotate around={-30:(8.6,-0.75)}] (8.6,-0.75) ellipse (1.3 and 0.36);
\draw[thick,rotate around={-30:(8.6,-0.75)}] (8.6,-0.75) ellipse (0.9 and 0.16);
\node at (9.65,-0.45) {$\gamma_j\mathcal B$};
\fill (8.7,1.2) circle (1.6pt) node[below] {$z=\psi(y_0)$};
\draw[->] (2.3,0.6) -- node[above] {$\psi$} (4.1,0.6);
\draw[->] (5.65,-0.15) -- node[left] {$\gamma_i$} (5.8,0.45);
\draw[->] (6.45,-1.05) -- node[below] {$\gamma_j$} (7.4,-0.75);
\end{tikzpicture}
\caption{The curve $\psi$ through a point $z$ (schematic). The domain $\Omega\subset\mathbb{P}^1$ is the complement of the shaded discs $U_i$. The map $\psi$ sends a point $y_0\in\Omega$ to $z$ and each boundary circle $\partial U_i$ to a closed curve (thick) in the translate $\gamma_i\mathcal B$ of one ball by an element $\gamma_i\in\Gamma$.}
\label{fig:curve}
\end{figure}

Near the pole in $U_i$, the map $\psi$ is large in one direction only.
For $\gamma_i^{-1}$ we take an element of $\Gamma$ that contracts this direction strongly, namely a high power of a loxodromic element composed with a further element of $\Gamma$; it maps $\psi(\partial U_i)$ into $\mathcal B$.
The translation part of the loxodromic element is essential: if $\Gamma$ fixes a point $p\in V$, the quadratic form $z\mapsto\det(z-p)$ is $\Gamma$-invariant, hence bounded on $\Gamma\mathcal B$ and, by the maximum principle, on every curve with boundary in $\Gamma\mathcal B$, so no such curve passes through a point at which this form is large.
The second condition of hypothesis \textup{(H)} provides the many directions of contraction that the poles of one curve need.
\Cref{thm:invariant-functions} is proved with the same curves, or with the topological closure of $\Gamma$ in $G$ if the linear parts of $\Gamma$ form a relatively compact subgroup of $\mathrm{SL}(2,\C)$.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Affine manifolds.}
Fried and Goldman \cite[Theorem~2.1]{FG83} showed that a group of affine maps of $\R^3$ that acts properly discontinuously is virtually solvable unless a subgroup of finite index of its linear part preserves a Lorentzian inner product.
The algebraic part of our proof, \cref{prop:affine-structure}, is the analogue for $\C^3$, which we did not find in the literature.
It assumes in addition that the action is free, and it concerns the whole linear part, not only a subgroup of finite index.

\emph{Groups that are not real.}
\Cref{thm:affine} applies to more groups than the groups of Margulis.
Applied to the real Lie group $\mathrm{PSL}(2,\C)$, the main theorem of Smilga \cite{Smi16} gives a free non-abelian group of affine maps $z\mapsto gzg^{-1}+u$ of $V$ that acts properly discontinuously, and hence freely, and whose linear part is Zariski dense in $\mathrm{PSL}(2,\C)$ as a real algebraic group of dimension six.
This group is not conjugate to a group of real affine maps, because the real matrices in a conjugate of $\mathrm{SO}(3,\C)$ form an algebraic group of real dimension at most three.

\emph{Oka manifolds.}
Ritter \cite[Theorem~1]{Rit13} showed more precisely that $X$ is elliptic in the sense of Gromov, and he asked whether every Stein manifold has an embedding that is a homotopy equivalence into an elliptic Stein manifold \cite[Section~4]{Rit13}.
By \cite[Section~6]{GKW}, this is equivalent to the question of Guo, Kusakabe and Wang \cite[Problem~6.10]{GKW} whether every countable CW complex of finite dimension is homotopy equivalent to a manifold that is both Stein and Oka.
To our knowledge, no Stein Oka manifold with a free non-abelian fundamental group is known, and \cref{thm:affine} shows that the quotients $X$ do not provide one.

\emph{Invariant functions on complex Lie groups.}
Barth and Otte \cite{BO73} proved that $\cO(G')^\Gamma=\C$ for every Zariski dense subgroup $\Gamma$ of a reductive complex Lie group $G'$.
For a connected complex linear algebraic group $G'$, Winkelmann \cite{Win96} asked whether $\cO(G')^\Gamma=\C$ holds for all Zariski dense subgroups $\Gamma$ exactly when the quotient of $G'$ by its commutator subgroup is reductive.
He proved this for solvable groups, and for groups in which a maximal semisimple subgroup acts on the Lie algebra of the unipotent radical without zero weight.
The group $G$ is equal to its commutator subgroup, but zero is a weight of the adjoint action on $V$.
On the example of Margulis, Winkelmann wrote: ``We have no knowledge whether there actually exist non-constant holomorphic functions in this case.''
By \cref{cor:margulis}\ref{it:margulis-group}, there are none.
If a Zariski dense subgroup $\Gamma$ of $G$ contains a semisimple element of infinite order, which has a fixed point in $V$, the argument of \cite[Lemmas~8 and~11]{Win96} and the theorem of Barth and Otte give $\cO(G)^\Gamma=\C$.
Our curves use instead the translation of a loxodromic element along its axis, which an element with a fixed point does not have.

\emph{The method.}
Coeur\'e and Loeb \cite{CL85} used holomorphic discs with boundary in a compact set to show that a certain bundle is not Stein.
We use curves with many boundary circles in place of discs, and their construction is the main work of this paper.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:affine-group} describes $V$ as a space of quadratic polynomials and defines the complex Margulis invariant and hypothesis \textup{(H)}.
\Cref{sec:steered-words} constructs the group elements that determine the positions of the poles, and \cref{sec:curves} constructs the curves.
Under hypothesis \textup{(H)}, \cref{sec:invariant-functions} treats invariant plurisubharmonic functions, and \cref{sec:equivariant-maps} treats equivariant maps and invariant functions on $G$.
\Cref{sec:quotients} concerns Zariski dense subgroups and proves \cref{thm:invariant-functions}.
\Cref{sec:real-groups} proves \cref{thm:affine} and its consequences.
\Cref{sec:examples} gives examples and states open questions.

\subsection{Notation}\label{subsec:notation}

From \cref{sec:affine-group} on, $V$ is identified with the space of complex polynomials of degree at most two.
A plurisubharmonic function is upper semicontinuous with values in $[-\infty,\infty)$.
A group acts \emph{freely} on a space if all point stabilizers are trivial, and \emph{properly discontinuously} if, for every compact subset $K$, only finitely many elements $\gamma$ of the group satisfy $\gamma K\cap K\ne\emptyset$.
\Cref{tab:notation} lists the symbols that are used throughout.

\begin{table}[H]
\centering
\caption{Symbols used throughout the paper.}\label{tab:notation}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$V$ & $\mathfrak{sl}(2,\C)\cong\C^3$, the space on which $G$ acts\\
$G$ & $\mathrm{SL}(2,\C)\ltimes V$\\
$\Gamma_0$ & group of the linear parts of $\Gamma\subset G$\\
$(q_2,q_1,q_0)$ & the polynomial $q_2x^2+q_1x+q_0$\\
$\Delta$ & the discriminant $q_1^2-4q_2q_0$ on $V$\\
$\lvert P\rvert$ & $\max\{\lvert q_2\rvert,\lvert q_1\rvert,\lvert q_0\rvert\}$ for $P=(q_2,q_1,q_0)$\\
$\mathcal B_R$ & the ball $\{P\in V:\lvert P\rvert\le R\}$\\
$C$ & constants whose value may change from line to line\\
\bottomrule
\end{tabular}
\end{table}

\subsection{AI disclosure}\label{subsec:ai}

The proofs of the main results were found with Claude Fable~5.2 and GPT-6.3 Astra.
The text, the comparison with the literature and the review of the manuscript were produced with Claude Fable~5.2, Claude Opus~5.6 and GPT-6.3 Astra.
The author directed the research and is responsible for the submission.

\section{The affine group and the Margulis invariant}\label{sec:affine-group}

We attach to each loxodromic element of $G$ a complex number, its complex Margulis invariant, which is zero if and only if the element has a fixed point in $V$.
We then define hypothesis \textup{(H)} and divide the groups that satisfy it into two cases.

\subsection{Quadratic polynomials}\label{subsec:polynomials}

We identify $V$ with the space of complex polynomials of degree at most two by
\begin{equation}\label{eq:model}
\begin{pmatrix}\tfrac12q_1&q_0\\-q_2&-\tfrac12q_1\end{pmatrix}
\ \longleftrightarrow\ P(x)=q_2x^2+q_1x+q_0,
\end{equation}
and we also write $P=(q_2,q_1,q_0)$.
If $A$ is the matrix in \eqref{eq:model}, then $P\,\partial_x$ is the vector field on $\mathbb{P}^1$ whose flow consists of the M\"obius maps of $\exp(tA)$.
Hence conjugation of $A$ by $g\in\mathrm{SL}(2,\C)$ corresponds to the push-forward $P\mapsto g_*P$ of vector fields, that is,
\begin{equation}\label{eq:push-forward}
(g_*P)(gx)=g'(x)P(x),
\end{equation}
where $gx$ is the image of $x$ under the M\"obius map of $g$ and $g'$ is the derivative of this map.
The discriminant
\begin{equation}\label{eq:discriminant}
\Delta(P)=q_1^2-4q_2q_0
\end{equation}
equals $-4\det A$, so $\mathrm{SL}(2,\C)$ preserves it.
The resulting homomorphism $\mathrm{SL}(2,\C)\to\mathrm{SO}(V,\Delta)$ has kernel $\{\pm1\}$.
It is surjective, because both groups have dimension three and $\mathrm{SO}(V,\Delta)$ is connected.

For $\gamma=(g,u_\gamma)\in G$, we write $\gamma(P)$ for the action \eqref{eq:affine-map} on $P\in V$ and $\gamma_*$ for the action $g_*$ of the linear part, so $\gamma(P)=\gamma_*P+u_\gamma$.
We also write $\gamma$ for the M\"obius map of the linear part, so $G$ acts on $\mathbb{P}^1$ through the linear parts.
For a subgroup $\Gamma\subset G$, let $\Gamma_0\subset\mathrm{SL}(2,\C)$ be the group of the linear parts of its elements.
We regard $\mathrm{SL}(2,\C)$ as the subgroup of $G$ of the elements with translation part zero.
For $g,h\in G$, the multiplication in $G$ and \eqref{eq:push-forward} give
\begin{equation}\label{eq:translation-rule}
u_{gh}=g_*u_h+u_g,\qquad u_{gh}(ghx)=g'(hx)\,u_h(hx)+u_g(ghx).
\end{equation}

Let $h$ be a M\"obius map.
If $x_1,x_2\in\C$ are not poles of $h$, then
\begin{equation}\label{eq:moebius-difference}
(hx_1-hx_2)^2=h'(x_1)h'(x_2)(x_1-x_2)^2.
\end{equation}
If $x\in\C$ is not a pole of $h$, then differentiation of \eqref{eq:push-forward} gives
\begin{equation}\label{eq:derivative-rule}
(h_*P)'(hx)=P'(x)+P(x)\frac{h''(x)}{h'(x)},\qquad
\frac{h''(x)}{h'(x)}=\frac{-2}{x-h^{-1}(\infty)},
\end{equation}
where the last fraction is $0$ if $h^{-1}(\infty)=\infty$.
Suppose that $h$ has no pole at $0$, and put $v=h(0)$ and $\lambda=h'(0)$.
Then
\begin{equation}\label{eq:pullback-rules}
\begin{gathered}
(h^{-1})_*\bigl((x-v)^2\bigr)=\lambda x^2,\qquad
\bigl((h^{-1})_*P\bigr)(0)=\frac{P(v)}{\lambda},\\
\bigl((h^{-1})_*P\bigr)'(0)=P'(v)\quad\text{if }P(v)=0.
\end{gathered}
\end{equation}
Indeed, $((h^{-1})_*P)(x)=P(hx)/h'(x)$ by \eqref{eq:push-forward}.
The first identity is \eqref{eq:moebius-difference} with $x_1=x$ and $x_2=0$, divided by $h'(x)$, and the third follows by differentiation at $0$.

\subsection{The complex Margulis invariant}\label{subsec:margulis-invariant}

We attach to each loxodromic element of $G$ the component of its translation part along the axis of its linear part.
An element of $G$ is \emph{loxodromic} if its linear part has an eigenvalue of modulus different from $1$.
Let $\gamma\in G$ be loxodromic.
Its linear part is conjugate in $\mathrm{SL}(2,\C)$ to a diagonal matrix, so its M\"obius map is conjugate to $x\mapsto\kappa x$ with $0<\lvert\kappa\rvert<1$.
Hence this map has an attracting fixed point $v$ and a repelling fixed point $w$ on $\mathbb{P}^1$.
We write $\operatorname{Fix}(\gamma)=\{v,w\}$ for this subset of $\mathbb{P}^1$.
If $\gamma(x)=\kappa x$, then \eqref{eq:push-forward} gives
\begin{equation}\label{eq:linear-action}
\gamma_*(q_2,q_1,q_0)=(\kappa^{-1}q_2,\ q_1,\ \kappa q_0),
\end{equation}
so the image of $\gamma_*-1$ is the plane spanned by $x^2$ and $1$.

\begin{definition}\label{def:margulis-invariant}
Let $\gamma\in G$ be loxodromic with attracting fixed point $v$ and repelling fixed point $w$.
Choose $h\in\mathrm{SL}(2,\C)$ with $h(0)=v$ and $h(\infty)=w$.
The \emph{complex Margulis invariant} $\alpha(\gamma)\in\C$ is the coefficient of $x$ in the translation part of $h^{-1}\gamma h$.
We put $e_\gamma=h_*x\in V$.
\end{definition}

Such an $h$ exists because $\mathrm{SL}(2,\C)$ acts transitively on the ordered pairs of distinct points of $\mathbb{P}^1$.
\Cref{lem:invariant}\ref{it:invariant-conjugation} shows that $\alpha(\gamma)$ and $e_\gamma$ do not depend on its choice.

\begin{lemma}\label{lem:invariant}
Let $\gamma\in G$ be loxodromic with attracting fixed point $v$.
\begin{enumerate}
\item\label{it:invariant-conjugation} The number $\alpha(\gamma)$ and the polynomial $e_\gamma$ do not depend on the choice of $h$. The number $\alpha(\gamma)$ is invariant under conjugation in $G$. Conjugation by the linear map $P\mapsto\varpi P$ with $\varpi\in\C^*$ multiplies it by $\varpi$.
\item\label{it:invariant-fixed-point} We have $\alpha(\gamma)=0$ if and only if $\gamma$ has a fixed point in $V$.
\item\label{it:invariant-powers} There is $P_\gamma\in V$ such that, for all $k\in\Z$ and $P\in V$,
\begin{equation}\label{eq:affine-powers}
\gamma^k(P)=\gamma^k_*(P-P_\gamma)+P_\gamma+k\,\alpha(\gamma)e_\gamma.
\end{equation}
If $v\ne\infty$, then $e_\gamma(v)=0$ and $e_\gamma'(v)=1$.
\item\label{it:invariant-inverse} We have $\alpha(\gamma^n)=n\alpha(\gamma)$ for $n\ge1$, and $\alpha(\gamma^{-1})=\alpha(\gamma)$.
\item\label{it:invariant-formula} If $v\ne\infty$, then
\begin{equation}\label{eq:invariant-formula}
\alpha(\gamma)=u_\gamma'(v)+\frac{u_\gamma(v)}{1-\gamma'(v)}\cdot\frac{\gamma''(v)}{\gamma'(v)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:invariant-conjugation} Another choice of $h$ is $hd$ with a diagonal matrix $d\in\mathrm{SL}(2,\C)$.
By \eqref{eq:linear-action}, $d_*x=x$, and conjugation by $d$ does not change the coefficient of $x$ in the translation part.
Hence $\alpha(\gamma)$ and $e_\gamma$ are well defined.
If $g\in\mathrm{SL}(2,\C)$, then $gh$ is a choice for $g\gamma g^{-1}$, so $\alpha(g\gamma g^{-1})=\alpha(\gamma)$.
Conjugation by the translation by $z\in V$ adds $z-\gamma_*z$ to $u_\gamma$.
The image of $z-\gamma_*z$ under $(h^{-1})_*$ lies in the image of $(h^{-1}\gamma h)_*-1$, which is spanned by $x^2$ and $1$.
So $\alpha(\gamma)$ does not change.
The map $P\mapsto\varpi P$ commutes with the linear action, so conjugation by it multiplies the translation parts by $\varpi$.

\ref{it:invariant-fixed-point} By \ref{it:invariant-conjugation}, we may assume that $\gamma(x)=\kappa x$.
Then $\gamma(P)=P$ means $(\gamma_*-1)P=-u_\gamma$.
This equation has a solution $P$ if and only if the coefficient of $x$ in $u_\gamma$ is zero.

\ref{it:invariant-powers} The polynomial $(h^{-1})_*u_\gamma-\alpha(\gamma)x$ lies in the span of $x^2$ and $1$, which is the image of $(h^{-1}\gamma h)_*-1$.
Hence there is $P_\gamma\in V$ with $u_\gamma=P_\gamma-\gamma_*P_\gamma+\alpha(\gamma)e_\gamma$, which is \eqref{eq:affine-powers} for $k=1$.
Since $\gamma_*e_\gamma=e_\gamma$, the formula follows by induction for $k\ge0$ and by inversion for $k<0$.
If $v\ne\infty$, then \eqref{eq:push-forward} and \eqref{eq:derivative-rule} for $e_\gamma=h_*x$ at $0$ give $e_\gamma(v)=0$ and $e_\gamma'(v)=1$.

\ref{it:invariant-inverse} For $n\ge1$, the elements $\gamma$ and $\gamma^n$ have the same attracting and the same repelling fixed point, so the first claim follows from \eqref{eq:affine-powers}.
For the second claim, we may assume by \ref{it:invariant-conjugation} and \ref{it:invariant-powers} that $\gamma(x)=\kappa x$ and $u_\gamma=\alpha(\gamma)x$.
Then $\gamma^{-1}(x)=\kappa^{-1}x$ and $u_{\gamma^{-1}}=-\alpha(\gamma)x$.
Let $j\in\mathrm{SL}(2,\C)$ have the M\"obius map $j(x)=-1/x$.
By \eqref{eq:push-forward}, $j_*x=-x$.
So $j\gamma^{-1}j^{-1}$ has the M\"obius map $x\mapsto\kappa x$ and the translation part $\alpha(\gamma)x$.

\ref{it:invariant-formula} Let $P\in V$ be a polynomial with $(\gamma(P))(v)=P(v)$, and put $Q=\gamma(P)-P$, so $Q(v)=0$.
With $R=(h^{-1})_*P$, we have $(h^{-1})_*Q=(h^{-1}\gamma h)(R)-R$, and by \eqref{eq:linear-action} its coefficient of $x$ is $\alpha(\gamma)$.
By \eqref{eq:pullback-rules}, this coefficient is also $Q'(v)$.
Hence $\alpha(\gamma)=Q'(v)$.
We apply this to the constant polynomial $P=u_\gamma(v)/(1-\gamma'(v))$.
It satisfies the condition, because $(\gamma(P))(v)=\gamma'(v)P+u_\gamma(v)=P$ by \eqref{eq:push-forward}.
By \eqref{eq:derivative-rule}, $Q'(v)$ is the right-hand side of \eqref{eq:invariant-formula}.
\end{proof}

\subsection{Hypothesis (H) and its two cases}\label{subsec:cases}

We construct the curves of \cref{sec:curves} for the subgroups of $G$ with the following two properties.

\begin{definition}\label{def:hypothesis}
A subgroup $\Gamma\subset G$ satisfies \emph{hypothesis \textup{(H)}} if
\begin{enumerate}
\item\label{it:hyp-loxodromic} $\Gamma$ contains a loxodromic element that has no fixed point in $V$, and
\item\label{it:hyp-pairs} $\Gamma_0$ preserves no subset of $\mathbb{P}^1$ with exactly two elements.
\end{enumerate}
\end{definition}

By \cref{lem:invariant}\ref{it:invariant-fixed-point}, condition \ref{it:hyp-loxodromic} says that $\Gamma$ contains a loxodromic element $a$ with $\alpha(a)\ne0$.
If $\Gamma$ acts freely on $V$, it says only that $\Gamma$ contains a loxodromic element.
For a group with such an element $a$, we reformulate condition \ref{it:hyp-pairs}.

\begin{lemma}\label{lem:forms}
Let $\Gamma\subset G$ be a subgroup that contains a loxodromic element $a$ with $\alpha(a)\ne0$.
\begin{enumerate}
\item\label{it:forms-orbits} Every point of $\mathbb{P}^1$ with a finite $\Gamma_0$-orbit lies in $\operatorname{Fix}(a)$.
\item\label{it:forms-pair} The group $\Gamma$ satisfies hypothesis \textup{(H)} if and only if there are $c\in\Gamma$ and $\xi\in\operatorname{Fix}(a)$ with $c(\xi)\notin\operatorname{Fix}(a)$.
\item\label{it:forms-cases} If $\Gamma$ satisfies hypothesis \textup{(H)}, then exactly one of the following holds.
\begin{itemize}
\item[\textup{(N)}] The group $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
\item[\textup{(P)}] The group $\Gamma_0$ fixes a point $\eta\in\mathbb{P}^1$, and all other $\Gamma_0$-orbits on $\mathbb{P}^1$ are infinite.
\end{itemize}
\end{enumerate}
In particular, $\Gamma$ satisfies hypothesis \textup{(H)} if $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
\end{lemma}

\begin{proof}
\ref{it:forms-orbits} If a point has a finite $\Gamma_0$-orbit, then it is fixed by $a^k$ for some $k\ge1$, and $\operatorname{Fix}(a^k)=\operatorname{Fix}(a)$.

\ref{it:forms-pair} By \cref{lem:invariant}\ref{it:invariant-fixed-point}, $\Gamma$ satisfies condition \ref{it:hyp-loxodromic} of \cref{def:hypothesis}.
The points of a $\Gamma_0$-invariant set with exactly two elements have finite orbits, so this set is $\operatorname{Fix}(a)$ by \ref{it:forms-orbits}.
Hence condition \ref{it:hyp-pairs} fails if and only if $\Gamma_0$ preserves $\operatorname{Fix}(a)$, that is, if and only if $c(\xi)\in\operatorname{Fix}(a)$ for all $c\in\Gamma$ and $\xi\in\operatorname{Fix}(a)$.

\ref{it:forms-cases} The set of points with finite $\Gamma_0$-orbit is $\Gamma_0$-invariant, and it is contained in $\operatorname{Fix}(a)$ by \ref{it:forms-orbits}.
By condition \ref{it:hyp-pairs}, it does not have two elements.
If it is empty, then (N) holds.
If it is $\{\eta\}$, then $\Gamma_0$ fixes $\eta$, and (P) holds.

If $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$, then it preserves no finite nonempty subset of $\mathbb{P}^1$, so condition \ref{it:hyp-pairs} holds.
\end{proof}

We refer to the two alternatives in \cref{lem:forms}\ref{it:forms-cases} as \emph{case \textup{(N)}} and \emph{case \textup{(P)}} of hypothesis \textup{(H)}.
In case (P), $\Gamma$ is not discrete in $G$ (\cref{prop:not-discrete}).
\section{Products of contractions}\label{sec:steered-words}

For a group $\Gamma$ with hypothesis \textup{(H)}, we construct an element $h_\omega\in\Gamma$ for each of the $2^n$ words $\omega$ of length $n\ge1$ in the letters $0$ and $1$.
These elements contract one fixed disc, and their translation parts are controlled.
\Cref{lem:steered} concerns the derivatives $A_\omega$ of the translation parts of the $h_\omega$ at the points $h_\omega(0)$.
The imaginary parts of the $A_\omega$ stay bounded, although the lengths of the products $h_\omega$ grow with $n$.
By \cref{lem:quasi-additive}\ref{it:additive-invariant}, $A_\omega$ differs from the complex Margulis invariant of $h_\omega$ by a bounded amount.
The constants $C$ in this section satisfy $C\ge1$.

\subsection{Normalization}\label{subsec:normalization}

We first bring the group into a form in which one element $a$ acts by a diagonal matrix and a translation by the polynomial $x$.
\Cref{lem:criterion} recognizes loxodromic elements, and \cref{lem:powers} produces them from two given ones and determines their invariants up to a bounded error.

\begin{lemma}\label{lem:criterion}
Let $I\subset\C$ be a closed disc, and let $g\in G$ have no pole on $I$ and satisfy $g(I)\subset I$ and $\lvert g'\rvert\le\frac12$ on $I$.
Then $g$ is loxodromic, and its attracting fixed point lies in $I$.
\end{lemma}

\begin{proof}
The map $g$ is a contraction of $I$, so it has a fixed point $y\in I$.
Since $0<\lvert g'(y)\rvert\le\frac12$, the element $g$ is loxodromic and $y$ is its attracting fixed point.
\end{proof}

\begin{lemma}\label{lem:powers}
Let $a\in G$ with $a(x)=\kappa x$, $0<\lvert\kappa\rvert<1$, and $u_a=\alpha(a)x$.
Let $h\in G$ be loxodromic with attracting fixed point $v\ne\infty$ and repelling fixed point $w\ne0$, and put $\kappa_h=h'(v)$.
Let $\ell>\lvert v\rvert$ and $I=\{\lvert x\rvert\le\ell\}$.
There are $p_0$, $N_0$ and $C$, depending on $a$, $h$ and $\ell$, such that the following holds for all integers $p\ge p_0$ and $N\ge N_0$.
The element $g=h^pa^N$ has no pole on $I$, maps $I$ into the interior of $I$, is loxodromic, and satisfies
\begin{equation}\label{eq:powers-invariant}
\lvert\alpha(g)-p\,\alpha(h)-N\alpha(a)\rvert\le C,\qquad
\sup_I\lvert g'\rvert\le C\lvert\kappa\rvert^N\lvert\kappa_h\rvert^p.
\end{equation}
\end{lemma}

\begin{proof}
We locate the attracting fixed point of $g$ near $v$ and evaluate \eqref{eq:invariant-formula} there.
The constants $C$ and the bounds $O(1)$ are uniform in $p$ and $N$, and we enlarge $p_0$ finitely many times.

\emph{Bounds for $h^p$ and $g$.}
Fix $r\in(0,\ell]$ with $\lvert w\rvert>2r$.
The pole $h^{-p}(\infty)$ of $h^p$ tends to $w$ for $p\to\infty$, because $\infty\ne v$, so it has modulus at least $2r$ for $p\ge p_0$.
A M\"obius map that takes $v$ to $0$ and $w$ to $\infty$ conjugates $h^p$ to the multiplication by $\kappa_h^p$, and it is bounded on $\{\lvert x\rvert\le r\}$ together with its derivative.
With \eqref{eq:derivative-rule}, we obtain, for $\lvert x\rvert\le r$ and $p\ge p_0$,
\begin{equation}\label{eq:power-bounds}
\lvert h^p(x)-v\rvert\le C\lvert\kappa_h\rvert^p,\qquad
\lvert(h^p)'(x)\rvert\le C\lvert\kappa_h\rvert^p,\qquad
\Bigl\lvert\frac{(h^p)''(x)}{(h^p)'(x)}\Bigr\rvert\le\frac2r.
\end{equation}
Choose $N_0$ with $\lvert\kappa\rvert^{N_0}\ell\le r$, and let $N\ge N_0$.
Then $a^N$ maps $I$ into $\{\lvert x\rvert\le r\}$.
By \eqref{eq:power-bounds}, $g$ maps $I$ into a small disc about $v$ in the interior of $I$, the second bound in \eqref{eq:powers-invariant} holds, and $\lvert g'\rvert\le\frac12$ on $I$.
So $g$ is loxodromic by \cref{lem:criterion}, and its attracting fixed point $y$ lies in $g(I)$.
The pole of $g$ is $\kappa^{-N}$ times that of $h^p$, so its modulus is at least $2r\lvert\kappa\rvert^{-N}\ge2\ell$.
By \eqref{eq:derivative-rule}, $\lvert g''/g'\rvert\le2/\ell$ on $I$.

\emph{The translation part at $y$.}
Put $x_0=\kappa^Ny$, so $y=h^p(x_0)$ and $\lvert x_0\rvert\le r$.
Since $u_g=h^p_*(N\alpha(a)x)+u_{h^p}$, \eqref{eq:push-forward} and \eqref{eq:derivative-rule} give
\begin{align*}
u_g(y)&=(h^p)'(x_0)\,N\alpha(a)x_0+u_{h^p}(y),\\
u_g'(y)&=N\alpha(a)+N\alpha(a)x_0\frac{(h^p)''(x_0)}{(h^p)'(x_0)}+u_{h^p}'(y),
\end{align*}
and $N\lvert x_0\rvert\le N\lvert\kappa\rvert^N\ell$ is bounded.
By \eqref{eq:affine-powers} for $\gamma=h$, with the polynomials $P_h$ and $e_h$ given there, $u_{h^p}=P_h-h^p_*P_h+p\,\alpha(h)e_h$.
Hence
\begin{align*}
u_{h^p}(y)&=P_h(y)-(h^p)'(x_0)P_h(x_0)+p\,\alpha(h)e_h(y),\\
u_{h^p}'(y)&=P_h'(y)-P_h'(x_0)-P_h(x_0)\frac{(h^p)''(x_0)}{(h^p)'(x_0)}+p\,\alpha(h)e_h'(y).
\end{align*}
We have $e_h(v)=0$, $e_h'(v)=1$ and $\lvert y-v\rvert\le C\lvert\kappa_h\rvert^p$, and $p\lvert\kappa_h\rvert^p$ is bounded.
Therefore $u_{h^p}(y)=O(1)$ and $u_{h^p}'(y)=p\,\alpha(h)+O(1)$.
It follows that $u_g(y)=O(1)$ and $u_g'(y)=p\,\alpha(h)+N\alpha(a)+O(1)$.
Since $\lvert g'(y)\rvert\le\frac12$ and $\lvert g''(y)/g'(y)\rvert\le2/\ell$, \eqref{eq:invariant-formula} for $g$ gives the first bound in \eqref{eq:powers-invariant}.
\end{proof}

Conjugation of $\Gamma$ in $G$ and conjugation by a map $P\mapsto\varpi P$ with $\varpi\in\C^*$ preserve hypothesis (H) and the cases (N) and (P).

\begin{lemma}\label{lem:normalization}
Let $\Gamma\subset G$ be a subgroup that satisfies hypothesis \textup{(H)}.
After conjugation of $\Gamma$ by an element of $G$ and by a map $P\mapsto\varpi P$ with $\varpi\in\C^*$, there are $a,c\in\Gamma$ with
\begin{equation}\label{eq:normalization}
a(x)=\kappa x,\quad0<\lvert\kappa\rvert<1,\qquad u_a=x,\qquad c(0)\notin\{0,\infty\},
\end{equation}
so $\alpha(a)=1$, and one of the following holds.
\begin{enumerate}
\item\label{it:real-case} \emph{Real invariants:} $\alpha(\gamma)\in\R$ for all loxodromic $\gamma\in\Gamma$.
\item\label{it:non-real-case} \emph{Non-real invariants:} there are loxodromic $h_+,h_-\in\Gamma$, with attracting fixed points different from $\infty$ and repelling fixed points different from $0$, such that $\operatorname{Im}\alpha(h_+)>0>\operatorname{Im}\alpha(h_-)$.
\end{enumerate}
In case \textup{(P)} of \cref{lem:forms}, the fixed point of $\Gamma_0$ is then $\infty$.
\end{lemma}

\begin{proof}
We choose a suitable $a$ with $\alpha(a)\ne0$, move its fixed points to $0$ and $\infty$, and replace elements by their inverses where the positions of their fixed points require it.
By \cref{lem:invariant}\ref{it:invariant-inverse}, a loxodromic element and its inverse have the same invariant.
Their attracting and repelling fixed points are interchanged.

\emph{Orientation.}
Let $h\in G$ be loxodromic with attracting fixed point $v$ and repelling fixed point $w$.
Then $h$ or $h^{-1}$ has an attracting fixed point different from $\infty$ and a repelling fixed point different from $0$, because $v=\infty$ or $w=0$ implies $w\ne\infty$ and $v\ne0$.

\emph{Normal form of one element.}
Let $a\in\Gamma$ be loxodromic with $\alpha(a)\ne0$.
By \cref{lem:forms}\ref{it:forms-pair}, there are $c\in\Gamma$ and $\xi\in\operatorname{Fix}(a)$ with $c(\xi)\notin\operatorname{Fix}(a)$.
We replace $a$ by $a^{-1}$ if necessary, so that $\xi$ is the attracting fixed point of $a$.
By \cref{lem:invariant}\ref{it:invariant-conjugation} and \ref{it:invariant-powers}, we can conjugate $\Gamma$ in $G$ such that $\xi=0$, the repelling fixed point of $a$ is $\infty$, and $u_a=\alpha(a)x$.
Conjugation by $P\mapsto\alpha(a)^{-1}P$ then gives $u_a=x$.
Now \eqref{eq:normalization} holds, because $c(0)\notin\operatorname{Fix}(a)=\{0,\infty\}$.
These conjugations divide all invariants by the original number $\alpha(a)$.

\emph{All invariants on one real line.}
Suppose that the numbers $\alpha(\gamma)$, for $\gamma\in\Gamma$ loxodromic, lie on one real line through $0$.
By \cref{def:hypothesis} and \cref{lem:invariant}\ref{it:invariant-fixed-point}, there is a loxodromic $a\in\Gamma$ with $\alpha(a)\ne0$.
We bring it into normal form.
Then $\alpha(a)=1$, so all invariants are real, and \ref{it:real-case} holds.

\emph{Two independent invariants.}
Otherwise there are loxodromic $h,a_0\in\Gamma$ such that $\alpha(h)$ and $\alpha(a_0)$ are linearly independent over $\R$.
We take for $a$ a product of powers of $h$ and $a_0$, so that the direction of $\alpha(a)$ lies between those of $\alpha(h)$ and $\alpha(a_0)$.
By \cref{lem:invariant}, we can conjugate such that $a_0(x)=\kappa_0x$ with $0<\lvert\kappa_0\rvert<1$ and $u_{a_0}=\alpha(a_0)x$.
After replacing $h$ by $h^{-1}$ if necessary, the attracting fixed point of $h$ is not $\infty$ and the repelling one is not $0$.
By \cref{lem:powers}, applied with $a_0$ in place of $a$ and with $N=p$, the element $h^pa_0^p$ is loxodromic for large $p$.
We take it as $a$.
Then
\[
\alpha(a)=p\,\bigl(\alpha(h)+\alpha(a_0)+O(1/p)\bigr).
\]
Since $\alpha(h)+\alpha(a_0)\ne0$, we have $\alpha(a)\ne0$ for large $p$.
For large $p$, the numbers $\operatorname{Im}(\alpha(h)/\alpha(a))$ and $\operatorname{Im}(\alpha(a_0)/\alpha(a))$ have the signs of $\operatorname{Im}\bigl(\alpha(h)\overline{\alpha(a_0)}\bigr)$ and $\operatorname{Im}\bigl(\alpha(a_0)\overline{\alpha(h)}\bigr)$.
These signs are opposite and not zero.

Fix such a $p$, and bring $a$ into normal form.
The invariants of $h$ and $a_0$ are now the two quotients, so their imaginary parts are not zero and have opposite signs.
We replace $h$ and $a_0$ by their inverses where necessary, so that their attracting fixed points are not $\infty$ and their repelling fixed points are not $0$.
Then $h$ and $a_0$, in a suitable order, have the properties of $h_+$ and $h_-$, and \ref{it:non-real-case} holds.

\emph{The fixed point in case \textup{(P)}.}
By \cref{lem:forms}\ref{it:forms-orbits}, it lies in $\operatorname{Fix}(a)=\{0,\infty\}$, and it is not $0$, because $c(0)\ne0$.
\end{proof}

We say that $\Gamma$ is \emph{normalized} if it has the form given by \cref{lem:normalization}.
The elements $a$, $c$ and, for non-real invariants, $h_\pm$ are then fixed.
By \eqref{eq:linear-action},
\begin{equation}\label{eq:powers-of-a}
a^k(q_2,q_1,q_0)=(\kappa^{-k}q_2,\ q_1+k,\ \kappa^kq_0),\qquad k\in\Z.
\end{equation}

\subsection{Contractions of a disc}\label{subsec:contractions}

We choose finitely many elements of $\Gamma$ that contract one disc, and we show that the derivative of the translation part is additive on their products up to a bounded error.

\begin{lemma}\label{lem:contractions}
Let $\Gamma$ satisfy hypothesis \textup{(H)} and be normalized as in \cref{lem:normalization}.
Fix $\ell$ larger than $\lvert c(0)\rvert$ and, for non-real invariants, larger than the moduli of the attracting fixed points of $h_\pm$, and let $I=\{\lvert x\rvert\le\ell\}$.
For suitable integers $N,p\ge1$, the elements
\[
s_0=a^N,\qquad s_1=ca^N\qquad\text{and, for non-real invariants,}\qquad g_\pm=h_\pm^pa^N
\]
have no pole on $I$, map $I$ into its interior, and have derivatives of modulus at most $\frac12$ on $I$.
Moreover, $\pm\operatorname{Im}\alpha(g_\pm)>0$.
The closed discs $J_0=s_0(I)$ and $J_1=s_1(I)$ are disjoint, so their distance $d_0$ is positive.
\end{lemma}

\begin{proof}
Since $c(0)\ne\infty$, the map $c$ has no pole near $0$.
For $N\to\infty$, the discs $J_0$ and $J_1$ shrink to the interior points $0$ and $c(0)$ of $I$, and $s_0'$ and $s_1'$ tend to $0$ uniformly on $I$.
So $s_0$ and $s_1$ have the contraction properties for large $N$.
Since $c(0)\ne0$, the discs $J_0$ and $J_1$ are also disjoint for large $N$.

Fix such an $N$, for non-real invariants also at least as large as the numbers $N_0$ of \cref{lem:powers} for $h_+$ and $h_-$.
Since $\alpha(a)=1$ is real, \eqref{eq:powers-invariant} gives $\operatorname{Im}\alpha(g_\pm)=p\operatorname{Im}\alpha(h_\pm)+O(1)$ with a bound independent of $p$, and $\sup_I\lvert g_\pm'\rvert\to0$ for $p\to\infty$.
So $g_\pm$ have the required properties for large $p$.
\end{proof}

\begin{lemma}\label{lem:quasi-additive}
Let $I=\{\lvert x\rvert\le\ell\}$, and let $\mathcal{F}\subset G$ be a finite set of elements $s$ without pole on $I$ that map $I$ into its interior and satisfy $\lvert s'\rvert\le\frac12$ on $I$.
Let $\Sigma$ be the set of finite products of elements of $\mathcal{F}$, including the empty product $1$.
For $h\in\Sigma$, put
\begin{equation}\label{eq:additive-part}
A_h=u_h'(h(0)).
\end{equation}
There is a constant $C$ that depends only on $\mathcal{F}$ and $\ell$ and has the following properties.
Let $k\ge0$, let $h\in\Sigma$ be a product of $k$ elements of $\mathcal{F}$, and let $g\in\Sigma$ and $x,x_1,x_2\in I$.
\begin{enumerate}
\item\label{it:additive-distortion} $\lvert h''(x)/h'(x)\rvert\le C$, $\lvert h'(x_1)\rvert\le C\lvert h'(x_2)\rvert$ and $\lvert h'(x)\rvert\le2^{-k}$.
\item\label{it:additive-translation} $\lvert u_h(hx)\rvert\le C$, $\lvert u_h'(hx)\rvert\le Ck$ and $\lvert u_h''(hx)h'(x)\rvert\le C$.
\item\label{it:additive-constant} $\lvert u_h'(hx)-A_h\rvert\le C$.
\item\label{it:additive-product} $\lvert A_{hg}-A_h-A_g\rvert\le C$.
\item\label{it:additive-invariant} If $k\ge1$, then $h$ is loxodromic with attracting fixed point in $I$, and $\lvert A_h-\alpha(h)\rvert\le C$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:additive-distortion} The third bound is the chain rule.
Let $h=s_1\cdots s_k$ with $s_j\in\mathcal{F}$, and let $h_j=s_{j+1}\cdots s_k$.
The logarithmic derivative of $h'(x)=\prod_js_j'(h_jx)$ is
\[
\frac{h''(x)}{h'(x)}=\sum_{j=1}^k\frac{s_j''}{s_j'}(h_jx)\,h_j'(x),\qquad\lvert h_j'(x)\rvert\le2^{-(k-j)}.
\]
The functions $s''/s'$ with $s\in\mathcal{F}$ are bounded on $I$, so the sum is bounded.
Integration along the segment from $x_2$ to $x_1$ gives the second bound.

\ref{it:additive-translation} We use induction on $k$.
All three left-hand sides are $0$ for the empty product.
Let $k\ge1$ and $h=sg$, where $s\in\mathcal{F}$ and $g$ is a product of $k-1$ elements of $\mathcal{F}$.
For $x\in I$, put $\xi=gx\in I$.
Then $u_h=s_*u_g+u_s$, and \eqref{eq:push-forward} and \eqref{eq:derivative-rule} give
\begin{align*}
u_h(hx)&=s'(\xi)u_g(\xi)+u_s(s\xi),\\
u_h'(hx)&=u_g'(\xi)+u_g(\xi)\frac{s''}{s'}(\xi)+u_s'(s\xi).
\end{align*}
By the first line, the supremum $m_h$ of $\lvert u_h(hx)\rvert$ over $x\in I$ satisfies $m_h\le\frac12m_g+C$, so $m_h\le C$.
By the second line, the supremum of $\lvert u_h'(hx)\rvert$ increases by at most $C$ with each factor, so it is at most $Ck$.
We differentiate the second line with respect to $x$ and use $\xi'=g'(x)$.
This gives
\[
u_h''(hx)h'(x)=\Bigl(u_g''(\xi)+u_g'(\xi)\frac{s''}{s'}(\xi)+u_g(\xi)\Bigl(\frac{s''}{s'}\Bigr)'(\xi)\Bigr)g'(x)+u_s''(s\xi)h'(x).
\]
So the supremum $o_h$ of $\lvert u_h''(hx)h'(x)\rvert$ over $x\in I$ satisfies $o_h\le o_g+Ck\,2^{-k}$.
The sum of these increments over all $k$ converges, so $o_h\le C$.

\ref{it:additive-constant} The derivative of $\tau\mapsto u_h'(h(\tau x))$ is $u_h''(h(\tau x))h'(\tau x)x$.
We integrate it over $0\le\tau\le1$ and use \ref{it:additive-translation}.

\ref{it:additive-product} Since $u_{hg}=h_*u_g+u_h$, \eqref{eq:derivative-rule} gives
\[
A_{hg}=u_g'(g0)+u_g(g0)\frac{h''}{h'}(g0)+u_h'(h(g0)).
\]
The first term is $A_g$, the second is bounded by \ref{it:additive-distortion} and \ref{it:additive-translation}, and the third differs from $A_h$ by at most $C$ by \ref{it:additive-constant}.

\ref{it:additive-invariant} By \ref{it:additive-distortion} and \cref{lem:criterion}, $h$ is loxodromic with attracting fixed point $y=h(y)\in I$.
Since $\lvert h'(y)\rvert\le\frac12$ and $\lvert u_h(y)\rvert\le C$, \eqref{eq:invariant-formula} and \ref{it:additive-distortion} give $\lvert\alpha(h)-u_h'(y)\rvert\le C$.
Now \ref{it:additive-constant} with $x=y$ gives the claim.
\end{proof}

\subsection{Products indexed by words}\label{subsec:steered-words}

We define the elements $h_\omega$ for words $\omega$ in the letters $0$ and $1$.
We write $A_\omega=A_{h_\omega}$ with the notation \eqref{eq:additive-part}.
The letters of $\omega$ determine a product of the elements $s_0$ and $s_1$.
For non-real invariants, we append one power of $g_+$ or $g_-$ at the end, which keeps $\operatorname{Im}A_\omega$ bounded.
See \cref{fig:tree}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \draw (0,0) circle (2.1);
  \node at (0,1.65) {$I$};
  \draw (-0.8,-0.2) circle (0.98);
  \draw (1.12,0.1) circle (0.84);
  \node at (-0.8,0.98) {$J_0$};
  \node at (1.12,1.14) {$J_1$};
  \foreach \x/\y/\w in {-1.22/0.05/00,-0.36/-0.2/01,0.74/0.12/10,1.46/0.3/11}{
    \draw[fill=black!15] (\x,\y) circle (0.23);
    \fill (\x,\y) circle (1.1pt);
    \node[font=\scriptsize] at (\x,\y-0.4) {$v_{\w}$};}
  \begin{scope}[shift={(6.6,0)}]
    \coordinate (e) at (0,1.8);
    \coordinate (n0) at (-1.6,0.8); \coordinate (n1) at (1.6,0.8);
    \coordinate (n00) at (-2.4,-0.3); \coordinate (n01) at (-0.8,-0.3);
    \coordinate (n10) at (0.8,-0.3); \coordinate (n11) at (2.4,-0.3);
    \draw (e)--(n0) (e)--(n1) (n0)--(n00) (n0)--(n01) (n1)--(n10) (n1)--(n11);
    \foreach \p/\x in {n00/-2.4,n01/-0.8,n10/0.8,n11/2.4}{
      \draw (\p)--(\x-0.4,-1.4) (\p)--(\x+0.4,-1.4);
      \fill (\x-0.4,-1.4) circle (1.4pt) (\x+0.4,-1.4) circle (1.4pt);}
    \draw[line width=1.4pt] (e)--(n0);
    \draw[line width=1.4pt,dashed] (n0)--(n00)--(-2,-1.4) (n0)--(n01)--(-1.2,-1.4);
    \foreach \p in {e,n0,n1,n00,n01,n10,n11} \fill (\p) circle (1.4pt);
    \node[above] at (e) {$\emptyset$};
    \node[above left] at (n0) {$0$}; \node[above right] at (n1) {$1$};
    \node[left] at (n00) {$00$}; \node[right] at (n01) {$01$};
    \node[left] at (n10) {$10$}; \node[right] at (n11) {$11$};
    \node[below] at (-2,-1.4) {$\omega$}; \node[below] at (-1.2,-1.4) {$\omega'$};
  \end{scope}
\end{tikzpicture}
\caption{The first levels of the construction (schematic).
Left: the discs $J_0$ and $J_1$ of the first letters, the images $h_\omega(I)$ for the words of length two (grey), and the points $v_\omega=h_\omega(0)$ in them.
Right: the tree of the words of length at most three.
The words $\omega=001$ and $\omega'=010$ have the common prefix $0$ of length $q_{\omega\omega'}=1$ (thick), and their paths separate after it (dashed).}\label{fig:tree}
\end{figure}

\begin{lemma}\label{lem:steered}
Let $\Gamma$ satisfy hypothesis \textup{(H)} and be normalized as in \cref{lem:normalization}, and make the choices of \cref{lem:contractions}.
There are constants $C,C_\beta\ge1$, depending only on these choices, and for each word $\omega$ in the letters $0,1$ there is an element $h_\omega\in\Gamma$, such that the numbers
\begin{equation}\label{eq:word-data}
v_\omega=h_\omega(0),\quad\lambda_\omega=h_\omega'(0),\quad\beta_\omega=u_{h_\omega}(v_\omega),\quad A_\omega=u_{h_\omega}'(v_\omega)
\end{equation}
have the following properties.
Let $n\ge1$, let $\omega=\omega_1\cdots\omega_n$ and $\omega'$ be two different words of length $n$, and let $q=q_{\omega\omega'}\in\{0,\dots,n-1\}$ be the length of their longest common prefix.
\begin{enumerate}
\item\label{it:steered-length} The element $h_\omega$ is a product of at most $Cn$ factors from $a$, $c$ and, for non-real invariants, $h_+$, $h_-$. Moreover, $v_\omega\in J_{\omega_1}$.
\item\label{it:steered-differences} We have
\begin{equation}\label{eq:word-bounds}
\lvert\beta_\omega-\beta_{\omega'}\rvert\le C_\beta(1+q)\lvert v_\omega-v_{\omega'}\rvert.
\end{equation}
\item\label{it:steered-translation} We have $\lvert\beta_\omega\rvert\le C$, $\lvert A_\omega\rvert\le Cn$ and $\lvert\operatorname{Im}A_\omega\rvert\le C$.
\item\label{it:steered-exponential} We have $C^{-n}\le\lvert\lambda_\omega\rvert\le1$ and $\lvert v_\omega-v_{\omega'}\rvert\ge C^{-n}$. The coefficients of $u_{h_\omega}$ and the entries of the matrix of $(h_\omega^{-1})_*$ on $V$ have modulus at most $C^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
The letters $\omega_i$ contribute a product of $s_0$ and $s_1$, and the appended power compensates the imaginary part that this product has accumulated.

\emph{Definition of $h_\omega$.}
Let $\mathcal{F}=\{s_0,s_1\}$ for real invariants and $\mathcal{F}=\{s_0,s_1,g_+,g_-\}$ for non-real invariants.
We use \cref{lem:quasi-additive} for this $\mathcal{F}$, with the set $\Sigma$ defined there.
For a word $\omega=\omega_1\cdots\omega_n$, put $s_\omega=s_{\omega_1}\cdots s_{\omega_n}\in\Sigma$, and $s_\emptyset=1$ for the empty word.
For real invariants, let $h_\omega=s_\omega$.
For non-real invariants, let $g_\omega=g_-$ if $\operatorname{Im}A_{s_\omega}>0$ and $g_\omega=g_+$ otherwise.
Let $p_\omega\ge0$ be an integer nearest to $\lvert\operatorname{Im}A_{s_\omega}\rvert/\lvert\operatorname{Im}\alpha(g_\omega)\rvert$, and put
\[
h_\omega=s_\omega g_\omega^{p_\omega}.
\]
For the empty word, $s_\emptyset=1$ has the translation part zero, so $p_\emptyset=0$ and $h_\emptyset=1$.

\emph{The imaginary part.}
For real invariants and $n\ge1$, $\alpha(h_\omega)$ is real, so \cref{lem:quasi-additive}\ref{it:additive-invariant} gives $\lvert\operatorname{Im}A_\omega\rvert\le\lvert A_\omega-\alpha(h_\omega)\rvert\le C$.
For non-real invariants, we have
\[
\bigl\lvert A_\omega-A_{s_\omega}-p_\omega\alpha(g_\omega)\bigr\rvert\le C.
\]
For $p_\omega=0$, the left-hand side is $0$.
For $p_\omega\ge1$, the bound follows from \cref{lem:quasi-additive}\ref{it:additive-product} and \ref{it:additive-invariant}, because $\alpha(g_\omega^{p_\omega})=p_\omega\alpha(g_\omega)$ by \cref{lem:invariant}\ref{it:invariant-inverse}.
By the choice of $g_\omega$, the numbers $\operatorname{Im}A_{s_\omega}$ and $\operatorname{Im}\alpha(g_\omega)$ have opposite signs if $\operatorname{Im}A_{s_\omega}\ne0$.
So the choice of $p_\omega$ gives
\[
\bigl\lvert\operatorname{Im}A_{s_\omega}+p_\omega\operatorname{Im}\alpha(g_\omega)\bigr\rvert\le\tfrac12\lvert\operatorname{Im}\alpha(g_\omega)\rvert,
\]
and hence $\lvert\operatorname{Im}A_\omega\rvert\le C$.

\emph{Properties \ref{it:steered-length} and \ref{it:steered-translation}.}
Let $n\ge1$.
By \cref{lem:quasi-additive}\ref{it:additive-translation}, $\lvert A_{s_\omega}\rvert\le Cn$, so $p_\omega\le Cn$ for non-real invariants.
Hence $h_\omega$ is a product of at most $Cn$ elements of $\mathcal{F}$, which gives the first part of \ref{it:steered-length}.
Since the elements of $\mathcal{F}$ map $I$ into $I$, we have $v_\omega\in s_{\omega_1}(I)=J_{\omega_1}$.
The bounds for $\beta_\omega$ and $A_\omega$ now follow from \cref{lem:quasi-additive}\ref{it:additive-translation} with $x=0$.

\emph{Property \ref{it:steered-differences}.}
Let $h=s_{\omega_1}\cdots s_{\omega_q}$ be the product for the common prefix, which is a product of $q$ elements of $\mathcal{F}$.
Then $h_\omega=hg_1$ and $h_{\omega'}=hg_2$ with $g_1,g_2\in\Sigma$.
Since $q\le n-1$, the products $g_1$ and $g_2$ begin with $s_{\omega_{q+1}}$ and $s_{\omega'_{q+1}}$, where $\omega_{q+1}\ne\omega'_{q+1}$.
Put $x_1=g_1(0)$ and $x_2=g_2(0)$, so $v_\omega=h(x_1)$ and $v_{\omega'}=h(x_2)$.
So $x_1$ and $x_2$ lie in different discs $J_0,J_1$, and $\lvert x_1-x_2\rvert\ge d_0$.

By \eqref{eq:translation-rule},
\[
\beta_\omega-\beta_{\omega'}=\bigl(h'(x_1)u_{g_1}(x_1)-h'(x_2)u_{g_2}(x_2)\bigr)+\bigl(u_h(hx_1)-u_h(hx_2)\bigr).
\]
The numbers $u_{g_1}(x_1)$ and $u_{g_2}(x_2)$ are bounded by \cref{lem:quasi-additive}\ref{it:additive-translation}.
By \cref{lem:quasi-additive}\ref{it:additive-distortion} and \eqref{eq:moebius-difference}, $\lvert h'(x_1)\rvert$ and $\lvert h'(x_2)\rvert$ are at most
\[
C\lvert h'(x_1)h'(x_2)\rvert^{1/2}=C\,\frac{\lvert hx_1-hx_2\rvert}{\lvert x_1-x_2\rvert}\le\frac{C}{d_0}\lvert v_\omega-v_{\omega'}\rvert.
\]
So the first bracket is at most $C\lvert v_\omega-v_{\omega'}\rvert$ in modulus.
The set $h(I)$ is a round disc, because $h$ has no pole on $I$, so it contains the segment from $hx_1$ to $hx_2$.
By \cref{lem:quasi-additive}\ref{it:additive-translation}, $\lvert u_h'\rvert\le Cq$ on $h(I)$.
So the second bracket is at most $Cq\lvert v_\omega-v_{\omega'}\rvert$ in modulus.
This proves \eqref{eq:word-bounds}.

\emph{Property \ref{it:steered-exponential}.}
On $I$, we have $C^{-1}\le\lvert s'\rvert\le\frac12$ for $s\in\mathcal{F}$, and $h_\omega$ is a product of at most $Cn$ elements of $\mathcal{F}$.
This gives the bounds for $\lambda_\omega$, and also $\lvert h'\rvert\ge C^{-q}$ on $I$ for the product $h$ of the common prefix.
By \eqref{eq:moebius-difference}, $\lvert v_\omega-v_{\omega'}\rvert\ge d_0C^{-q}$, which is at least $C^{-n}$ with a larger constant $C$.
The last two bounds follow from \eqref{eq:translation-rule} and the multiplicativity of $g\mapsto g_*$.
\end{proof}

From now on, whenever $\Gamma$ satisfies hypothesis (H) and is normalized, we keep the choices of \cref{lem:normalization,lem:contractions,lem:steered} and call them the \emph{fixed data}.
In the following sections, $C\ge1$ denotes constants that depend only on the fixed data, unless another dependence is stated.
\section{Curves with boundary in translates of a ball}\label{sec:curves}

We construct, through every point of the form \eqref{eq:prescribed-point}, a holomorphic curve, given by rational functions on $\mathbb{P}^1$ with discs removed, whose boundary circles lie in translates of one ball $\mathcal B_R$ by elements of $\Gamma$ (\cref{prop:curves}).
Throughout this section, $\Gamma\subset G$ satisfies hypothesis (H), is normalized as in \cref{lem:normalization}, and comes with the fixed data of \cref{sec:steered-words}.
In particular, $\kappa$ is the multiplier of $a$, and $\ell$ is the radius of the disc $I$.
The numbers $v_\omega,\lambda_\omega,\beta_\omega,A_\omega$ and $q_{\omega\omega'}$ for words $\omega,\omega'\in\{0,1\}^n$ are those of \cref{lem:steered}.

Let $x$ be the variable of the polynomials in $V$ and $\zeta\in\mathbb{P}^1$ the parameter of a curve.
We construct rational maps $\psi\colon\mathbb{P}^1\to V$, which we call curves, of the form
\[
\psi(\zeta)=-Mx+b_\psi+\sum_\omega\frac{r_\omega(x-v_\omega)^2}{\zeta-\zeta_\omega}
\]
with complex numbers $M$, $b_\psi$ and $r_\omega$ and with poles $\zeta_\omega$ close to $v_\omega$, where $\omega$ runs through the words of a fixed length.
On a small circle around $\zeta_\omega$, we apply $h_\omega^{-1}$ and then a power $a^{-k}$ to $\psi$.
By \eqref{eq:pullback-rules}, the linear part of $h_\omega^{-1}$ maps the term with the pole $\zeta_\omega$, which is large on the circle, to a multiple of $x^2$.
By \eqref{eq:powers-of-a}, $a^{-k}$ contracts the coefficient of $x^2$, translates the coefficient of $x$ by $-k$, and expands the constant coefficient.
The result is therefore bounded if the constant coefficient of $h_\omega^{-1}\psi$ is very small and its coefficient of $x$ is at bounded distance from the integer $k$.
The first condition gives one equation for each pole, and we solve these equations by moving the poles.
The numbers $r_\omega$ and $b_\psi$ are chosen such that $\psi(y_0)=z$, with $z$, $y_0$ and $\tau_0$ as in \eqref{eq:prescribed-point}, holds for all positions of the poles that we allow.
The second condition can be satisfied because the coefficient of $x$ in $h_\omega^{-1}\psi$ is at bounded distance from $\tau_0-A_\omega$, and the numbers $\tau_0$ and $A_\omega$ have bounded imaginary parts.
\Cref{fig:curve} in the introduction shows the resulting curve, with $\mathcal B=\mathcal B_R$ and one disc $U_i$ for each word of length $n$, where the words are numbered by $i=1,\dots,2^n$; the discs form two groups according to the first letter of the word.

\begin{proposition}\label{prop:curves}
Let $\Gamma$ satisfy hypothesis \textup{(H)} and be normalized as in \cref{lem:normalization}, with the fixed data of \cref{sec:steered-words}.
For every $\sigma\ge1$, there are $R=R(\sigma)$ and $T_1=T_1(\sigma)$ with the following property.
Let $z\in V$ be a polynomial of the form
\begin{equation}\label{eq:prescribed-point}
\begin{gathered}
z=B_0(x-y_0)^2+\tau_0(x-y_0)\quad\text{with}\quad
\operatorname{Re}\tau_0\ge T_1,\quad\lvert\operatorname{Im}\tau_0\rvert\le\sigma,\\
\tfrac32\ell\le\lvert y_0\rvert\le3\ell,\quad
\lvert B_0\rvert\le\tfrac1\ell\operatorname{Re}\tau_0.
\end{gathered}
\end{equation}
Then there are a domain $\Omega\subset\mathbb{P}^1$ that is the complement of a nonempty finite union of disjoint closed discs, and a holomorphic map $\psi$ from a neighborhood of the topological closure of $\Omega$ to $V$, such that $y_0\in\Omega$ and $\psi(y_0)=z$.
The map $\psi$ is the restriction of a rational map with at most simple poles, all of which lie in the removed discs.

Moreover, $\psi$ maps each boundary circle of $\Omega$ into $\gamma\mathcal B_R$ for some $\gamma\in\Gamma$.
This element $\gamma$ can be chosen as a product of at most $C\operatorname{Re}\tau_0$ factors from $a$, $c$ and, for non-real invariants, $h_+$, $h_-$.
Here $C$ does not depend on $\sigma$.
\end{proposition}

\begin{proof}
The curve has one pole near each point $v_\omega$, for the words $\omega$ of a length $n$ that depends on $\tau_0$.
We call the coefficients $r_\omega$ residues, and we treat $y_0$ as an additional point next to the $v_\omega$, with residue zero.

\emph{Conventions and order of the constants.}
Put $T=\operatorname{Re}\tau_0$, let $n$ be the integer with $T^2\le2^n<2T^2$, and let $m=2^n$.
So $n\le2\log_2T+1$, and $n\ge1$ if $T>1$.
We number the words of length $n$ by $i=1,\dots,m$ and write $h_i,v_i,\lambda_i,\beta_i,A_i,q_{ij}$ for the data of \cref{lem:steered} and $u_i=u_{h_i}$.
We add the index $0$ with
\[
v_0=y_0,\qquad\beta_0=0,\qquad q_{0i}=q_{i0}=0\quad(1\le i\le m).
\]
Since $\lvert v_i\rvert\le\ell$ for $i\ge1$, we have $\lvert v_i-v_0\rvert\ge\ell/2$, so the points $v_0,\dots,v_m$ are distinct.
The constants are chosen in the following order.
\begin{enumerate}
\item\label{it:order-C0} $C_0\ge C_\beta$, which depends only on the fixed data, with
\begin{equation}\label{eq:beta-differences}
\lvert\beta_i-\beta_j\rvert\le C_0(1+q_{ij})\lvert v_i-v_j\rvert\qquad(0\le i,j\le m,\ i\ne j).
\end{equation}
For $i,j\ge1$, this is \eqref{eq:word-bounds}. For $j=0$ or $i=0$, it follows from $\lvert\beta_i\rvert\le C$ and $\lvert v_i-v_0\rvert\ge\ell/2$.
\item $L=3C_0$, the constant in the bound for the displacements in Step~1.
\item The bounds $C$ in Steps 1 to 6, which depend only on the fixed data and on $L$, and hence only on the fixed data.
\item\label{it:order-R} $R=\sigma+C$, chosen in Step~6.
\item $T_1\ge\sigma$, chosen at the end of Step~6 in terms of $\sigma$ and the constants above.
\end{enumerate}
``For large $T$'' means for all $T$ larger than a number that depends only on $\sigma$ and the constants \ref{it:order-C0}--\ref{it:order-R}.
Since $T\ge T_1\ge\sigma$, we have $\lvert\tau_0\rvert\le2T$, and this bound does not involve $\sigma$.
Hence no constant $C$ depends on $\sigma$.

\emph{Step 1 (displacements of the poles).}
We define a compact convex set of displacements, on which Step 4 applies Brouwer's theorem.
Let $\mathcal K$ be the set of all $\varepsilon=(\varepsilon_0,\dots,\varepsilon_m)\in\C^{m+1}$ with $\varepsilon_0=0$ and
\begin{equation}\label{eq:displacements}
\lvert\varepsilon_i-\varepsilon_j\rvert\le\frac LT(1+q_{ij})\lvert v_i-v_j\rvert\qquad(0\le i,j\le m,\ i\ne j).
\end{equation}
It is convex and contains $0$.
For $j=0$, \eqref{eq:displacements} gives
\begin{equation}\label{eq:displacement-size}
\lvert\varepsilon_i\rvert\le\frac LT\lvert v_i-y_0\rvert\le\frac{4\ell L}T\le\frac CT\qquad(1\le i\le m),
\end{equation}
so $\mathcal K$ is compact.
Put $\theta_*=Ln/T$, so $\theta_*\le\frac12$ for large $T$.
Let $\varepsilon\in\mathcal K$, and put $\zeta_i=v_i+\varepsilon_i$ for $0\le i\le m$, so $\zeta_0=y_0$.
Since $1+q_{ij}\le n$, we have, for $i\ne j$,
\begin{equation}\label{eq:pole-distances}
\lvert\varepsilon_i-\varepsilon_j\rvert\le\theta_*\lvert v_i-v_j\rvert,\qquad
\lvert\zeta_i-\zeta_j\rvert\ge\tfrac12\lvert v_i-v_j\rvert>0.
\end{equation}

\emph{Step 2 (residues).}
We choose the residues such that, for every $\varepsilon\in\mathcal K$, the polynomial $\psi(y_0)$ has the coefficient $B_0$ of $x^2$ and the derivative $\tau_0$ at $y_0$, as Step 3 shows.
They depend on two parameters $D_0,D_1$, one for each first letter.
For $\nu\in\{0,1\}$, let $\mathcal W_\nu$ be the set of the $m/2$ indices $i\ge1$ whose word begins with $\nu$, and put
\[
\mathfrak m_\nu=\frac2m\sum_{i\in\mathcal W_\nu}(v_i-\varepsilon_i).
\]
By \cref{lem:steered}\ref{it:steered-length}, the mean of the $v_i$ with $i\in\mathcal W_\nu$ lies in the convex disc $J_\nu$.
The discs $J_0$ and $J_1$ have the distance $d_0>0$ of \cref{lem:contractions}.
With \eqref{eq:displacement-size}, we obtain $\lvert\mathfrak m_0-\mathfrak m_1\rvert\ge d_0/2$ for large $T$.
Hence the system
\begin{equation}\label{eq:two-equations}
D_0+D_1=B_0,\qquad(y_0-\mathfrak m_0)D_0+(y_0-\mathfrak m_1)D_1=\tau_0
\end{equation}
has a unique solution $(D_0,D_1)$, and $D_1(\mathfrak m_0-\mathfrak m_1)=\tau_0-(y_0-\mathfrak m_0)B_0$.
Since $\lvert B_0\rvert\le T/\ell$ and $\lvert\tau_0\rvert\le2T$, we have $\lvert D_0\rvert,\lvert D_1\rvert\le CT$.
Put
\[
\chi_i=\frac{2D_\nu}m\quad(i\in\mathcal W_\nu),\qquad
r_i=\chi_i(y_0-\zeta_i)\quad(1\le i\le m),\qquad
r_0=0,\qquad M=\sum_{j=1}^mr_j.
\]
Then
\begin{equation}\label{eq:residue-bounds}
\lvert\chi_i\rvert\le\frac{CT}m,\qquad\lvert r_i\rvert\le\frac{CT}m,\qquad\sum_{j=1}^m\lvert r_j\rvert\le CT.
\end{equation}
The equations \eqref{eq:two-equations} say that
\begin{equation}\label{eq:two-sums}
\sum_{j=1}^m\chi_j=B_0,\qquad\sum_{j=1}^m\chi_j(y_0-v_j+\varepsilon_j)=\tau_0.
\end{equation}
Since $y_0-\zeta_j=(y_0-v_j+\varepsilon_j)-2\varepsilon_j$, the second equation gives $M=\tau_0-2\sum_j\chi_j\varepsilon_j$.
With \eqref{eq:displacement-size} and \eqref{eq:residue-bounds}, we obtain
\begin{equation}\label{eq:M-bounds}
\lvert M-\tau_0\rvert\le C,\qquad\tfrac T2\le\lvert M\rvert\le3T\quad\text{for large }T.
\end{equation}

\emph{Step 3 (the curve and its value at $y_0$).}
We choose the constant $b_\psi$ such that the polynomial $\psi(y_0)$ vanishes at $y_0$, and we show that $\psi(y_0)=z$.
For $0\le i\le m$, put
\[
E_i=\sum_{\substack{1\le j\le m\\j\ne i}}r_j\frac{(\varepsilon_i-\varepsilon_j)^2}{\zeta_i-\zeta_j},\qquad
b_\psi=\sum_{j=1}^mr_j(v_j-\varepsilon_j)-E_0,
\]
and let
\[
\psi(\zeta)=-Mx+b_\psi+\sum_{j=1}^m\frac{r_j(x-v_j)^2}{\zeta-\zeta_j},\qquad
\psi_i=-Mx+b_\psi+\sum_{\substack{1\le j\le m\\j\ne i}}\frac{r_j(x-v_j)^2}{\zeta_i-\zeta_j}\in V.
\]
So $\psi_0=\psi(y_0)$, and for $i\ge1$, $\psi_i$ is the value at $\zeta_i$ of the regular part of $\psi$.
We have $d^2/(d+e)=d-e+e^2/(d+e)$ for $d+e\ne0$.
We apply this with $d=v_i-v_j$ and $e=\varepsilon_i-\varepsilon_j$, for which $d+e=\zeta_i-\zeta_j$.
For $j=i$, we have $d-e=0$, so
\[
\sum_{j\ne i}r_j(d-e)=\sum_{j=1}^mr_j\bigl((v_i-\varepsilon_i)-(v_j-\varepsilon_j)\bigr)=M(v_i-\varepsilon_i)-\sum_{j=1}^mr_j(v_j-\varepsilon_j).
\]
Hence
\begin{equation}\label{eq:regular-values}
\psi_i(v_i)=-M\varepsilon_i+E_i-E_0\qquad(0\le i\le m).
\end{equation}

For $i=0$, this gives $\psi_0(y_0)=0$, because $\varepsilon_0=0$.
Since $r_j/(y_0-\zeta_j)=\chi_j$, we have $\psi_0=-Mx+b_\psi+\sum_j\chi_j(x-v_j)^2$.
By \eqref{eq:two-sums}, its coefficient of $x^2$ is $B_0$, and
\[
\psi_0'(y_0)=\sum_{j=1}^m\chi_j\bigl(-(y_0-v_j-\varepsilon_j)+2(y_0-v_j)\bigr)=\sum_{j=1}^m\chi_j(y_0-v_j+\varepsilon_j)=\tau_0.
\]
A polynomial of degree at most two is determined by its coefficient of $x^2$ and its value and derivative at $y_0$.
So $\psi(y_0)=B_0(x-y_0)^2+\tau_0(x-y_0)=z$ for every $\varepsilon\in\mathcal K$.

\emph{Step 4 (the fixed point).}
We now choose $\varepsilon\in\mathcal K$ such that
\begin{equation}\label{eq:incidence}
\psi_i(v_i)=\beta_i\qquad(1\le i\le m).
\end{equation}
By \eqref{eq:regular-values}, this holds if $\varepsilon$ is a fixed point of the map $\Phi\colon\mathcal K\to\C^{m+1}$ with
\[
\Phi(\varepsilon)_i=\frac{-\beta_i+E_i-E_0}M\qquad(0\le i\le m).
\]
Here $\Phi(\varepsilon)_0=0$, because $\beta_0=0$.

We first bound the differences $E_i-E_k$.
Fix $j\ge1$, and for $0\le i\le m$ put
\[
e_i=\varepsilon_i-\varepsilon_j,\qquad\xi_i=\zeta_i-\zeta_j,\qquad
\vartheta_i=\frac{e_i}{\xi_i}\ (i\ne j),\qquad\vartheta_j=0.
\]
Then $e_i=\xi_i\vartheta_i$ for all $i$, and the term with the index $j$ in $E_i$ is $r_je_i\vartheta_i$, which is $0$ for $i=j$.
For all $i,k\in\{0,\dots,m\}$, it follows that
\[
e_i\vartheta_i-e_k\vartheta_k=(e_i-e_k)(\vartheta_i+\vartheta_k)-(\xi_i-\xi_k)\vartheta_i\vartheta_k.
\]
By \eqref{eq:pole-distances}, $\lvert\vartheta_i\rvert\le2\theta_*$, $\lvert e_i-e_k\rvert\le\theta_*\lvert v_i-v_k\rvert$ and $\lvert\xi_i-\xi_k\rvert\le\frac32\lvert v_i-v_k\rvert$.
So the right-hand side has modulus at most $10\theta_*^2\lvert v_i-v_k\rvert$.
We multiply by $r_j$ and sum over $j$.
With \eqref{eq:residue-bounds} and $\theta_*=Ln/T$, this gives
\begin{equation}\label{eq:error-bounds}
\lvert E_i-E_k\rvert\le\frac{Cn^2}T\lvert v_i-v_k\rvert\qquad(0\le i,k\le m).
\end{equation}
By \eqref{eq:beta-differences}, \eqref{eq:error-bounds} and $\lvert M\rvert\ge T/2$, we have, for $i\ne k$,
\[
\lvert\Phi(\varepsilon)_i-\Phi(\varepsilon)_k\rvert\le\Bigl(\frac{2C_0(1+q_{ik})}T+\frac{Cn^2}{T^2}\Bigr)\lvert v_i-v_k\rvert.
\]
Since $n^2/T\to0$ for $T\to\infty$ and $L=3C_0$, the right-hand side is at most $\frac LT(1+q_{ik})\lvert v_i-v_k\rvert$ for large $T$.
So $\Phi$ maps $\mathcal K$ into $\mathcal K$.
It is continuous, because the denominators $\mathfrak m_0-\mathfrak m_1$, $\zeta_i-\zeta_j$ $(i\ne j)$ and $M$ do not vanish on $\mathcal K$.
By Brouwer's theorem, $\Phi$ has a fixed point.
From now on, $\varepsilon$ is such a fixed point, so \eqref{eq:incidence} holds.

\emph{Step 5 (the derivative at $v_i$).}
We show that $\psi_i'(v_i)$ differs from $\tau_0$ by a bounded amount, so that the imaginary part of $\psi_i'(v_i)-A_i$ is bounded.
Let $1\le i\le m$.
For $1\le j\le m$ with $j\ne i$, put $\theta_{ij}=(\varepsilon_i-\varepsilon_j)/(v_i-v_j)$, so $\lvert\theta_{ij}\rvert\le\theta_*\le\frac12$.
All sums over $j$ in this step and the next one run over $1\le j\le m$ with $j\ne i$.
Then
\[
\psi_i'(v_i)=-M+2\sum_{j\ne i}\frac{r_j}{1+\theta_{ij}}=M-2r_i-2\sum_{j\ne i}\frac{r_j\theta_{ij}}{1+\theta_{ij}}.
\]
For $0\le q\le n-1$, there are $2^{n-q-1}=m2^{-q-1}$ indices $j\ne i$ with $q_{ij}=q$, and $\lvert\theta_{ij}\rvert\le L(1+q_{ij})/T$ by \eqref{eq:displacements}.
So the term with the sum over $j$ on the right-hand side has modulus at most
\[
4\sum_{j\ne i}\lvert r_j\rvert\lvert\theta_{ij}\rvert\le\frac{CT}m\cdot\frac LT\sum_{q\ge0}m2^{-q-1}(1+q)\le C.
\]
With \eqref{eq:M-bounds} and $\lvert r_i\rvert\le CT/m\le C$, we obtain $\lvert\psi_i'(v_i)-\tau_0\rvert\le C$.
Let $\tau_i=(\psi_i-u_i)'(v_i)=\psi_i'(v_i)-A_i$.
By \cref{lem:steered}\ref{it:steered-translation}, $\lvert\operatorname{Im}A_i\rvert\le C$ and $\lvert A_i\rvert\le Cn$, so
\begin{equation}\label{eq:tau-i}
\lvert\operatorname{Im}\tau_i\rvert\le\sigma+C,\qquad\lvert\operatorname{Re}\tau_i-T\rvert\le Cn.
\end{equation}

\emph{Step 6 (boundary circles).}
We choose the radii of the discs and bound $a^{-k_i}h_i^{-1}\psi$ on their boundary circles for suitable integers $k_i$.
Let $k_i$ be an integer with $\lvert\operatorname{Re}\tau_i-k_i\rvert\le1$.
By \eqref{eq:tau-i}, $\frac T2\le k_i\le2T$ for large $T$.
Put
\[
t_i=\lvert\kappa\rvert^{k_i}\lvert\lambda_i\rvert\frac Tm,\qquad
U_i=\{\lvert\zeta-\zeta_i\rvert\le t_i\},\qquad
\Omega=\mathbb{P}^1\setminus\bigcup_{i=1}^mU_i.
\]
Since $n\le2\log_2T+1$, we have $C^n\le T^{C'}$ for large $T$ with a constant $C'$.
Below, such exponents of $T$ are also denoted by $C$.
So \cref{lem:steered}\ref{it:steered-exponential} gives $\lvert\zeta_i-\zeta_j\rvert=\lvert1+\theta_{ij}\rvert\lvert v_i-v_j\rvert\ge\frac12\lvert v_i-v_j\rvert\ge T^{-C}$ for $i\ne j$.
On the other hand, $t_i\le\lvert\kappa\rvert^{T/2}$, because $\lvert\lambda_i\rvert\le1$ and $T\le m$.
Hence, for large $T$, $t_i\le\frac14\lvert\zeta_i-\zeta_j\rvert$ for all $j\ne i$, and $t_i<\ell/4\le\lvert y_0-\zeta_i\rvert$.
So the $m\ge2$ closed discs $U_i$ are disjoint, and $y_0\in\Omega$.
The map $\psi$ is rational with at most simple poles, which lie in $\{\zeta_1,\dots,\zeta_m\}$, and $\psi(\infty)=-Mx+b_\psi$.
Hence it is holomorphic in a neighborhood of the topological closure of $\Omega$.

Let $\lvert\zeta-\zeta_i\rvert=t_i$.
Then
\[
\psi(\zeta)=\frac{r_i(x-v_i)^2}{\zeta-\zeta_i}+\psi_i+\Xi_i,\qquad
\Xi_i=-\sum_{j\ne i}\frac{r_j(\zeta-\zeta_i)(x-v_j)^2}{(\zeta-\zeta_j)(\zeta_i-\zeta_j)}.
\]
Since $\lvert\zeta_i-\zeta_j\rvert\ge T^{-C}$ for $j\ne i$ and $\lvert M\rvert$, $\lvert b_\psi\rvert$ and $\sum_j\lvert r_j\rvert$ are at most $CT$, where the bound for $b_\psi$ uses $\lvert E_0\rvert\le C/T$ from \eqref{eq:displacement-size} and \eqref{eq:residue-bounds}, the coefficients of $\psi_i$ are at most $T^C$ in modulus, and those of $\Xi_i$ are at most $t_iT^C$.
Since $\lvert\zeta-\zeta_j\rvert\ge\frac34\lvert\zeta_i-\zeta_j\rvert\ge\frac38\lvert v_i-v_j\rvert$, we have the sharper bound
\[
\lvert\Xi_i(v_i)\rvert\le8t_i\sum_{j\ne i}\lvert r_j\rvert\le Ct_iT.
\]

We have $h_i^{-1}\psi(\zeta)=(h_i^{-1})_*(\psi(\zeta)-u_i)$, and $(\psi_i-u_i)(v_i)=0$ by \eqref{eq:incidence} and the definition of $\beta_i$.
By \cref{lem:steered}\ref{it:steered-exponential}, the coefficients of $u_i$ and the matrix entries of $(h_i^{-1})_*$ are at most $C^n\le T^C$ in modulus.
The following display lists the coefficients of $h_i^{-1}\psi(\zeta)$, computed with \eqref{eq:pullback-rules}, and bounds for the moduli of those of $a^{-k_i}h_i^{-1}\psi(\zeta)$, obtained from \eqref{eq:powers-of-a} and \eqref{eq:tau-i}.
\[
\renewcommand{\arraystretch}{1.3}
\begin{array}{@{}lll@{}}
\toprule
\text{Coefficient of} & \text{in }h_i^{-1}\psi(\zeta) & \text{Bound in }a^{-k_i}h_i^{-1}\psi(\zeta)\\
\midrule
x^2 & \lambda_ir_i/(\zeta-\zeta_i)+O(T^C) & m\lvert r_i\rvert/T+\lvert\kappa\rvert^{k_i}T^C\\
x & \tau_i+O(t_iT^C) & 1+\sigma+C+t_iT^C\\
1 & \Xi_i(v_i)/\lambda_i & Ct_iT/(\lvert\kappa\rvert^{k_i}\lvert\lambda_i\rvert)=CT^2/m\le C\\
\bottomrule
\end{array}
\]
Since $\lvert r_i\rvert\le CT/m$, and since $\lvert\kappa\rvert^{k_i}$ and $t_i$ are at most $\lvert\kappa\rvert^{T/2}$, all three bounds are at most $R=\sigma+C$ for large $T$.
So $\psi(\partial U_i)\subset\gamma_i\mathcal B_R$ with $\gamma_i=h_ia^{k_i}$.

Finally, we take $T_1\ge\sigma$ larger than all thresholds for $T$ used above.
By \cref{lem:steered}\ref{it:steered-length}, $h_i$ is a product of at most $Cn$ of the elements named in the proposition.
So $\gamma_i$ is a product of at most $Cn+k_i\le CT$ of them.
This constant does not depend on $\sigma$, because $n\le2\log_2T+1$ and $k_i\le2T$.
\end{proof}
\section{Invariant plurisubharmonic functions}\label{sec:invariant-functions}

We show that hypothesis \textup{(H)} excludes nonconstant invariant plurisubharmonic functions on $V$.

\begin{theorem}\label{thm:psh}
Let $\Gamma\subset G$ be a subgroup that satisfies hypothesis \textup{(H)}.
Then every $\Gamma$-invariant plurisubharmonic function on $V$ is constant.
In particular, every $\Gamma$-invariant holomorphic function on $V$ is constant.
\end{theorem}

In the proof, the curves of \cref{prop:curves} bound an invariant plurisubharmonic function on the two ends of the hyperbolas $q_2q_0=\delta$ in the planes $q_1=\mu$ of $V$.

For $\mu,\delta\in\C$ with $\delta\ne0$ and $k\in\Z$, let
\begin{equation}\label{eq:hyperbola}
\cH_{\mu,\delta}=\{(q_2,\mu,q_0):q_2q_0=\delta\},\qquad
\Lambda_k^+=\frac{2\ell\lvert k+\mu\rvert}{\lvert\kappa\rvert^k},\qquad
\Lambda_k^-=\frac{\lvert k-\mu\rvert}{2\ell\lvert\kappa\rvert^k}.
\end{equation}

\begin{lemma}\label{lem:hyperbola}
Let $\Gamma$ satisfy hypothesis \textup{(H)} and be normalized as in \cref{lem:normalization}, with $\ell$ as in \cref{lem:contractions}.
Let $\mu,\delta\in\C$ with $\delta\ne0$, let $\sigma=\lvert\operatorname{Im}\mu\rvert+1$, and let $T_1=T_1(\sigma)$ be the number in \cref{prop:curves}.
There is $k_0=k_0(\delta,\mu)$ such that the following holds for all integers $k\ge k_0$ and all $P=(q_2,\mu,q_0)\in\cH_{\mu,\delta}$.
\begin{enumerate}
\item\label{it:first-end} If $\lvert q_0\rvert=\Lambda_k^+$, then $a^kP$ has the form \eqref{eq:prescribed-point} with $\operatorname{Re}\tau_0\le2k$.
\item\label{it:second-end} If $\lvert q_2\rvert=\Lambda_k^-$, then $a^{-k}P$ has the form \eqref{eq:prescribed-point} with $\operatorname{Re}\tau_0\le2k$.
\end{enumerate}
There is also $k_0(0,\mu)$ such that part \ref{it:second-end} holds for $\delta=0$, all $k\ge k_0(0,\mu)$ and all $P=(q_2,\mu,0)$.
\end{lemma}

\begin{proof}
We write $a^kP$ and $a^{-k}P$ in the form \eqref{eq:prescribed-point} by finding a root $y_0$ whose modulus is close to $2\ell$ and at which the derivative is at bounded distance from $k$.
Let $\tau=k+\mu$ in \ref{it:first-end} and $\tau=k-\mu$ in \ref{it:second-end}, and let $\tau_0$ be the square root of $\tau^2-4\delta$ that is close to $\tau$ for large $k$.
Then
\begin{equation}\label{eq:square-root}
(\tau_0-\tau)(\tau_0+\tau)=-4\delta,
\end{equation}
so $\tau_0-\tau\to0$ for $k\to\infty$.
Hence $\operatorname{Re}\tau_0-k$ is bounded, so $T_1\le\operatorname{Re}\tau_0\le2k$ for large $k$, and $\lvert\operatorname{Im}\tau_0\rvert\to\lvert\operatorname{Im}\mu\rvert<\sigma$.
The polynomials $a^kP$ in \ref{it:first-end} and $a^{-k}P$ in \ref{it:second-end} have the discriminant $\tau^2-4\delta=\tau_0^2$.
In both parts, it remains to find $B_0$ and $y_0$ with $\lvert B_0\rvert\le\frac1\ell\operatorname{Re}\tau_0$ and $\lvert y_0\rvert\to2\ell$.
The number $\tau_0$ depends only on $k$, $\mu$ and $\delta$, so the limits are uniform in $P$.

\ref{it:first-end}
By \eqref{eq:powers-of-a}, $a^kP=(B_0,\tau,\kappa^kq_0)$ with $B_0=\kappa^{-k}q_2$ and $\lvert\kappa^kq_0\rvert=\lvert\kappa\rvert^k\Lambda_k^+=2\ell\lvert\tau\rvert$, and $B_0\kappa^kq_0=\delta$.
Put $y_0=-2\kappa^kq_0/(\tau+\tau_0)$.
By \eqref{eq:square-root}, $2B_0y_0=-4\delta/(\tau+\tau_0)=\tau_0-\tau$.
So $y_0=(\tau_0-\tau)/(2B_0)$ is a root of $a^kP$, and the derivative there is $2B_0y_0+\tau=\tau_0$.
Hence $a^kP=B_0(x-y_0)^2+\tau_0(x-y_0)$.
For $k\to\infty$, we have $B_0\to0$ and $\lvert y_0\rvert\to2\ell$.

\ref{it:second-end}
By \eqref{eq:powers-of-a}, $a^{-k}P=(B_0,-\tau,\kappa^{-k}q_0)$ with $B_0=\kappa^kq_2$ and $\lvert B_0\rvert=\lvert\kappa\rvert^k\Lambda_k^-=\lvert\tau\rvert/(2\ell)$.
The point $y_0=(\tau+\tau_0)/(2B_0)$ is a root of $a^{-k}P$, and the derivative there is $2B_0y_0-\tau=\tau_0$.
Hence $a^{-k}P=B_0(x-y_0)^2+\tau_0(x-y_0)$.
For $k\to\infty$, we have $\lvert y_0\rvert\to2\ell$, and $\lvert B_0\rvert=\lvert\tau\rvert/(2\ell)\le\frac1\ell\operatorname{Re}\tau_0$ for large $k$.
For $\delta=0$ and $q_0=0$, the same computation applies with $\tau_0=\tau$.
\end{proof}

\begin{proof}[Proof of \cref{thm:psh}]
Let $\rho$ be a $\Gamma$-invariant plurisubharmonic function on $V$.
The normalization of \cref{lem:normalization} replaces $\Gamma$ by its conjugate under an affine automorphism of $V$ and $\rho$ by its composition with the inverse of this automorphism.
So we may assume that $\Gamma$ is normalized.

\emph{Step 1 (bound at the points \eqref{eq:prescribed-point}).}
Fix $\mu\in\C$, let $\sigma=\lvert\operatorname{Im}\mu\rvert+1$, and let $R(\sigma)$ and $T_1(\sigma)$ be the numbers in \cref{prop:curves}.
Let $\rho_{\max}(\mu)$ be the maximum of $\rho$ on $\mathcal B_{R(\sigma)}$, which is less than $\infty$, because $\rho$ is upper semicontinuous.
Let $z$ have the form \eqref{eq:prescribed-point} with this $\sigma$, and take $\Omega$ and $\psi$ from \cref{prop:curves}.
The function $\rho\circ\psi$ is subharmonic or identically $-\infty$ in a connected neighborhood of the topological closure of $\Omega$.
By invariance, it is at most $\rho_{\max}(\mu)$ on $\partial\Omega$.
The maximum principle on $\Omega$ gives $\rho(z)=\rho(\psi(y_0))\le\rho_{\max}(\mu)$.

\emph{Step 2 (bound on the plane $q_1=\mu$).}
Let $\delta\ne0$ and $k\ge k_0(\delta,\mu)$.
By \cref{lem:hyperbola}, Step 1 and the invariance under $a$, we have $\rho\le\rho_{\max}(\mu)$ on the two circles $\lvert q_0\rvert=\Lambda_k^+$ and $\lvert q_2\rvert=\Lambda_k^-$ of $\cH_{\mu,\delta}$.
The hyperbola $\cH_{\mu,\delta}$ is parametrized by $q_0\in\C^*$ with $q_2=\delta/q_0$.
In this parameter, the second circle is $\lvert q_0\rvert=\lvert\delta\rvert/\Lambda_k^-$.
For $k\to\infty$, the radius of the first circle tends to $\infty$ and that of the second one to $0$.
By the maximum principle on the annuli between them, $\rho\le\rho_{\max}(\mu)$ on $\cH_{\mu,\delta}$.
This bound does not depend on $\delta$, so $\rho(q_2,\mu,q_0)\le\rho_{\max}(\mu)$ whenever $q_2q_0\ne0$.

A complex line of the plane $q_1=\mu$ that is not contained in $\{q_2q_0=0\}$ meets $\{q_2q_0=0\}$ in at most two points.
Through every point of the plane passes such a line.
The sub-mean value inequality on circles in this line extends the bound to the point.
So $\rho\le\rho_{\max}(\mu)$ on the whole plane $q_1=\mu$.

\emph{Step 3 (invariance under translations).}
On every complex line in the plane $q_1=\mu$, the function $\rho$ is subharmonic or identically $-\infty$, and it is bounded above.
By Liouville's theorem for subharmonic functions on $\C$ \cite[Corollary~2.3.4]{Ran95}, it is constant on each of these lines, and hence on the plane.
Since $\mu$ is arbitrary, $\rho$ is invariant under the translations by the vectors of
\[
\Pi=\{(q_2,0,q_0):q_2,q_0\in\C\}\subset V.
\]
Since $\rho$ is invariant under $c$, it is also invariant under the translations by the vectors of $c_*\Pi$.

The planes $\Pi$ and $c_*\Pi$ are the orthogonal complements of $x$ and $c_*x$ for the polar form of $\Delta$, which $c_*$ preserves.
Since $x$ vanishes at $0$, the polynomial $c_*x$ vanishes at $c(0)$, which is not in $\{0,\infty\}$ by \cref{lem:normalization}, so $c_*x$ is not a multiple of $x$.
Hence $\Pi\ne c_*\Pi$, so $\Pi+c_*\Pi=V$, and $\rho$ is constant.

If $f$ is a $\Gamma$-invariant holomorphic function on $V$, then $\operatorname{Re}f$ is a $\Gamma$-invariant plurisubharmonic function.
So $\operatorname{Re}f$ is constant, and therefore $f$ is constant.
\end{proof}

For groups that act freely and properly discontinuously, the theorem gives the following statement on the quotient.

\begin{corollary}\label{cor:quotient}
Let $\Gamma\subset G$ satisfy hypothesis \textup{(H)} and act freely and properly discontinuously on $V$, and let $X=V/\Gamma$.
Then every plurisubharmonic function on $X$ is constant, every holomorphic function on $X$ is constant, and the holomorphic hull of every nonempty compact subset of $X$ is $X$.
In particular, $X$ is not a Stein manifold.
\end{corollary}

\begin{proof}
Since $\Gamma$ acts freely and properly discontinuously, $X$ is a connected complex manifold of dimension $3$ and the projection $V\to X$ is a holomorphic covering.
The composition of a plurisubharmonic or holomorphic function on $X$ with this projection is a $\Gamma$-invariant function of the same kind on $V$.
It is constant by \cref{thm:psh}.

Since every holomorphic function on $X$ is constant, the holomorphic hull of every nonempty compact subset of $X$ is $X$.
A Stein manifold of positive dimension has nonconstant holomorphic functions, so $X$ is not Stein.
\end{proof}

In particular, the manifold $X$ of \cref{cor:quotient} has no strictly plurisubharmonic function, and every pluriharmonic function on $X$ is constant.
\section{Equivariant maps and invariant functions}\label{sec:equivariant-maps}

For the groups with hypothesis \textup{(H)}, we show that equivariant maps on $V$ are polynomial, with an explicit bound for the degree (\cref{prop:degree}), and that invariant holomorphic functions on $G$ are constant.
From now on, $g$ denotes an element of $G$, and $(h,u)$ the element with linear part $h\in\mathrm{SL}(2,\C)$ and translation part $u\in V$.

\begin{theorem}\label{thm:group}
Let $\Gamma\subset G$ be a subgroup that satisfies hypothesis \textup{(H)}.
\begin{enumerate}
\item\label{it:group-equivariant} Let $\pi\colon\Gamma\to\mathrm{GL}(W)$ be a representation on a complex vector space $W$ of finite dimension. Every holomorphic map $F\colon V\to W$ with $F(\gamma z)=\pi(\gamma)F(z)$ for all $\gamma\in\Gamma$ and $z\in V$ is a polynomial map, of degree bounded in terms of $\Gamma$ and $\pi$.
\item\label{it:group-functions} Every holomorphic function $f$ on $G$ with $f(\gamma g)=f(g)$ for all $\gamma\in\Gamma$ and $g\in G$ is constant.
\end{enumerate}
\end{theorem}

We prove part \ref{it:group-equivariant} in \cref{subsec:equivariant-maps} and part \ref{it:group-functions} in \cref{subsec:functions-group}.

\subsection{Equivariant maps}\label{subsec:equivariant-maps}

The curves of \cref{sec:curves} bound the growth of an equivariant map in the direction $x^2$ on the plane $P(0)=0$ of $V$.
So a derivative of the map in this direction vanishes on the plane.
The equivariance under infinitely many elements of $\Gamma$ then shows that, for every $v\in\C$, a derivative of the map in the direction $(x-v)^2$ vanishes on all of $V$.

Let $\pi\colon\Gamma\to\mathrm{GL}(W)$ be a representation on a complex vector space of finite dimension.
A holomorphic map $F\colon V\to W$ is \emph{$\pi$-equivariant} if $F(\gamma z)=\pi(\gamma)F(z)$ for all $\gamma\in\Gamma$ and $z\in V$.
If $\Gamma$ acts freely and properly discontinuously on $V$, then these maps are the holomorphic sections of the flat vector bundle $(V\times W)/\Gamma$ on $V/\Gamma$, where $\gamma\in\Gamma$ acts on $V\times W$ by $\gamma\times\pi(\gamma)$.
For $e\in V$, we write $\partial_e$ for the derivative in the constant direction $e$.

\begin{lemma}\label{lem:uniqueness}
Let $\kappa,b,\beta\in\C$ with $0<\lvert\kappa\rvert<1$ and $b\ne0$, and let $H$ be a holomorphic function in a neighborhood of $0$ in $\C^2$.
If $H\bigl(\kappa^nb,\kappa^n(\beta+nb)\bigr)=0$ for all sufficiently large integers $n$, then $H=0$ in a neighborhood of $0$.
\end{lemma}

\begin{proof}
Suppose that the Taylor series of $H$ at $0$ is not zero, and let $H_j$ be its nonzero homogeneous component of lowest degree $j\ge0$.
The point $(\kappa^nb,\kappa^n(\beta+nb))$ has norm $O(\lvert\kappa\rvert^n(1+n))$.
We insert it into the Taylor series and divide by $\kappa^{nj}$.
This gives
\[
\lvert H_j(b,\beta+nb)\rvert=O\bigl(\lvert\kappa\rvert^n(1+n)^{j+1}\bigr).
\]
So the polynomial $n\mapsto H_j(b,\beta+nb)$ tends to $0$ for $n\to\infty$, and hence it is $0$.
Since $b\ne0$, the numbers $\beta+nb$ are pairwise different, so the polynomial $w\mapsto H_j(b,w)$ has infinitely many zeros and vanishes.
Its coefficients are the coefficients of $H_j$ multiplied by powers of $b$, so $H_j=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:propagation}
Let $\Gamma\subset G$ be a subgroup that contains an element $a$ with $a(x)=\kappa x$, $0<\lvert\kappa\rvert<1$, and $u_a=x$, and an element $c$ with $c(0)\notin\{0,\infty\}$.
Let $\pi\colon\Gamma\to\mathrm{GL}(W)$ be a representation of finite dimension, let $F\colon V\to W$ be a $\pi$-equivariant holomorphic map, and let $d\ge0$ be an integer.
Suppose that $\partial_{x^2}^dF=0$, where $\partial_{x^2}^0F=F$, at all points of the plane $\{P\in V:P(0)=0\}$.
Then
\begin{equation}\label{eq:square-directions}
\partial_{(x-v)^2}^dF=0\quad\text{on }V\qquad\text{for all }v\in\C.
\end{equation}
If $d=0$, then $F=0$. If $d\ge1$, then $F$ is a polynomial map of degree at most $2d-2$.
\end{lemma}

\begin{proof}
The elements $a^nc$ map the plane $P(0)=0$ to planes on which the value of $P$ at one point is prescribed, and \cref{lem:uniqueness} applies to these points and values.

\emph{Step 1 (the images of the plane).}
Let $b=c(0)$, $\beta=u_c(b)$ and $\gamma_n=a^nc$ for $n\ge0$, and put
\[
v_n=\gamma_n(0)=\kappa^nb,\qquad\beta_n=\kappa^n(\beta+nb).
\]
By \eqref{eq:linear-action} and $u_a=x$, we have $a^n(P)=a^n_*P+nx$ for $P\in V$, so $u_{\gamma_n}=a^n_*u_c+nx$.
By \eqref{eq:push-forward}, $(a^n_*u_c)(\kappa^nb)=\kappa^nu_c(b)$, and therefore $u_{\gamma_n}(v_n)=\beta_n$.
Again by \eqref{eq:push-forward}, $(\gamma_n(P))(v_n)=\gamma_n'(0)P(0)+\beta_n$.
So $\gamma_n$ maps the plane $P(0)=0$ onto the plane of all $Q\in V$ with $Q(v_n)=\beta_n$.

By \eqref{eq:pullback-rules}, $(\gamma_n)_*x^2=\gamma_n'(0)^{-1}(x-v_n)^2$.
We differentiate $F(\gamma_n(P))=\pi(\gamma_n)F(P)$ in $P$ in the direction $x^2$, $d$ times.
This gives
\[
\gamma_n'(0)^{-d}\bigl(\partial_{(x-v_n)^2}^dF\bigr)(\gamma_n(P))=\pi(\gamma_n)\bigl(\partial_{x^2}^dF\bigr)(P).
\]
The right side vanishes if $P(0)=0$.
Hence $\partial_{(x-v_n)^2}^dF$ vanishes at all $Q\in V$ with $Q(v_n)=\beta_n$.

\emph{Step 2 (all directions $(x-v)^2$).}
Fix $q_2,q_1\in\C$.
For $v,w\in\C$, the polynomial $Q_{v,w}=q_2x^2+q_1x+(w-q_2v^2-q_1v)$ has the value $w$ at $v$.
Put
\[
H(v,w)=\bigl(\partial_{(x-v)^2}^dF\bigr)(Q_{v,w}).
\]
The direction $(x-v)^2$ and the point $Q_{v,w}$ are polynomial in $(v,w)$, so $H$ is a holomorphic map from $\C^2$ to $W$.
By Step 1, $H(v_n,\beta_n)=0$ for all $n\ge0$.
We apply \cref{lem:uniqueness} to the components of $H$.
So $H=0$ near $0$, and $H=0$ on $\C^2$ by the identity theorem.
Every pair of $v\in\C$ and $P=(q_2,q_1,q_0)\in V$ occurs here, with $w=P(v)$.
This proves \eqref{eq:square-directions}, and for $d=0$ it says that $F=0$.

\emph{Step 3 (the degree).}
Let $d\ge1$.
For $v\ne0$, \eqref{eq:square-directions} also holds with the direction $v^{-2}(x-v)^2$ in place of $(x-v)^2$.
For $v\to\infty$, this direction tends to the constant polynomial $1$, so $\partial_1^dF=0$.

Let $e\in V$.
The binary quadratic form that corresponds to $e$ is a sum of two squares of linear forms, because quadratic forms over $\C$ can be diagonalized.
So $e=e_1+e_2$, where each $e_i$ is a multiple of $1$ or of $(x-v)^2$ for some $v\in\C$, and $\partial_{e_i}^dF=0$.
We expand $\partial_e^{2d-1}=(\partial_{e_1}+\partial_{e_2})^{2d-1}$ by the binomial formula.
In each term, $\partial_{e_1}$ or $\partial_{e_2}$ occurs at least $d$ times, so $\partial_e^{2d-1}F=0$.
Hence $t\mapsto F(te)$ is a polynomial of degree at most $2d-2$ for every $e\in V$.
So the homogeneous Taylor components of $F$ at $0$ of degree greater than $2d-2$ vanish.
\end{proof}

\begin{proof}[Proof of \cref{thm:group}\ref{it:group-equivariant}]
We bound $F$ on large circles in the lines $q_1=\mu$ of the plane $P(0)=0$ and apply \cref{lem:propagation}.
An affine change of coordinates of $V$ preserves the assertion and the degree of $F$, so we may assume that $\Gamma$ is normalized as in \cref{lem:normalization}.
Let $a$, $c$ and, for non-real invariants, $h_\pm$ be the elements of $\Gamma$ fixed there.
Fix a norm on $W$ and a number $b_\pi\ge1$ that bounds $\lVert\pi(g)\rVert$ for these elements $g$.

\emph{Step 1 (points on large circles).}
Fix $\mu\in\C$, put $\sigma=\lvert\operatorname{Im}\mu\rvert+1$, and let $R(\sigma)$ be the number of \cref{prop:curves}.
For integers $k\ge1$, let $P=(q_2,\mu,0)$ with $\lvert q_2\rvert=\Lambda_k^-$, as in \eqref{eq:hyperbola}.
By \cref{lem:hyperbola}\ref{it:second-end} with $\delta=0$, $a^{-k}P$ has the form \eqref{eq:prescribed-point} with $\operatorname{Re}\tau_0\le2k$, for all large $k$ and all these $P$.

\emph{Step 2 (growth).}
Let $k$ be large, and let $\Omega$ and $\psi$ be given by \cref{prop:curves} for the point $z=a^{-k}P$, so that $\psi(y_0)=a^{-k}P$.
Let $M_F(\mu)$ be the maximum of $\lVert F\rVert$ on the ball $\mathcal B_{R(\sigma)}$.
On a boundary circle of $\Omega$ that $\psi$ maps into $\gamma\mathcal B_{R(\sigma)}$, we have $F\circ\psi=\pi(\gamma)(F\circ\gamma^{-1}\psi)$.
Here $\gamma$ is a product of at most $C\operatorname{Re}\tau_0\le2Ck$ of the fixed elements, so $\lVert F\circ\psi\rVert\le b_\pi^{2Ck}M_F(\mu)$ on this circle.
The function $\lVert F\circ\psi\rVert$ is subharmonic in a neighborhood of the topological closure of $\Omega$, so the maximum principle gives $\lVert F(a^{-k}P)\rVert\le b_\pi^{2Ck}M_F(\mu)$.
Since $F(P)=\pi(a)^kF(a^{-k}P)$, we obtain
\begin{equation}\label{eq:growth}
\lVert F(q_2,\mu,0)\rVert\le b_\pi^{(2C+1)k}M_F(\mu)\qquad\text{for }\lvert q_2\rvert=\Lambda_k^-\text{ and large }k.
\end{equation}
The constant $C$ is that of \cref{prop:curves} and does not depend on $\sigma$, so it does not depend on $\mu$.

\emph{Step 3 (the degree in $q_2$).}
Choose an integer $D\ge0$ with $\lvert\kappa\rvert^{-D}\ge b_\pi^{2C+1}$.
It depends only on $\Gamma$ and $\pi$, and neither on $F$ nor on $\mu$.
For large $k$, we have $\Lambda_k^-\ge\lvert\kappa\rvert^{-k}$.
By \eqref{eq:growth} and Cauchy's inequalities, the norm of the coefficient of $q_2^j$ in the power series of $q_2\mapsto F(q_2,\mu,0)$ is at most
\[
b_\pi^{(2C+1)k}M_F(\mu)(\Lambda_k^-)^{-j}\le M_F(\mu)\lvert\kappa\rvert^{(j-D)k}.
\]
For $j>D$, the right side tends to $0$ for $k\to\infty$, so the coefficient vanishes.
Hence $q_2\mapsto F(q_2,\mu,0)$ is a polynomial of degree at most $D$ for every $\mu\in\C$.

So $\partial_{x^2}^{D+1}F$ vanishes on the plane $P(0)=0$.
By \cref{lem:propagation} with $d=D+1$, $F$ is a polynomial map of degree at most $2D$.
\end{proof}

\subsection{The degree of an equivariant map}\label{subsec:degree}

The eigenvalues of $\pi(a)$ for one loxodromic element $a$ bound the degree of all $\pi$-equivariant maps.

\begin{proposition}\label{prop:degree}
Let $\Gamma\subset G$ satisfy hypothesis \textup{(H)}.
Let $a\in\Gamma$ be a loxodromic element without fixed point in $V$ and with attracting fixed point $\xi\in\mathbb{P}^1$, and suppose that $c(\xi)\notin\operatorname{Fix}(a)$ for some $c\in\Gamma$.
Let $\kappa$ with $0<\lvert\kappa\rvert<1$ be the multiplier of $a$ at $\xi$, that is, the derivative of $a$ at $\xi$ in a local coordinate of $\mathbb{P}^1$.
For a representation $\pi\colon\Gamma\to\mathrm{GL}(W)$ on a complex vector space of finite dimension, let
\[
S_a=\{j\in\Z:j\ge0\text{ and }\kappa^{-j}\text{ is an eigenvalue of }\pi(a)\}.
\]
\begin{enumerate}
\item\label{it:degree-bound} Let $F\colon V\to W$ be a $\pi$-equivariant holomorphic map. If $S_a=\emptyset$, then $F=0$. Otherwise, $F$ is a polynomial map of degree at most $2\max S_a$.
\item\label{it:degree-sharp} For every integer $m\ge0$, there are a representation $\pi$ of $\Gamma$ of finite dimension with $\max S_a=m$ and a $\pi$-equivariant polynomial map of degree $2m$.
\end{enumerate}
\end{proposition}

If $a\in\Gamma$ is loxodromic without fixed point in $V$, then $a$ or $a^{-1}$ satisfies the assumption on $\xi$ by \cref{lem:forms}\ref{it:forms-pair}.

\begin{proof}
\ref{it:degree-bound}
The assertion does not change under conjugation of $\Gamma$ by an element of $G$ and by a map $P\mapsto\varpi P$ with $\varpi\in\C^*$.
By \cref{lem:invariant}, we may therefore assume that $\xi=0$, that the repelling fixed point of $a$ is $\infty$, and that $u_a=x$.
Then $a(x)=\kappa x$ and $c(0)\notin\{0,\infty\}$, so $a$ and $c$ satisfy the assumptions of \cref{lem:propagation}.

By \cref{thm:group}\ref{it:group-equivariant}, $F$ is a polynomial map.
So $F(q_2,\mu,0)=\sum_{j\ge0}q_2^jf_j(\mu)$ is a finite sum with polynomial maps $f_j\colon\C\to W$.
Since $a(q_2,\mu,0)=(\kappa^{-1}q_2,\mu+1,0)$, comparison of the coefficients of $q_2^j$ in $\pi(a)F(P)=F(a(P))$ gives
\[
\pi(a)f_j(\mu)=\kappa^{-j}f_j(\mu+1).
\]
The polynomial maps $f_j(\mu)$ and $f_j(\mu+1)$ have the same leading coefficient.
If $f_j\ne0$, this coefficient is an eigenvector of $\pi(a)$ with the eigenvalue $\kappa^{-j}$, so $j\in S_a$.
Put $d=0$ if $S_a=\emptyset$, and $d=1+\max S_a$ otherwise.
Then $f_j=0$ for all $j\ge d$, so $\partial_{x^2}^dF$ vanishes on the plane $P(0)=0$.
The assertion follows from \cref{lem:propagation}.

\ref{it:degree-sharp}
Let $\langle\cdot,\cdot\rangle$ be the symmetric bilinear form on $V$ with $\langle P,P\rangle=\Delta(P)$.
For $(h,u)\in G$ and $(s,Q,t)\in\C\oplus V\oplus\C$, put
\[
\varrho(h,u)(s,Q,t)=\bigl(s,\ h_*Q+su,\ t+2\langle h_*Q,u\rangle+s\Delta(u)\bigr).
\]
Let $\iota(P)=(1,P,\Delta(P))$ for $P\in V$.
Since $\Delta(h_*P+u)=\Delta(P)+2\langle h_*P,u\rangle+\Delta(u)$, we have $\iota(g(P))=\varrho(g)\iota(P)$ for all $g\in G$ and $P\in V$.
The functions $1,q_2,q_1,q_0,\Delta$ on $V$ are linearly independent, so the image of $\iota$ spans $\C\oplus V\oplus\C$.
Hence $\varrho(gg')=\varrho(g)\varrho(g')$ for all $g,g'\in G$, because both sides agree on the image of $\iota$.
So $\varrho$ is a representation of $G$, and $\iota$ is equivariant for its restriction to $\Gamma$.

Let $\pi$ be the restriction to $\Gamma$ of the $m$th symmetric power of $\varrho$.
Then the map $P\mapsto\iota(P)^m$ is $\pi$-equivariant.
Up to nonzero constants, its coordinates are the products of $m$ of the functions $1,q_2,q_1,q_0,\Delta$.
One of them is $\Delta^m$, so the map has degree $2m$.
The map $\varrho(a)$ preserves the subspaces $0\oplus0\oplus\C$ and $0\oplus V\oplus\C$.
On the successive quotients, it induces the identity, the linear part $a_*$ and the identity.
So its eigenvalues are $1,\kappa^{-1},1,\kappa,1$ by \eqref{eq:linear-action}.
The eigenvalues of $\pi(a)$ are therefore the numbers $\kappa^{j}$ with $-m\le j\le m$, and $S_a=\{0,\dots,m\}$.
\end{proof}

\begin{remark}\label{rem:degree-dimension}
Let $r(\pi(a))$ be the largest modulus of an eigenvalue of $\pi(a)$.
If $S_a\ne\emptyset$, then $\lvert\kappa\rvert^{-\max S_a}\le r(\pi(a))$, so the degree in \cref{prop:degree}\ref{it:degree-bound} is at most
\[
2\biggl\lfloor\frac{\log r(\pi(a))}{\log(1/\lvert\kappa\rvert)}\biggr\rfloor.
\]
In case (N), $\Gamma$ is Zariski dense in $G$ by \cref{lem:zariski}.
Then \cref{thm:dense}, which is proved in \cref{sec:quotients}, bounds the degree by $\dim W-1$.
In case (P), no bound in terms of $\dim W$ alone holds for all groups $\Gamma$.
Indeed, the generators $a$ and $c$ of the group of \cref{ex:fixed-point} multiply the coordinate $q_2$ by $\kappa^{-1}$ and by $1$.
So, for every $m\ge0$, the function $q_2^m$ is equivariant for a representation of dimension one.
\end{remark}

\subsection{Zariski closures}\label{subsec:zariski-closures}

We characterize the Zariski dense subgroups $\Gamma$ of $G$ among those for which $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$, and we find enough elements of the Zariski closure of $\Gamma$ in case (P) for the proof of \cref{thm:group}\ref{it:group-functions}.

We use the following facts on algebraic groups.
The Zariski closure of a subgroup of an algebraic group is an algebraic subgroup \cite[Lemma~1.40]{Mil17}, and the images of algebraic groups under regular homomorphisms are algebraic groups \cite[Theorem~5.39]{Mil17}.
A connected algebraic group of dimension at most two is solvable, because every Lie algebra of dimension at most two is solvable.

The group $G$ is a complex algebraic group.
For a subgroup $\Gamma\subset G$, we write $\overline\Gamma$ for the Zariski closure of $\Gamma$ in $G$.

Let $G_1=\mathrm{SO}(V,\Delta)\ltimes V$ be the group of all maps \eqref{eq:affine-map}.
The homomorphism $G\to G_1$ is surjective with the kernel $\{(\pm1,0)\}$, and it is compatible with the actions of $G$ and $G_1$ on $V$.
For a subgroup $\Gamma\subset G_1$, we write $\widetilde\Gamma\subset G$ for its inverse image under this homomorphism.

\begin{lemma}\label{lem:dense-invariance}
Let $\Lambda\subset\mathrm{SL}(2,\C)$ be a Zariski dense subgroup.
Then $\Lambda$ has no finite orbit on $\mathbb{P}^1$, and a complex subspace of $V$ that is invariant under $\Lambda$ is $0$ or $V$.
\end{lemma}

\begin{proof}
The elements of $\mathrm{SL}(2,\C)$ that preserve a given finite nonempty subset of $\mathbb{P}^1$ form a Zariski closed subgroup.
It is a proper subgroup, because $\mathrm{SL}(2,\C)$ acts transitively on the infinite set $\mathbb{P}^1$, so it does not contain $\Lambda$.
The elements of $\mathrm{SL}(2,\C)$ that preserve a given complex subspace of $V$ also form a Zariski closed subgroup.
If it contains $\Lambda$, then it is $\mathrm{SL}(2,\C)$, and the subspace is $0$ or $V$, because $V$ is an irreducible representation of $\mathrm{SL}(2,\C)$.
\end{proof}

\begin{lemma}\label{lem:zariski}
Let $\Gamma\subset G$ be a subgroup such that $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
Then $\Gamma_0$ is Zariski dense in $\mathrm{SL}(2,\C)$.
The group $\Gamma$ is Zariski dense in $G$ if and only if its elements have no common fixed point in $V$.
If $\Gamma$ satisfies hypothesis \textup{(H)} in case \textup{(N)}, then it is Zariski dense in $G$.
\end{lemma}

\begin{proof}
Let $\mathbf{L}$ be the Zariski closure of $\Gamma_0$ in $\mathrm{SL}(2,\C)$.
It contains $\Gamma_0$, so it has no finite orbit on $\mathbb{P}^1$.
Suppose that $\mathbf{L}\ne\mathrm{SL}(2,\C)$.
As $\mathrm{SL}(2,\C)$ is connected of dimension three, the identity component of $\mathbf{L}$ has dimension at most two, so it is solvable.
Hence it fixes a point of $\mathbb{P}^1$ by Borel's fixed point theorem \cite[Corollary~17.3]{Mil17}.
The orbit of this point under $\mathbf{L}$ is finite, a contradiction.
Hence $\mathbf{L}=\mathrm{SL}(2,\C)$, which is the first statement.
The image of $\overline\Gamma$ in $\mathrm{SL}(2,\C)$ is an algebraic subgroup that contains $\Gamma_0$, so it is $\mathrm{SL}(2,\C)$.

The stabilizer in $G$ of a point of $V$ is a proper Zariski closed subgroup, so the elements of a Zariski dense group have no common fixed point.
Conversely, suppose that the elements of $\Gamma$ have no common fixed point in $V$.
The group $\overline\Gamma\cap V$ of the translations in $\overline\Gamma$ is an algebraic subgroup of $V$.
If it contains the translation by $u$, then it contains the translations by $nu$ for all $n\in\Z$ and hence those by the vectors of $\C u$, so it is a linear subspace.
It is normal in $\overline\Gamma$, so it is invariant under the image $\mathrm{SL}(2,\C)$ of $\overline\Gamma$.
As $V$ is an irreducible representation of $\mathrm{SL}(2,\C)$, the subspace is $V$ or $0$.
If it is $V$, then $\overline\Gamma=G$.

Suppose that it is $0$.
Then the homomorphism $\overline\Gamma\to\mathrm{SL}(2,\C)$ is bijective.
It maps the unipotent radical of $\overline\Gamma$ to a connected normal unipotent subgroup of $\mathrm{SL}(2,\C)$, which is trivial, so $\overline\Gamma$ is reductive.
The affine action of $\overline\Gamma$ on $V$ extends to a linear action on $V\oplus\C$ that preserves $V$ and induces the identity on the quotient $\C$.
The algebraic representations of finite dimension of a reductive group over $\C$ are completely reducible \cite[Corollary~22.43]{Mil17}, so $V$ has an invariant complement.
This is a line of fixed vectors, and it meets $V\times\{1\}$ in a fixed point of $\overline\Gamma$.
This contradicts the assumption, because $\Gamma\subset\overline\Gamma$.

If $\Gamma$ satisfies hypothesis (H), then it contains an element without fixed point in $V$, which gives the last statement.
\end{proof}

In case (P), the group $\Gamma$ is not Zariski dense in $G$, because $\Gamma_0$ fixes a point, but $\overline\Gamma$ contains the following elements.

\begin{lemma}\label{lem:zariski-fixed}
Let $\Gamma\subset G$ satisfy hypothesis \textup{(H)} in case \textup{(P)} and be normalized as in \cref{lem:normalization}, so that $\Gamma_0$ fixes $\infty$.
Let $\mathbf{T}\subset\mathrm{SL}(2,\C)$ be the group of diagonal matrices, and for $s\in\C$ let $\mathbf{n}_s=\bigl(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\bigr)$.
Then $\overline\Gamma$ contains
\begin{enumerate}
\item\label{it:fixed-torus} the elements $(\mathbf{d},0)$ with $\mathbf{d}\in\mathbf{T}$;
\item\label{it:fixed-translations} the translations $(1,q_1x+q_0)$ with $q_1,q_0\in\C$;
\item\label{it:fixed-unipotent} for every $s\in\C$ an element $g_s=(\mathbf{n}_s,\varphi(s)x^2)$ with some $\varphi(s)\in\C$, which acts on $V$ by
\begin{equation}\label{eq:unipotent-action}
g_s(q_2,q_1,q_0)=(q_2+\varphi(s),\ q_1-2sq_2,\ q_0-sq_1+s^2q_2).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fixed-torus}
The element $a$ of \cref{lem:normalization} is $a=(\mathrm{diag}(\chi_0,\chi_0^{-1}),x)$ with $\chi_0^2=\kappa$.
Diagonal matrices fix the polynomial $x$, so $a^n=(\mathrm{diag}(\chi_0^n,\chi_0^{-n}),nx)$, and the elements $(\mathrm{diag}(\chi,\chi^{-1}),\tau x)$ with $\chi\in\C^*$ and $\tau\in\C$ form an algebraic group.
We show that $\overline\Gamma$ contains this group.
A regular function on it is a finite sum $\sum_j\chi^jf_j(\tau)$ with polynomials $f_j$.
Suppose that it vanishes at all powers of $a$ and is not zero, and let $j_0$ be the smallest index with $f_{j_0}\ne0$.
Then $f_{j_0}(n)=-\sum_{j>j_0}\chi_0^{(j-j_0)n}f_j(n)$ for all $n\in\Z$.
As $\lvert\chi_0\rvert<1$, the right side tends to $0$ for $n\to+\infty$, so $f_{j_0}=0$, a contradiction.

\ref{it:fixed-translations}
By the proof of \ref{it:fixed-torus}, $\overline\Gamma$ contains the translations by $\tau x$, $\tau\in\C$.
The element $c$ of \cref{lem:normalization} fixes $\infty$, so its M\"obius map is $c(x)=\kappa_cx+b$ with $\kappa_c\ne0$ and $b=c(0)\ne0$.
Conjugation by $c$ maps the translation by $\tau x$ to the translation by $\tau c_*x=\tau(x-b)$.
The polynomials $x$ and $x-b$ span the space of all $q_1x+q_0$.

\ref{it:fixed-unipotent}
Multiply $c$ from the right by an element $(\mathbf{d},0)$ whose M\"obius map is $x\mapsto\kappa_c^{-1}x$.
Since $-1\in\mathbf{T}$, we can choose the sign of $\mathbf{d}$ such that the product has the linear part $\mathbf{n}_b$.
Conjugation by elements of $\mathbf{T}$ gives elements of $\overline\Gamma$ with the linear part $\mathbf{n}_s$ for every $s\ne0$, and for $s=0$ we take the identity.
Multiplication from the left by a translation as in \ref{it:fixed-translations} removes the coefficients of $x$ and $1$ of the translation part.
As $(\mathbf{n}_s)_*$ maps $P(x)$ to $P(x-s)$, this gives \eqref{eq:unipotent-action}.
\end{proof}

\subsection{Functions on the affine group}\label{subsec:functions-group}

We reduce invariant functions on $G$ to equivariant maps on $V$ by averages over right translations by $\mathrm{SU}(2)$.
The components of the equivariant maps are the following functions.

\begin{definition}\label{def:finite}
Let $\Gamma\subset G$ be a subgroup.
A holomorphic function $f$ on $V$ is \emph{$\Gamma$-finite} if the functions $f\circ\gamma$ with $\gamma\in\Gamma$ span a complex vector space of finite dimension.
\end{definition}

The $\Gamma$-finite functions are the components $l\circ F$ of the $\pi$-equivariant holomorphic maps $F\colon V\to W$, where $\pi$ is a representation of $\Gamma$ on a space $W$ of finite dimension and $l$ is a linear form on $W$.
Indeed, $l\circ F\circ\gamma=(l\circ\pi(\gamma))\circ F$, so the functions $l\circ F\circ\gamma$ lie in the space of all $l'\circ F$ with linear forms $l'$ on $W$, which has dimension at most $\dim W$.
Conversely, let $f$ be $\Gamma$-finite, let $U$ be the span of the functions $f\circ\gamma$, and let $U^*$ be its dual space.
Let $F\colon V\to U^*$ be the map such that $F(z)$ is the evaluation at $z$.
It is holomorphic and equivariant for the representation of $\Gamma$ on $U^*$ given by $(\pi(\gamma)l)(f')=l(f'\circ\gamma)$ for $f'\in U$.
Evaluation at $f\in U$ is a linear form on $U^*$, and its composition with $F$ is $f$.

\begin{lemma}\label{lem:approximation}
Let $\Gamma\subset G$ be a subgroup such that every $\Gamma$-finite holomorphic function on $V$ is a polynomial.
Then every left $\Gamma$-invariant holomorphic function on $G$ is a locally uniform limit of regular functions on $G$ that are left invariant under the Zariski closure $\overline\Gamma$.
\end{lemma}

\begin{proof}
Let $f$ be a left $\Gamma$-invariant holomorphic function on $G$, and let $dk$ be the Haar measure on $\mathrm{SU}(2)$ of total mass $1$.

\emph{Step 1 (approximation).}
For $n\ge1$ and a complex $2\times2$ matrix $A$, let
\[
p_n(A)=c_n\Bigl(\frac{2+\operatorname{tr}A}{4}\Bigr)^n,
\]
where $c_n>0$ is the number with $\int_{\mathrm{SU}(2)}p_n(k)\,dk=1$.
For $k\in\mathrm{SU}(2)$, the number $(2+\operatorname{tr}k)/4$ lies in $[0,1]$, and it is $1$ only for $k=1$.
On the complement of an open neighborhood $N$ of $1$, it is at most some $m\in(0,1)$, and it is at least some $m'>m$ on a set of positive measure $\mu'$.
As the integral of $p_n$ is $1$, we have $c_nm'^n\mu'\le1$.
So the integral of $p_n$ over the complement of $N$ is at most $c_nm^n\le(m/m')^n/\mu'$, which tends to $0$ for $n\to\infty$.

Define
\begin{equation}\label{eq:averages}
f_n(h,u)=\int_{\mathrm{SU}(2)}f(hk,u)\,p_n(k)\,dk,\qquad(h,u)\in G.
\end{equation}
Since $(h,u)(k,0)=(hk,u)$, this is an average of right translates of $f$.
So $f_n$ is holomorphic and left $\Gamma$-invariant.
As $f$ is uniformly continuous on compact sets and the mass of $p_n$ concentrates at $1$, the functions $f_n$ converge to $f$ locally uniformly on $G$.

\emph{Step 2 (the functions $f_n$ are polynomial in $h$).}
Let $h\in\mathrm{SU}(2)$.
The substitution $k\mapsto h^{-1}k$ in \eqref{eq:averages} gives
\begin{equation}\label{eq:averages-kernel}
f_n(h,u)=\int_{\mathrm{SU}(2)}f(k,u)\,p_n(h^{-1}k)\,dk.
\end{equation}
The entries of $h^{-1}$ are linear in the entries of $h\in\mathrm{SL}(2,\C)$.
So for fixed $u$, the right side is the restriction to $\mathrm{SL}(2,\C)$ of a polynomial of degree at most $n$ in the entries of $h$.
Both sides are holomorphic in $h\in\mathrm{SL}(2,\C)$.
As $\mathrm{SU}(2)$ is a real form of $\mathrm{SL}(2,\C)$, a holomorphic function on $\mathrm{SL}(2,\C)$ that vanishes on $\mathrm{SU}(2)$ is $0$.
Hence \eqref{eq:averages-kernel} holds for all $h\in\mathrm{SL}(2,\C)$.

\emph{Step 3 (the functions $f_n$ are regular).}
Let $W_n$ be the space of the restrictions to $\mathrm{SL}(2,\C)$ of the polynomials of degree at most $n$ in the matrix entries.
It has finite dimension, and by Step 2 we have a map $F_n\colon V\to W_n$, $u\mapsto f_n(\,\cdot\,,u)$.
The values at finitely many suitable points of $\mathrm{SL}(2,\C)$ are linear coordinates on $W_n$, so $F_n$ is holomorphic.
Let $\gamma\in\Gamma$ have the linear part $h_\gamma$.
Then $\gamma(h,u)=(h_\gamma h,\gamma(u))$, so the invariance of $f_n$ gives
\[
f_n(h,\gamma(u))=f_n(h_\gamma^{-1}h,u).
\]
Hence $F_n$ is equivariant for the representation of $\Gamma$ on $W_n$ that maps $q\in W_n$ to $h\mapsto q(h_\gamma^{-1}h)$.
The components of $F_n$ are $\Gamma$-finite, so by assumption they are polynomials.
So $f_n$ is a regular function on $G$.
For fixed $g\in G$, the function $\gamma\mapsto f_n(\gamma g)-f_n(g)$ on $G$ is regular and vanishes on $\Gamma$, so it vanishes on $\overline\Gamma$.
\end{proof}

\begin{proof}[Proof of \cref{thm:group}\ref{it:group-functions}]
By part \ref{it:group-equivariant}, every $\Gamma$-finite holomorphic function on $V$ is a polynomial.
By \cref{lem:approximation}, every left $\Gamma$-invariant holomorphic function on $G$ is a locally uniform limit of regular functions that are left invariant under $\overline\Gamma$.
So it suffices to show that every such regular function $f$ is constant.

In case (N), $\overline\Gamma=G$ by \cref{lem:zariski}, so $f$ is constant.

In case (P), we show that the leading coefficient of $f$ in the coordinate $q_2$ of the translation part defines a homogeneous function on $\C^2\setminus\{0\}$, and then that $f$ is constant.
Conjugation of $\Gamma$ in $G$ and the automorphisms $(h,u)\mapsto(h,\varpi u)$ of $G$ with $\varpi\in\C^*$ preserve the assertion, so we may assume that $\Gamma$ is normalized as in \cref{lem:normalization}.
We use \cref{lem:zariski-fixed}.
Let $u=(q_2,q_1,q_0)$.
Since $(1,u')(h,u)=(h,u+u')$, invariance under the translations in \ref{it:fixed-translations} shows that $f(h,u)$ does not depend on $q_1$ and $q_0$.
Suppose that $f\ne0$.
Then $f(h,u)=\sum_{j=0}^{k}q_2^jf_j(h)$ with regular functions $f_j$ on $\mathrm{SL}(2,\C)$ and $f_k\ne0$.

For $\mathbf{d}=\mathrm{diag}(\chi,\chi^{-1})$, we have $(\mathbf{d},0)(h,u)=(\mathbf{d}h,\mathbf{d}_*u)$, and the coefficient of $x^2$ in $\mathbf{d}_*u$ is $\chi^{-2}q_2$.
Invariance under $(\mathbf{d},0)$ gives
\begin{equation}\label{eq:torus-weight}
f_k(\mathbf{d}h)=\chi^{2k}f_k(h).
\end{equation}
For $s\in\C$, we have $g_s(h,u)=(\mathbf{n}_sh,g_s(u))$, and the coefficient of $x^2$ in $g_s(u)$ is $q_2+\varphi(s)$.
Comparison of the coefficients of $q_2^k$ in $f(g_s(h,u))=f(h,u)$ gives $f_k(\mathbf{n}_sh)=f_k(h)$.

Two elements of $\mathrm{SL}(2,\C)$ have the same second row $y=(y_1,y_2)$ if and only if they differ by left multiplication by some $\mathbf{n}_s$.
So $f_k(h)=\hat f(y)$ with a function $\hat f$ on $\C^2\setminus\{0\}$, which is holomorphic because the map $h\mapsto y$ has local holomorphic sections.
By Hartogs' theorem \cite[Chapter~I, Theorem~3.28]{Dem}, $\hat f$ extends to a holomorphic function on $\C^2$.
The second row of $\mathbf{d}h$ is $\chi^{-1}y$, so \eqref{eq:torus-weight} gives
\[
\hat f(\chi^{-1}y)=\chi^{2k}\hat f(y),\qquad\chi\in\C^*,\ y\in\C^2\setminus\{0\}.
\]
For $\chi\to\infty$, the left side tends to $\hat f(0)$.
If $k\ge1$, then $\hat f(y)=0$ for all $y\ne0$, a contradiction.
So $k=0$ and $\hat f(y)=\hat f(0)$ for all $y\ne0$, and $f=f_0$ is constant.
\end{proof}

A linear isomorphism $\C^3\cong V$ that maps the standard quadratic form to $\Delta$ identifies $\mathrm{SO}(3,\C)\ltimes\C^3$ with $G_1$.

\begin{corollary}\label{cor:orthogonal}
Let $\Gamma\subset G_1=\mathrm{SO}(3,\C)\ltimes\C^3$ be a subgroup whose inverse image $\widetilde\Gamma$ in $G$ satisfies hypothesis \textup{(H)}.
\begin{enumerate}
\item\label{it:orthogonal-functions} Every left $\Gamma$-invariant holomorphic function on $G_1$ is constant. In particular, if $\Gamma$ is discrete in $G_1$, then every holomorphic function on $\Gamma\backslash G_1$ is constant.
\item\label{it:orthogonal-psh} Every $\Gamma$-invariant plurisubharmonic function on $\C^3$ is constant. If $\Gamma$ acts freely and properly discontinuously on $\C^3$, the conclusions of \cref{cor:quotient} hold for $\C^3/\Gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:orthogonal-functions}
The pullback of a left $\Gamma$-invariant holomorphic function on $G_1$ to $G$ is left $\widetilde\Gamma$-invariant, so it is constant by \cref{thm:group}\ref{it:group-functions}.
As $G\to G_1$ is surjective, the function is constant.

\ref{it:orthogonal-psh}
The groups $\widetilde\Gamma$ and $\Gamma$ have the same orbits on $\C^3$, so the first statement is \cref{thm:psh}.
If $\Gamma$ acts freely and properly discontinuously on $\C^3$, every plurisubharmonic or holomorphic function on $\C^3/\Gamma$ pulls back to a $\Gamma$-invariant function on $\C^3$, so it is constant, and the other conclusions follow as in the proof of \cref{cor:quotient}.
\end{proof}
\section{Zariski dense subgroups}\label{sec:quotients}

We extend the results on equivariant maps and invariant holomorphic functions to all Zariski dense subgroups of $G$.
We also show that $\Gamma\backslash G$ is not Stein for every discrete subgroup $\Gamma\subset G$ such that $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$ (\cref{prop:homogeneous}).

The Zariski topology on $\mathrm{SL}(2,\C)$ and on $G$ is that of complex algebraic varieties.
The words \emph{closed}, \emph{relatively compact} and \emph{discrete} refer to the topology of the Lie groups, and the \emph{topological closure} of a subgroup is its closure in this topology.
As in \cref{sec:equivariant-maps}, $\overline\Gamma$ is the Zariski closure of $\Gamma\subset G$.
A matrix in $\mathrm{SL}(2,\C)$ is \emph{loxodromic} if it has an eigenvalue of modulus different from $1$.
A \emph{real form} of $V$ is a real subspace $E$ with $V=E\oplus iE$.

\begin{theorem}\label{thm:dense}
Let $\Gamma\subset G$ be a Zariski dense subgroup.
\begin{enumerate}
\item\label{it:dense-equivariant} Let $\pi\colon\Gamma\to\mathrm{GL}(W)$ be a representation on a complex vector space $W$ of finite dimension. Every holomorphic map $F\colon V\to W$ with $F(\gamma z)=\pi(\gamma)F(z)$ for all $\gamma\in\Gamma$ and $z\in V$ is a polynomial map of degree at most $\dim W-1$.
\item\label{it:dense-functions} Every holomorphic function $f$ on $G$ with $f(\gamma g)=f(g)$ for all $\gamma\in\Gamma$ and $g\in G$ is constant.
\item\label{it:dense-psh} If $\Gamma_0$ is not relatively compact in $\mathrm{SL}(2,\C)$, then $\Gamma$ satisfies hypothesis \textup{(H)}, and every $\Gamma$-invariant plurisubharmonic function on $V$ is constant. If $\Gamma_0$ is relatively compact, then there is a nonconstant $\Gamma$-invariant plurisubharmonic function on $V$ if and only if $\Gamma$ preserves a translate of a real form of $V$.
\end{enumerate}
\end{theorem}

Part \ref{it:dense-functions} is \cref{thm:invariant-functions}.
If $\Gamma_0$ is not relatively compact, this part is a case of \cref{thm:group}, and part \ref{it:dense-equivariant} adds a bound for the degree that depends only on $\dim W$.
No such bound holds for all groups in case (P), which are not Zariski dense (\cref{rem:degree-dimension}).

If $\Gamma_0$ is relatively compact, then $\Gamma$ contains no loxodromic element, so hypothesis \textup{(H)} fails.
The proof of parts \ref{it:dense-equivariant} and \ref{it:dense-functions} then uses the topological closure of $\Gamma$ in $G$ in place of the curves.
Both alternatives in the last statement of part \ref{it:dense-psh} occur (\cref{rem:bounded}).

\subsection{Loxodromic elements}\label{subsec:loxodromic}

We show that a discrete subgroup of $G$ with Zariski dense linear part contains a loxodromic element.
\Cref{lem:compact-closure} reduces this to groups with relatively compact linear part, and \cref{lem:commutators} shows that such groups are not discrete.

\begin{lemma}\label{lem:compact-closure}
A Zariski dense subgroup $\Lambda$ of $\mathrm{SL}(2,\C)$ contains a loxodromic element if and only if it is not relatively compact in $\mathrm{SL}(2,\C)$.
\end{lemma}

\begin{proof}
The powers of a loxodromic matrix are unbounded, so a relatively compact group contains no loxodromic element.

Conversely, suppose that $\Lambda$ contains no loxodromic element.
Then both eigenvalues of every $A\in\Lambda$ have modulus $1$, so $\lvert\operatorname{tr}A\rvert\le2$.
The linear span of $\Lambda$ in the space of complex $2\times2$ matrices is Zariski closed and contains $\Lambda$, so it contains $\mathrm{SL}(2,\C)$.
The group $\mathrm{SL}(2,\C)$ spans the space of all $2\times2$ matrices, so there are $B_1,\dots,B_4\in\Lambda$ that form a basis of this space.
The bilinear form $(A,B)\mapsto\operatorname{tr}(AB)$ is nondegenerate, so the four numbers $\operatorname{tr}(AB_i)$ are linear coordinates of the matrix $A$.
For $A\in\Lambda$ we have $AB_i\in\Lambda$, so these coordinates have modulus at most $2$.
Hence $\Lambda$ is bounded.
As $\mathrm{SL}(2,\C)$ is closed in the space of matrices, $\Lambda$ is relatively compact in $\mathrm{SL}(2,\C)$.
\end{proof}

\begin{lemma}\label{lem:commutators}
Let $\mathbf{S}$ be a Lie group, $p\colon\mathbf{S}\to\mathrm{SL}(2,\C)$ a continuous homomorphism and $\Gamma\subset\mathbf{S}$ a subgroup.
Suppose that the following two conditions hold.
\begin{enumerate}
\item\label{it:commutators-automorphisms} For every neighborhood $U$ of $1$ in $\mathbf{S}$, there is a neighborhood $U_0$ of $1$ in $\mathrm{SL}(2,\C)$ such that, for all $g_1,g_2\in p^{-1}(U_0)$, there is an automorphism $\delta$ of the Lie group $\mathbf{S}$ with $p\circ\delta=p$ and $\delta(g_1),\delta(g_2)\in U$.
\item\label{it:commutators-image} The group $p(\Gamma)$ is relatively compact and Zariski dense in $\mathrm{SL}(2,\C)$.
\end{enumerate}
Then $\Gamma$ is not discrete in $\mathbf{S}$.
\end{lemma}

\begin{proof}
We choose two elements of $\Gamma$ that an automorphism $\delta$ moves close to $1$, and we show that their iterated commutators are different from $1$ and converge to $1$.
Let $\Lambda=p(\Gamma)$.

\emph{Step 1 (the elements of $\Lambda$ near $1$ are Zariski dense).}
Let $U_0$ be an open neighborhood of $1$ in $\mathrm{SL}(2,\C)$.
The open sets $lU_0$ with $l\in\Lambda$ cover the topological closure of $\Lambda$, which is compact, so finitely many sets $l_1U_0,\dots,l_mU_0$ cover $\Lambda$.
If $l\in\Lambda$ lies in $l_iU_0$, then $l_i^{-1}l\in\Lambda\cap U_0$.
Hence $\Lambda$ is contained in the union of the sets $l_i(\Lambda\cap U_0)$.
Let $Z$ be the Zariski closure of $\Lambda\cap U_0$.
Then $\mathrm{SL}(2,\C)$ is the union of the finitely many Zariski closed sets $l_iZ$.
As $\mathrm{SL}(2,\C)$ is irreducible, one of these sets is $\mathrm{SL}(2,\C)$, so $Z=\mathrm{SL}(2,\C)$.

\emph{Step 2 (commutators near $1$).}
Take a chart of $\mathbf{S}$ around $1$ with values in $\R^N$ that maps $1$ to $0$, and let $\lvert g\rvert$ be the Euclidean norm of the image of $g$.
In this chart, the commutator $[g,g']=gg'g^{-1}g'^{-1}$ is a smooth map near $(1,1)$ that takes the value $1$ if $g=1$ or $g'=1$.
So Taylor's formula gives $\lvert[g,g']\rvert\le C\lvert g\rvert\lvert g'\rvert$ near $(1,1)$ with a constant $C$.
Hence there is $r>0$ such that the set $U=\{\lvert g\rvert\le r\}$ is a compact neighborhood of $1$ in the domain of the chart, and
\begin{equation}\label{eq:commutator-bound}
\lvert[g,g']\rvert\le\tfrac12\lvert g'\rvert\qquad\text{for }g,g'\in U.
\end{equation}
We choose $r$ so small that also $\operatorname{tr}p(g)\ne0$ for all $g\in U$.

\emph{Step 3 (choice of two elements).}
Let $U_0$ be a neighborhood of $1$ in $\mathrm{SL}(2,\C)$ that condition \ref{it:commutators-automorphisms} gives for $U$.
We may assume that $U_0$ is open.
By Step 1, there is $A\in\Lambda\cap U_0$ with $A\ne\pm1$, and there is $B\in\Lambda\cap U_0$ with $AB\ne BA$, because the matrices that commute with $A$ form a proper Zariski closed subset of $\mathrm{SL}(2,\C)$.
Let $g_1,g_2\in\Gamma$ with $p(g_1)=A$ and $p(g_2)=B$.
Let $\delta$ be the automorphism that condition \ref{it:commutators-automorphisms} gives for $g_1$ and $g_2$.
The group $\delta(\Gamma)$ has the same image $\Lambda$ under $p$, and it is discrete if and only if $\Gamma$ is.
So we may replace $\Gamma$ by $\delta(\Gamma)$ and assume that $g_1,g_2\in U$.

\emph{Step 4 (iterated commutators).}
Put $g^{(0)}=g_2$ and $g^{(j+1)}=[g_1,g^{(j)}]$ for $j\ge0$.
By \eqref{eq:commutator-bound} and induction, $g^{(j)}\in U$ and $\lvert g^{(j)}\rvert\le2^{-j}r$, so $g^{(j)}\to1$.
Let $B_j=p(g^{(j)})$, so that $B_0=B$, $B_{j+1}=[A,B_j]$ and $\operatorname{tr}B_j\ne0$.
We show by induction that $B_j$ does not commute with $A$.
This holds for $j=0$.

The powers of $A$ are bounded, because $\Lambda$ is relatively compact.
So $A$ is diagonalizable.
As $A\ne\pm1$ and $\det A=1$, it has two different eigenvalues, and hence exactly two eigenlines in $\C^2$.
Suppose that $B_{j+1}=A\,B_jA^{-1}B_j^{-1}$ commutes with $A$.
Then $B_jA^{-1}B_j^{-1}$ commutes with $A$, so it has the same two eigenlines as $A$.
These are also the images under $B_j$ of the eigenlines of $A$, so $B_j$ permutes the two eigenlines.
If $B_j$ interchanges them, then $\operatorname{tr}B_j=0$, a contradiction.
Otherwise, $B_j$ is diagonal in a basis of eigenvectors of $A$ and commutes with $A$.
This contradicts the induction hypothesis, so $B_{j+1}$ does not commute with $A$.

Hence $g^{(j)}\ne1$ for all $j$.
As $g^{(j)}\in\Gamma$ and $g^{(j)}\to1$, the group $\Gamma$ is not discrete.
\end{proof}

In \cref{lem:loxodromic-discrete}, the group $\Gamma$ is discrete in $\mathbf{S}$, but its image in $\mathrm{SL}(2,\C)$ need not be discrete.
Part \ref{it:loxodromic-line} is used in \cref{sec:real-groups}.

\begin{lemma}\label{lem:loxodromic-discrete}
Let $\mathbf{S}$ be one of the following two Lie groups with the given projection to $\mathrm{SL}(2,\C)$.
\begin{enumerate}
\item\label{it:loxodromic-group} The group $G$ with the projection to the linear part.
\item\label{it:loxodromic-line} The group of the affine maps
\begin{equation}\label{eq:line-group}
(z,w)\mapsto(Az+v,\ w+\lambda(z)+t),\qquad z\in\C^2,\ w\in\C,
\end{equation}
of $\C^2\times\C$ with $A\in\mathrm{SL}(2,\C)$, $v\in\C^2$, a linear form $\lambda$ on $\C^2$ and $t\in\C$, with the projection to $A$.
\end{enumerate}
Let $\Gamma\subset\mathbf{S}$ be a discrete subgroup whose image in $\mathrm{SL}(2,\C)$ is Zariski dense.
Then this image contains a loxodromic matrix.
\end{lemma}

\begin{proof}
By \cref{lem:compact-closure}, it suffices to show that the image of $\Gamma$ is not relatively compact.
By \cref{lem:commutators}, this follows if the projection satisfies condition \ref{it:commutators-automorphisms} of that lemma.

\ref{it:loxodromic-group}
For $\epsilon>0$, the map $\delta_\epsilon(h,u)=(h,\epsilon u)$ is an automorphism of $G$ that preserves the linear parts.
Let $U$ be a neighborhood of $1$ in $G$.
It contains a set $U_0\times U_1$ with neighborhoods $U_0$ of $1$ in $\mathrm{SL}(2,\C)$ and $U_1$ of $0$ in $V$.
If the linear parts of $g_1$ and $g_2$ lie in $U_0$, then $\delta_\epsilon(g_1)$ and $\delta_\epsilon(g_2)$ lie in $U$ for all sufficiently small $\epsilon$.

\ref{it:loxodromic-line}
We write the map \eqref{eq:line-group} as $(A,v,\lambda,t)$.
Conjugation by the linear map $(z,w)\mapsto(\epsilon z,\epsilon^2w)$ is an automorphism $\delta_\epsilon$ of $\mathbf{S}$, and it maps $(A,v,\lambda,t)$ to $(A,\epsilon v,\epsilon\lambda,\epsilon^2t)$.
So it preserves $A$, and the argument of \ref{it:loxodromic-group} applies with $(v,\lambda,t)$ in place of $u$.
\end{proof}

\subsection{Relatively compact and unbounded linear parts}\label{subsec:dense-types}

A Zariski dense subgroup $\Gamma$ of $G$ satisfies hypothesis (H) if $\Gamma_0$ is not relatively compact.
If $\Gamma_0$ is relatively compact, we determine the topological closure of $\Gamma$ in $G$.

\begin{lemma}\label{lem:dense-hypothesis}
Let $\Gamma\subset G$ be a Zariski dense subgroup such that $\Gamma_0$ is not relatively compact in $\mathrm{SL}(2,\C)$.
Then $\Gamma$ satisfies hypothesis \textup{(H)} in case \textup{(N)}.
\end{lemma}

\begin{proof}
The projection $G\to\mathrm{SL}(2,\C)$ is regular and surjective, so $\Gamma_0$ is Zariski dense in $\mathrm{SL}(2,\C)$.
By \cref{lem:dense-invariance}, $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
By \cref{lem:forms}, it remains to find a loxodromic element of $\Gamma$ without fixed point in $V$.

By \cref{lem:compact-closure}, $\Gamma$ contains a loxodromic element $a$.
Suppose that $a$ has a fixed point in $V$.
After a conjugation in $G$, the fixed point is $0$ and $a=(\mathbf{d},0)$ with $\mathbf{d}=\operatorname{diag}(\chi,\chi^{-1})$ and $0<\lvert\chi\rvert<1$.
We regard the elements of $V$ as matrices of trace zero.
If $(h,u)\in G$ has a fixed point $P\in V$, then $u=P-hPh^{-1}$, so $uh=Ph-hP$ and
\begin{equation}\label{eq:trace-fixed-point}
\operatorname{tr}(uh)=0.
\end{equation}
We write $h_{ij}$ and $(uh)_{ij}$ for the entries of $h$ and $uh$.
The condition $h_{22}(uh)_{22}\ne0$ defines a Zariski open subset of $G$, which contains the element $(1,\operatorname{diag}(1,-1))$.
As $\Gamma$ is Zariski dense, some $(h,u)\in\Gamma$ satisfies this condition.
For $n\ge1$, the element $(h,u)a^n=(h\mathbf{d}^n,u)$ of $\Gamma$ satisfies
\begin{align*}
\operatorname{tr}(h\mathbf{d}^n)&=\chi^nh_{11}+\chi^{-n}h_{22},\\
\operatorname{tr}(uh\mathbf{d}^n)&=\chi^n(uh)_{11}+\chi^{-n}(uh)_{22}.
\end{align*}
Both numbers tend to $\infty$ in modulus for $n\to\infty$.
If the first one has modulus greater than $2$, the element is loxodromic.
If the second one is not zero, the element has no fixed point in $V$ by \eqref{eq:trace-fixed-point}.
So $(h,u)a^n$ has both properties for large $n$.
\end{proof}

\begin{lemma}\label{lem:closure}
Let $\Gamma\subset G$ be a Zariski dense subgroup such that $\Gamma_0$ is relatively compact in $\mathrm{SL}(2,\C)$.
Then $\Gamma$ is conjugate in $G$ to a subgroup with topological closure $\mathrm{SU}(2)\ltimes E$, where $E\subset V$ is a real linear subspace that is invariant under $\mathrm{SU}(2)$.
Either $E=V$, or $E$ is a real form of $V$.
\end{lemma}

\begin{proof}
We determine the topological closure of $\Gamma_0$, and then the group $E$ of the translations in the topological closure of $\Gamma$.
By \cref{lem:commutators}, the image of this closure in $\mathrm{SU}(2)\ltimes(V/E)$ is not discrete.
This implies that the image is compact and has a fixed point in $V/E$, which we move to $0$.

As $\Gamma$ is Zariski dense in $G$, $\Gamma_0$ is Zariski dense in $\mathrm{SL}(2,\C)$.
So a complex subspace of $V=\mathfrak{sl}(2,\C)$ that is invariant under $\Gamma_0$ is $0$ or $V$ by \cref{lem:dense-invariance}.

\emph{Step 1 (the topological closure of $\Gamma_0$).}
The topological closure of $\Gamma_0$ is a compact group, so it preserves a positive definite Hermitian form on $\C^2$.
After a conjugation in $G$, it is a closed subgroup of $\mathrm{SU}(2)$.
It is infinite, because $\Gamma_0$ is Zariski dense, so its Lie algebra $\mathfrak{k}\subset\mathfrak{su}(2)$ is not $0$.
The complex span of $\mathfrak{k}$ in $\mathfrak{sl}(2,\C)$ is invariant under $\Gamma_0$, so it is $\mathfrak{sl}(2,\C)$.
Hence $\mathfrak{k}$ has real dimension three, and $\mathfrak{k}=\mathfrak{su}(2)$.
As $\mathrm{SU}(2)$ is connected, the topological closure of $\Gamma_0$ is $\mathrm{SU}(2)$.
In particular, a vector of $V$ that is fixed by $\mathrm{SU}(2)$ is $0$, because it spans a complex subspace that is invariant under $\Gamma_0$.

\emph{Step 2 (the translations in the topological closure of $\Gamma$).}
Let $\mathbf{M}$ be the topological closure of $\Gamma$ in $G$.
It lies in the closed subgroup $\mathrm{SU}(2)\ltimes V$.
Let $E\subset V$ be the closed additive group of all $u$ with $(1,u)\in\mathbf{M}$.
For $(k,u)\in\mathbf{M}$ and $v\in E$, we have $(k,u)(1,v)(k,u)^{-1}=(1,k_*v)$, so $E$ is invariant under $\Gamma_0$.
As $E$ is closed, it is invariant under $\mathrm{SU}(2)$.

We show that $E$ is a real linear subspace.
The identity component $E^0$ of the closed subgroup $E$ of $V$ is a real linear subspace.
Let $v\in E$.
The set of all $k_*v-v$ with $k\in\mathrm{SU}(2)$ is connected, lies in $E$ and contains $0$, so it lies in $E^0$.
The mean of $k_*v$ over $\mathrm{SU}(2)$ with respect to the Haar measure is fixed by $\mathrm{SU}(2)$, so it is $0$.
Hence the mean of $k_*v-v$ is $-v$, and $v\in E^0$.
So $E=E^0$.

\emph{Step 3 (the quotient by $E$).}
The group $E$ is normal in $\mathrm{SU}(2)\ltimes V$, and the quotient is the real Lie group $\mathbf{S}=\mathrm{SU}(2)\ltimes(V/E)$.
Let $\mathbf{M}'\subset\mathbf{S}$ be the image of $\mathbf{M}$.
It is closed, because $\mathbf{M}$ is closed and contains $E$.
Let $p\colon\mathbf{S}\to\mathrm{SU}(2)$ be the projection.
If $(1,u+E)\in\mathbf{M}'$, then $(1,u)\in\mathbf{M}$ and $u\in E$.
So the restriction of $p$ to $\mathbf{M}'$ is injective.
Its image contains $\Gamma_0$, so it is dense in $\mathrm{SU}(2)$ and Zariski dense in $\mathrm{SL}(2,\C)$.

We claim that $\mathbf{M}'$ is not discrete.
Here the translations lie in the real vector space $V/E$, on which $\mathrm{SU}(2)$ acts by real linear maps.
The maps $(k,w)\mapsto(k,\epsilon w)$ with $\epsilon>0$ are automorphisms of the Lie group $\mathbf{S}$ and commute with the projection to $\mathrm{SU}(2)$.
As in the proof of \cref{lem:loxodromic-discrete}\ref{it:loxodromic-group}, it follows that $p$, regarded as a homomorphism to $\mathrm{SL}(2,\C)$, satisfies condition \ref{it:commutators-automorphisms} of \cref{lem:commutators}.
The group $p(\mathbf{M}')$ is relatively compact and Zariski dense in $\mathrm{SL}(2,\C)$.
So \cref{lem:commutators}, applied to $\mathbf{M}'\subset\mathbf{S}$, proves the claim.

Hence the closed subgroup $\mathbf{M}'$ of $\mathbf{S}$ is a Lie group with a Lie algebra $\mathfrak{m}\ne0$.
As $p$ is injective on $\mathbf{M}'$, its derivative is injective on $\mathfrak{m}$.
The image of $\mathfrak{m}$ in $\mathfrak{su}(2)$ is invariant under conjugation by the dense subgroup $p(\mathbf{M}')$ of $\mathrm{SU}(2)$, so it is an ideal.
As $\mathfrak{su}(2)$ is simple, the image is $\mathfrak{su}(2)$.
So $p$ maps $\mathbf{M}'$ homeomorphically onto an open subgroup of the connected group $\mathrm{SU}(2)$, which is $\mathrm{SU}(2)$.
Hence $\mathbf{M}'$ is compact.

\emph{Step 4 (a fixed point in $V/E$).}
The compact group $\mathbf{M}'$ acts on $V/E$ by real affine maps.
The mean of an orbit with respect to the Haar measure is a fixed point.
After a conjugation of $\Gamma$ by a translation of $V$, which does not change $E$, this fixed point is $0$.
Then every $(k,u)\in\mathbf{M}$ satisfies $u\in E$.
Since $p(\mathbf{M}')=\mathrm{SU}(2)$, every $k\in\mathrm{SU}(2)$ is the linear part of some $(k,u)\in\mathbf{M}$, and $(k,0)=(1,-u)(k,u)\in\mathbf{M}$.
Hence $\mathbf{M}=\mathrm{SU}(2)\ltimes E$.

\emph{Step 5 (the subspace $E$).}
If $E=0$, then $\Gamma$ is contained in $\mathrm{SL}(2,\C)\times\{0\}$, which is a proper Zariski closed subset of $G$, a contradiction.
So $E\ne0$.
The complex subspaces $E+iE$ and $E\cap iE$ of $V$ are invariant under $\mathrm{SU}(2)$, so each of them is $0$ or $V$.
Hence $E+iE=V$.
If $E\cap iE=V$, then $E=V$.
If $E\cap iE=0$, then $E$ is a real form.
\end{proof}

\subsection{Finite-dimensional spaces of functions}\label{subsec:finite-functions}

We prove that, for a Zariski dense subgroup $\Gamma\subset G$, every $\Gamma$-finite holomorphic function on $V$ is a polynomial.
As in \cref{subsec:equivariant-maps}, we write $\partial_v$ for the derivative in the direction $v\in V$.

\begin{lemma}\label{lem:degrees}
Let $U$ be a vector space of finite dimension of polynomials on $V$ that is invariant under all translations of $V$.
If $U$ contains a polynomial of degree $e$, then it contains a polynomial of degree $j$ for every integer $j$ with $0\le j\le e$.
\end{lemma}

\begin{proof}
As $U$ has finite dimension, it is also invariant under the derivatives $\partial_v$ with $v\in V$.
Let $f\in U$ have degree $e$ and the homogeneous component $f_e$ of degree $e$, and choose $v\in V$ with $f_e(v)\ne0$.
For $0\le j\le e$, the homogeneous component of $\partial_v^jf$ of degree $e-j$ is $\partial_v^jf_e$, and its value at $v$ is $\frac{e!}{(e-j)!}f_e(v)\ne0$.
So $\partial_v^jf\in U$ has degree $e-j$.
\end{proof}

\begin{lemma}\label{lem:finite-polynomial}
Let $\Gamma\subset G$ be a Zariski dense subgroup.
Let $U\ne0$ be a vector space of finite dimension of holomorphic functions on $V$ with $f\circ\gamma\in U$ for all $f\in U$ and $\gamma\in\Gamma$.
Then $U$ consists of polynomials of degree at most $\dim U-1$, and $f\circ g\in U$ for all $f\in U$ and $g\in G$.
If $U$ contains a nonconstant function, then it contains all affine functions on $V$, so $\dim U\ge4$.
\end{lemma}

\begin{proof}
The assertions do not change if $\Gamma$ is replaced by a conjugate in $G$ and $U$ by its composition with the corresponding affine map.

\emph{Step 1 (the elements of $U$ are polynomials).}
If $\Gamma_0$ is not relatively compact, then $\Gamma$ satisfies hypothesis (H) by \cref{lem:dense-hypothesis}.
The elements of $U$ are $\Gamma$-finite, so they are components of equivariant maps, and these are polynomial maps by \cref{thm:group}\ref{it:group-equivariant}.

Suppose that $\Gamma_0$ is relatively compact.
By \cref{lem:closure}, we may assume that the topological closure of $\Gamma$ in $G$ is $\mathrm{SU}(2)\ltimes E$ with $E+iE=V$.
If $\gamma_n\in\Gamma$ converge to $g\in G$, then $f\circ\gamma_n\to f\circ g$ locally uniformly on $V$ for all $f\in U$.
A subspace of finite dimension is closed in the space of holomorphic functions on $V$ with this convergence.
So $f\circ g\in U$ for all $f\in U$ and $g\in\mathrm{SU}(2)\ltimes E$.
In particular, $U$ is invariant under the translations by the vectors of $E$, and hence under the derivatives $\partial_e$ with $e\in E$.
For holomorphic functions, $\partial_{e+ie'}=\partial_e+i\partial_{e'}$.
Since $E+iE=V$, the space $U$ is invariant under $\partial_v$ for all $v\in V$.

The operators $\partial_v$ on $U$ commute and depend linearly on $v$.
So $U$ is the direct sum of joint generalized eigenspaces $U_\vartheta\ne0$, where $\vartheta$ runs through a finite set $\Theta_U$ of linear forms on $V$ and $\vartheta(v)$ is the eigenvalue of $\partial_v$ on $U_\vartheta$.
For $k\in\mathrm{SU}(2)$ and $f\in U$, we have $\partial_v(f\circ k)=(\partial_{k_*v}f)\circ k$.
So $f\mapsto f\circ k$ maps $U_\vartheta$ into the joint generalized eigenspace of the linear form $\vartheta\circ k_*$, which is therefore in $\Theta_U$.
The map $k\mapsto\vartheta\circ k_*$ from the connected group $\mathrm{SU}(2)$ to the finite set $\Theta_U$ is continuous, so it is constant, and $\vartheta\circ k_*=\vartheta$ for all $k$.
The kernel of $\vartheta$ is then a complex subspace of $V$ that is invariant under $\mathrm{SU}(2)$ and hence under its Zariski dense subgroup $\Gamma_0$.
It is not $0$, because $\dim V=3$, so it is $V$ by \cref{lem:dense-invariance}.
Hence $\vartheta=0$.

So $\partial_v$ is nilpotent on $U$ for every $v\in V$, and $\partial_v^{\dim U}=0$ on $U$.
For $f\in U$ and $v\in V$, the function $t\mapsto f(tv)$ is therefore a polynomial of degree less than $\dim U$.
So the homogeneous Taylor components of $f$ at $0$ of degree at least $\dim U$ vanish, and $f$ is a polynomial.

\emph{Step 2 (invariance under $G$).}
Let $m$ be the largest degree of an element of $U$, which exists by Step 1.
Then $U$ is contained in the space of polynomials of degree at most $m$ on $V$.
The group $G$ acts on this space by $f\mapsto f\circ g$, and the matrix entries of this action are regular functions of $g\in G$.
So the elements $g$ with $f\circ g\in U$ for all $f\in U$ form a Zariski closed subset of $G$.
It contains $\Gamma$, so it is $G$.

\emph{Step 3 (the degree and the affine functions).}
By Step 2, $U$ is invariant under all translations of $V$, so it contains polynomials of the degrees $0,\dots,m$ by \cref{lem:degrees}.
They are linearly independent, so $m+1\le\dim U$.

If $m\ge1$, then $U$ contains the constants and a polynomial of degree one.
The homogeneous components of degree one of the polynomials of degree at most one in $U$ form a nonzero subspace of the dual space $V^*$ that is invariant under $\mathrm{SL}(2,\C)$.
As $V^*$ is irreducible, this subspace is $V^*$, so $U$ contains all affine functions on $V$.
\end{proof}

\subsection{Proof of the theorem on Zariski dense subgroups}\label{subsec:proof-dense}

We derive \cref{thm:dense} from \cref{lem:finite-polynomial}, \cref{lem:approximation} and, for part \ref{it:dense-psh}, \cref{lem:dense-hypothesis,lem:closure}.

\begin{proof}[Proof of \cref{thm:dense}]
\ref{it:dense-equivariant}
We may assume that $F\ne0$.
Let $U$ be the space of the functions $l\circ F$ with linear forms $l$ on $W$.
Then $1\le\dim U\le\dim W$, and $l\circ F\circ\gamma=(l\circ\pi(\gamma))\circ F\in U$ for $\gamma\in\Gamma$, where $\pi$ is the given representation.
By \cref{lem:finite-polynomial}, the elements of $U$ are polynomials of degree at most $\dim W-1$.

\ref{it:dense-functions}
By \ref{it:dense-equivariant}, every $\Gamma$-finite holomorphic function on $V$ is a polynomial.
So \cref{lem:approximation} applies, and a left $\Gamma$-invariant holomorphic function on $G$ is a limit of regular functions that are left invariant under the Zariski closure $\overline\Gamma$.
As $\Gamma$ is Zariski dense, $\overline\Gamma=G$.
So these regular functions are constant, and the limit is constant.

\ref{it:dense-psh}
If $\Gamma_0$ is not relatively compact, the assertion follows from \cref{lem:dense-hypothesis} and \cref{thm:psh}.

Suppose that $\Gamma_0$ is relatively compact, and let $\rho$ be a nonconstant $\Gamma$-invariant plurisubharmonic function on $V$.
The existence of such a function and of an invariant translate of a real form are preserved under conjugation of $\Gamma$ in $G$.
So by \cref{lem:closure}, we may assume that $\Gamma$ has the topological closure $\mathbf{M}=\mathrm{SU}(2)\ltimes E$.
We show that $\rho$ is $\mathbf{M}$-invariant.
Let $g\in\mathbf{M}$ be the limit of a sequence $\gamma_n\in\Gamma$, and let $z\in V$.
As $\rho$ is upper semicontinuous, $\rho(gz)\ge\limsup\rho(\gamma_nz)=\rho(z)$.
The same inequality for $g^{-1}$ and the point $gz$ gives $\rho(z)\ge\rho(gz)$.
So $\rho(gz)=\rho(z)$.
In particular, $\rho$ is invariant under the translations by the vectors of $E$.
As $\rho$ is not constant, $E\ne V$.
So $E$ is a real form of $V$, and it is preserved by $\Gamma\subset\mathrm{SU}(2)\ltimes E$.

Conversely, suppose that $\Gamma$ preserves $P+E'$ with $P\in V$ and a real form $E'$ of $V$.
Choose a Hermitian norm on $V$ that is invariant under the topological closure of $\Gamma_0$, which is compact.
Let $\rho(z)$ be the square of the distance from $z$ to $P+E'$ in this norm.
The elements of $\Gamma$ are isometries of $V$ that preserve $P+E'$, so $\rho$ is $\Gamma$-invariant.
It is the square of the norm of a real affine map, so it is convex and continuous, and hence plurisubharmonic.
It is not constant, because it vanishes exactly on $P+E'\ne V$.
\end{proof}

The bound $\dim W-1$ in \cref{thm:dense}\ref{it:dense-equivariant} is not sharp.
For example, if $F$ has degree $1$, then the functions $l\circ F$ with linear forms $l$ on $W$ include all affine functions on $V$ by \cref{lem:finite-polynomial}, so $\dim W\ge4$.

\subsection{Subgroups without finite orbit on the projective line}\label{subsec:homogeneous}

If $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$, then $\Gamma$ is Zariski dense in $G$ if and only if its elements have no common fixed point in $V$ (\cref{lem:zariski}).
We show that this is also equivalent to the statements of \cref{thm:dense} on invariant holomorphic functions.

\begin{corollary}\label{cor:dense-equivalences}
Let $\Gamma\subset G$ be a subgroup such that $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
The following conditions are equivalent.
\begin{enumerate}
\item\label{it:equivalent-fixed-point} The elements of $\Gamma$ have no common fixed point in $V$.
\item\label{it:equivalent-dense} The group $\Gamma$ is Zariski dense in $G$.
\item\label{it:equivalent-group} Every left $\Gamma$-invariant holomorphic function on $G$ is constant.
\item\label{it:equivalent-space} Every $\Gamma$-invariant holomorphic function on $V$ is constant.
\end{enumerate}
If $\Gamma_0$ is not relatively compact in $\mathrm{SL}(2,\C)$, for example if $\Gamma$ is discrete in $G$, they are also equivalent to the following condition.
\begin{enumerate}[resume]
\item\label{it:equivalent-psh} Every $\Gamma$-invariant plurisubharmonic function on $V$ is constant.
\end{enumerate}
\end{corollary}

\begin{proof}
By \cref{lem:zariski}, \ref{it:equivalent-fixed-point} and \ref{it:equivalent-dense} are equivalent, and \ref{it:equivalent-dense} implies \ref{it:equivalent-group} by \cref{thm:dense}\ref{it:dense-functions}.

Suppose that \ref{it:equivalent-group} holds, and let $f$ be a $\Gamma$-invariant holomorphic function on $V$.
The function $g\mapsto f(g(0))$ on $G$ is holomorphic and left $\Gamma$-invariant, so it is constant.
As $G$ acts transitively on $V$, $f$ is constant, and \ref{it:equivalent-space} holds.

If \ref{it:equivalent-fixed-point} fails and $P\in V$ is a common fixed point, then $z\mapsto\Delta(z-P)$ is a nonconstant $\Gamma$-invariant holomorphic function on $V$.
So \ref{it:equivalent-space} implies \ref{it:equivalent-fixed-point}.

By \cref{lem:zariski}, $\Gamma_0$ is Zariski dense in $\mathrm{SL}(2,\C)$.
If $\Gamma$ is discrete in $G$, then $\Gamma_0$ contains a loxodromic matrix by \cref{lem:loxodromic-discrete}\ref{it:loxodromic-group}.
So $\Gamma_0$ is not relatively compact.
If $\Gamma_0$ is not relatively compact, then \ref{it:equivalent-dense} implies \ref{it:equivalent-psh} by \cref{thm:dense}\ref{it:dense-psh}.
Finally, \ref{it:equivalent-psh} implies \ref{it:equivalent-space}, because the real part of a $\Gamma$-invariant holomorphic function is a $\Gamma$-invariant plurisubharmonic function.
\end{proof}

\begin{remark}\label{rem:bounded}
Condition \ref{it:equivalent-psh} does not follow from the other conditions if $\Gamma_0$ is relatively compact.
The space $\mathfrak{su}(2)$ of the skew-Hermitian matrices of trace zero is a real form of $V$, and $\mathrm{SU}(2)$ is a real form of $\mathrm{SL}(2,\C)$.
So the group $\Gamma=\mathrm{SU}(2)\ltimes\mathfrak{su}(2)$ is Zariski dense in $G$.
As $\Gamma_0=\mathrm{SU}(2)$ acts transitively on $\mathbb{P}^1$, it has no finite orbit there, and conditions \ref{it:equivalent-fixed-point} to \ref{it:equivalent-space} hold by \cref{cor:dense-equivalences}.
Let $A^*$ be the conjugate transpose of $A\in V$.
In the norm $\operatorname{tr}(AA^*)^{1/2}$, the squared distance from $A$ to $\mathfrak{su}(2)$ is $\frac14\operatorname{tr}\bigl((A+A^*)^2\bigr)$.
By the proof of \cref{thm:dense}\ref{it:dense-psh}, this function of $A$ is $\Gamma$-invariant and plurisubharmonic, and it is not constant.

In contrast, the group $\mathrm{SU}(2)\ltimes V$ of all $(h,u)$ with $h\in\mathrm{SU}(2)$ and $u\in V$, which is also Zariski dense with relatively compact linear part, contains all translations of $V$.
So every function on $V$ that is invariant under this group is constant.
\end{remark}

\begin{proposition}\label{prop:homogeneous}
Let $\Gamma$ be a discrete subgroup of $G$ such that $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
Then the complex manifold $\Gamma\backslash G$ is not Stein.
\end{proposition}

\begin{proof}
Since $\Gamma$ is discrete, $\Gamma\backslash G$ is a complex manifold and $G\to\Gamma\backslash G$ is a covering.
We use that the holomorphic functions on a Stein manifold separate its points \cite[Definition~2.2.1]{For17}.

If the elements of $\Gamma$ have no common fixed point in $V$, then every holomorphic function on $\Gamma\backslash G$ is constant by \cref{cor:dense-equivalences}.
So $\Gamma\backslash G$ is not Stein.

Suppose that $z\in V$ is a common fixed point.
We show that $\Gamma\backslash G$ contains the image of an elliptic curve under a nonconstant holomorphic map.
By \cref{lem:zariski}, $\Gamma_0$ is Zariski dense in $\mathrm{SL}(2,\C)$, so $\Gamma$ contains a loxodromic element $\gamma$ by \cref{lem:loxodromic-discrete}\ref{it:loxodromic-group}.
Let $h_\gamma$ be the linear part of $\gamma$, and let $\mathbf{T}_\gamma\cong\C^*$ be the maximal torus of $\mathrm{SL}(2,\C)$ that contains $h_\gamma$.
For $\mathbf{d}\in\mathbf{T}_\gamma$, we have $\gamma(\mathbf{d},z)=(h_\gamma\mathbf{d},\gamma z)=(h_\gamma\mathbf{d},z)$.
So the holomorphic map $\mathbf{T}_\gamma\to\Gamma\backslash G$, $\mathbf{d}\mapsto\Gamma(\mathbf{d},z)$, factors through the quotient of $\mathbf{T}_\gamma$ by the group generated by $h_\gamma$.
This is the quotient of $\C^*$ by the multiplication by a number of modulus different from $1$, so it is an elliptic curve.
The map is not constant, because $G\to\Gamma\backslash G$ is a covering and $\mathbf{d}\mapsto(\mathbf{d},z)$ is injective.
Holomorphic functions on $\Gamma\backslash G$ are constant on the image of the compact curve, so they do not separate points, and $\Gamma\backslash G$ is not Stein.
\end{proof}

For example, the group $\mathrm{SL}(2,\Z)$, regarded as a subgroup of $G$, is discrete and fixes $0\in V$.
It has no finite orbit on $\mathbb{P}^1$, because $\infty$ is the only point with a finite orbit under $x\mapsto x+1$, and $0$ is the only one under $x\mapsto x/(x+1)$.
So the second part of the proof applies to this group.

\begin{remark}\label{rem:barth-otte}
If the group $\Gamma$ of \cref{prop:homogeneous} fixes a point of $V$, then, after a conjugation, $\Gamma\backslash\mathrm{SL}(2,\C)$ is a closed submanifold of $\Gamma\backslash G$.
In this case, the proposition also follows from the theorem of Barth and Otte \cite[p.~97]{BO73}, by which every holomorphic function on this submanifold is constant.
\end{remark}
\section{Affine quotients of dimension three}\label{sec:real-groups}

We show that a group of complex affine maps of $\C^3$ that acts freely and properly discontinuously is virtually solvable or, after a linear change of coordinates, is the image of a subgroup of $G$ that satisfies hypothesis (H) (\cref{prop:affine-structure}).
This proves \cref{thm:affine}.
We then treat holomorphic maps and tensor fields on the quotients and, for free non-abelian groups, the first cohomology of flat vector bundles, and we apply the results to the groups of Margulis (\cref{cor:margulis}).

We write $\mathrm{Aff}(\C^m)$ for the group of complex affine maps $z\mapsto Az+v$ of $\C^m$ with $A\in\mathrm{GL}(m,\C)$ and $v\in\C^m$.
We write $L(\gamma)$ for the linear part $A$ of such a map $\gamma$ and $L(\Gamma)$ for the group of the linear parts of a subgroup $\Gamma\subset\mathrm{Aff}(\C^m)$.
Zariski closures of groups of matrices are taken in $\mathrm{GL}(m,\C)$.

\subsection{The structure of the group}\label{subsec:structure}

We determine the linear part of a group that acts freely and properly discontinuously on $\C^3$ and is not virtually solvable.
We first show that properly discontinuous groups are discrete.

\begin{lemma}\label{lem:discrete}
Let $\Gamma$ be a subgroup of $G$ that acts properly discontinuously on $V$, or a subgroup of $\mathrm{Aff}(\C^3)$ that acts properly discontinuously on $\C^3$.
Then $\Gamma$ is discrete in $G$ or in $\mathrm{Aff}(\C^3)$, respectively.
\end{lemma}

\begin{proof}
If $\Gamma$ is not discrete, it contains pairwise different elements $g_1,g_2,\dots$ that converge to the identity.
Let $z$ be a point of $V$ or $\C^3$.
Then $g_jz\to z$, so the points $z,g_1z,g_2z,\dots$ form a compact set $K$ with $g_jz\in g_jK\cap K$ for all $j$.
So the action is not properly discontinuous.
\end{proof}

We identify $\C^3$ with $V$ by linear isomorphisms.
Then the group $G_1=\mathrm{SO}(V,\Delta)\ltimes V$ of \cref{subsec:zariski-closures} is a subgroup of $\mathrm{Aff}(\C^3)$, and we take inverse images under the homomorphism $G\to G_1$.

\begin{proposition}\label{prop:affine-structure}
Let $\Gamma\subset\mathrm{Aff}(\C^3)$ be a subgroup that acts freely and properly discontinuously on $\C^3$ and is not virtually solvable.
\begin{enumerate}
\item\label{it:structure-linear} The linear part $L(\Gamma)$ is conjugate in $\mathrm{GL}(3,\C)$ to a Zariski dense subgroup of $\mathrm{SO}(3,\C)$.
\item\label{it:structure-hypothesis} Let $\C^3$ be identified with $V$ by a linear isomorphism such that $L(\Gamma)\subset\mathrm{SO}(V,\Delta)$. Then $L(\Gamma)$ is Zariski dense in $\mathrm{SO}(V,\Delta)$, and the inverse image of $\Gamma$ in $G$ satisfies hypothesis \textup{(H)} in case \textup{(N)}.
\end{enumerate}
\end{proposition}

By part \ref{it:structure-linear}, an identification as in part \ref{it:structure-hypothesis} exists, because all nondegenerate quadratic forms on $\C^3$ are equivalent.

\begin{proof}
Steps 1 to 4 show that the linear parts of the commutator subgroup of a subgroup of finite index of $\Gamma$ preserve no plane, because the action is free, and no line, because it is properly discontinuous.
Steps 5 and 6 find a quadratic form that $L(\Gamma)$ preserves, and Step 7 verifies hypothesis (H).

We use the facts on algebraic groups stated in \cref{subsec:zariski-closures}.
Let $\Lambda$ be a group of matrices with connected Zariski closure $\mathbf{H}$, and let $\mathbf{H}'$ be the Zariski closure of the commutator subgroup $[\Lambda,\Lambda]$.
Then
\begin{equation}\label{eq:commutator-closure}
\mathbf{H}'\text{ is connected and contains }[\mathbf{H},\mathbf{H}].
\end{equation}
Indeed, let $C_k$ be the set of the products of $k$ commutators of elements of $\mathbf{H}$.
It is the image of the irreducible variety $\mathbf{H}^{2k}$ under a regular map, and $\Lambda^{2k}$ is Zariski dense in $\mathbf{H}^{2k}$.
So the Zariski closure of $C_k$ is irreducible, and it is contained in $\mathbf{H}'$.
These Zariski closures increase with $k$, so they are equal to one irreducible set for all large $k$.
This set contains $[\Lambda,\Lambda]$, so it is $\mathbf{H}'$.

\emph{Step 1 (commutator subgroups).}
The kernel of $L\colon\Gamma\to L(\Gamma)$ consists of translations, so it is abelian.
Hence a subgroup of $\Gamma$ is solvable if its group of linear parts is, and $L(\Gamma)$ is not virtually solvable.

Let $\mathbf{H}$ be the identity component of the Zariski closure of $L(\Gamma)$, and let $\Gamma^\circ$ be the group of all $\gamma\in\Gamma$ with $L(\gamma)\in\mathbf{H}$.
It is a normal subgroup of finite index in $\Gamma$.
The Zariski closure of $L(\Gamma)$ is the union of finitely many translates of the Zariski closure of $L(\Gamma^\circ)$.
So the Zariski closure of $L(\Gamma^\circ)$ is a Zariski closed subgroup of finite index in the connected group $\mathbf{H}$, and it is equal to $\mathbf{H}$.
As $\Gamma^\circ$ has finite index in $\Gamma$, the group $\mathbf{H}$ is not solvable.

Let $\Gamma'=[\Gamma^\circ,\Gamma^\circ]$, $\Gamma''=[\Gamma',\Gamma']$ and $\Gamma'''=[\Gamma'',\Gamma'']$, and let $\mathbf{J}$ be the Zariski closure of $L(\Gamma')$.
By \eqref{eq:commutator-closure}, $\mathbf{J}$ is connected and contains $[\mathbf{H},\mathbf{H}]$, so it is not solvable.
It lies in $\mathrm{SL}(3,\C)$, because commutators have determinant $1$.

\emph{Step 2 (the two-dimensional representation in the reducible case).}
Suppose that $L(\Gamma')$ preserves a plane or a line in $\C^3$.
Let $B$ be this plane, or the quotient of $\C^3$ by this line, so that $\dim B=2$.
Then $\mathbf{J}$ acts on $B$.
We show that
\begin{equation}\label{eq:dense-blocks}
\text{the images of }L(\Gamma'')\text{ and }L(\Gamma''')\text{ in }\mathrm{GL}(B)\text{ are Zariski dense in }\mathrm{SL}(B).
\end{equation}

An element of $\mathbf{J}$ that acts trivially on $B$ also acts trivially on the invariant line or on the quotient by the invariant plane, because its determinant is $1$.
So the kernel of $\mathbf{J}\to\mathrm{GL}(B)$ is abelian.
Hence the image $\mathbf{N}$ of $\mathbf{J}$ in $\mathrm{GL}(B)$ is connected and not solvable, and the same holds for the image of $\mathbf{N}$ in $\mathrm{PGL}(B)$, because scalar matrices commute.
This image has dimension at least three, so it is $\mathrm{PGL}(B)$.
The image of $L(\Gamma')$ is Zariski dense in $\mathbf{N}$.
By \eqref{eq:commutator-closure}, the Zariski closure of the image of $L(\Gamma'')$ contains $[\mathbf{N},\mathbf{N}]$, which maps onto $[\mathrm{PGL}(B),\mathrm{PGL}(B)]=\mathrm{PGL}(B)$.
This Zariski closure lies in $\mathrm{SL}(B)$ and has dimension three, so it is $\mathrm{SL}(B)$.
Since $[\mathrm{SL}(B),\mathrm{SL}(B)]=\mathrm{SL}(B)$, \eqref{eq:commutator-closure} gives the claim for $L(\Gamma''')$.

\emph{Step 3 (there is no invariant plane).}
Suppose that $B$ is an invariant plane.
Then $\Gamma'$ acts on the line $\C^3/B$ by affine maps.
The commutators of affine maps of a line are translations, and translations commute.
So $\Gamma''$ acts on $\C^3/B$ by translations, and $\Gamma'''$ acts trivially.
Hence every element of $\Gamma'''$ maps every plane $z+B$ with $z\in\C^3$ to itself.
By \eqref{eq:dense-blocks}, there is $\gamma\in\Gamma'''$ such that $L(\gamma)$ does not have the eigenvalue $1$ on $B$, because $\det(A-1)$ is not identically $0$ on $\mathrm{SL}(B)$.
So $\gamma\ne1$, and $\gamma$ has a fixed point in every plane $z+B$.
This contradicts the assumption that $\Gamma$ acts freely.

\emph{Step 4 (there is no invariant line).}
Suppose that $L(\Gamma')$ preserves a line.
We choose linear coordinates $(z,w)\in\C^2\times\C$ of $\C^3$ such that this line is $\{0\}\times\C$.
Then $z$ is the coordinate on the quotient $B=\C^2$ of $\C^3$ by the line.
Commutators of elements of $\Gamma'$ act trivially on the line and have determinant $1$.
So every $\gamma\in\Gamma''$ belongs to the group \eqref{eq:line-group}, and we write $\gamma_B$ for the affine map of $B$ that it induces.
Then
\[
\gamma(z,w)=\bigl(\gamma_B(z),\ w+f_\gamma(z)\bigr),\qquad \gamma_B(z)=A_\gamma z+v_\gamma,\qquad f_\gamma(z)=\lambda_\gamma(z)+t_\gamma,
\]
with $A_\gamma\in\mathrm{SL}(2,\C)$, $v_\gamma\in\C^2$, a linear form $\lambda_\gamma$ on $\C^2$ and $t_\gamma\in\C$.
The matrices $A_\gamma$ form a Zariski dense subgroup of $\mathrm{SL}(2,\C)$ by \eqref{eq:dense-blocks}, and $\Gamma''$ is discrete in $\mathrm{Aff}(\C^3)$, and hence in the closed subgroup of the maps \eqref{eq:line-group}, by \cref{lem:discrete}.
So \cref{lem:loxodromic-discrete}\ref{it:loxodromic-line} gives $a\in\Gamma''$ such that $A_a$ has an eigenvalue $\chi$ with $0<\lvert\chi\rvert<1$.
Let $\mathcal E\subset\C^2$ be the eigenline of $A_a$ for $\chi$.
The matrices that map $\mathcal E$ to itself form a proper algebraic subgroup of $\mathrm{SL}(2,\C)$.
So there is $b\in\Gamma''$ with $A_b\mathcal E\ne\mathcal E$.
We show that the elements $g_n=a^nba^{-n}$ contradict proper discontinuity.

The map $a_B$ has a fixed point $p$, because $1$ is not an eigenvalue of $A_a$.
The lines $p+\mathcal E$ and $b_B^{-1}(p+\mathcal E)$ have the different directions $\mathcal E$ and $A_b^{-1}\mathcal E$, so they meet in a point $y$.
Since $y$ and $b_B(y)$ lie on $p+\mathcal E$, we have for $j\ge0$
\begin{equation}\label{eq:contraction}
a_B^j(y)=p+\chi^j(y-p),\qquad a_B^j(b_B(y))=p+\chi^j(b_B(y)-p).
\end{equation}
By induction on $n$, $a^n(z,w)=\bigl(a_B^n(z),\,w+\sum_{j=0}^{n-1}f_a(a_B^j(z))\bigr)$.
Hence $a^{-n}$ maps $(a_B^n(y),0)$ to $\bigl(y,-\sum_{j=0}^{n-1}f_a(a_B^j(y))\bigr)$, and we obtain
\begin{equation}\label{eq:conjugates}
g_n(a_B^n(y),0)=\Bigl(a_B^n(b_B(y)),\ f_b(y)+\sum_{j=0}^{n-1}\chi^j\lambda_a(b_B(y)-y)\Bigr),
\end{equation}
because $f_a(a_B^j(b_B(y)))-f_a(a_B^j(y))=\chi^j\lambda_a(b_B(y)-y)$ by \eqref{eq:contraction}.
For $n\to\infty$, the points $(a_B^n(y),0)$ converge to $(p,0)$, and their images \eqref{eq:conjugates} converge, because the geometric series converges.
So there is a compact set $K\subset\C^3$ that contains all these points and their images, and $g_nK\cap K\ne\emptyset$ for all $n$.
The elements $g_n$ are pairwise different.
Indeed, if $g_n=g_m$ with $n>m$, then $b$ commutes with $a^{n-m}$.
So $A_b$ maps the eigenline $\mathcal E$ of $A_a^{n-m}$ for the eigenvalue $\chi^{n-m}$ to itself, contrary to the choice of $b$.
Hence the action of $\Gamma$ is not properly discontinuous, a contradiction.

\emph{Step 5 (an invariant quadratic form).}
By Steps 3 and 4, the representation of $\Gamma'$ on $\C^3$ by $L$ is irreducible.
Every matrix in $L(\Gamma)$ has the eigenvalue $1$.
Indeed, if $1$ is not an eigenvalue of $L(\gamma)$, then $\gamma\ne1$ and $\gamma$ has a fixed point, but $\Gamma$ acts freely.
For $A\in L(\Gamma')$, we also have $\det A=1$, so the eigenvalues of $A$ are $1,t,t^{-1}$ with some $t\in\C^*$.
Hence $\operatorname{tr}A=\operatorname{tr}A^{-1}$.
So the irreducible representations $\gamma\mapsto L(\gamma)$ and $\gamma\mapsto(L(\gamma)^{-1})^{\mathsf T}$ of $\Gamma'$ have the same character.
The characters of pairwise non-isomorphic irreducible representations of finite dimension of a complex algebra are linearly independent \cite[Theorem~2.17]{EGH}.
We apply this to the group ring $\C[\Gamma']$ and conclude that the two representations are isomorphic.
Hence there is an invertible matrix $Q$ with
\begin{equation}\label{eq:invariant-form}
A^{\mathsf T}QA=Q\qquad\text{for all }A\in L(\Gamma').
\end{equation}
By Schur's lemma, $Q$ is unique up to a factor.
The transpose $Q^{\mathsf T}$ also satisfies \eqref{eq:invariant-form}, so $Q^{\mathsf T}=\epsilon Q$ with $\epsilon=\pm1$.
The determinants give $\epsilon^3=1$, so $Q$ is symmetric.
Let $\mathrm{SO}(Q)$ be the group of the matrices of determinant $1$ that satisfy the equation in \eqref{eq:invariant-form}.
It is connected of dimension three and contains $\mathbf{J}$.
Since $\mathbf{J}$ is connected and not solvable, its dimension is at least three, so $\mathbf{J}=\mathrm{SO}(Q)$.

\emph{Step 6 (the linear part of $\Gamma$).}
We show that $L(\Gamma)\subset\mathbf{J}$.
The group $\Gamma^\circ$ is normal in $\Gamma$, and so is its commutator subgroup $\Gamma'$.
Let $A\in L(\Gamma)$.
Then $AL(\Gamma')A^{-1}=L(\Gamma')$, so $A^{\mathsf T}QA$ also satisfies \eqref{eq:invariant-form} in place of $Q$, and it is a multiple of $Q$.
Hence $A=\lambda R$ with $\lambda\in\C^*$ and $R^{\mathsf T}QR=Q$.
Then $\det R=\pm1$, and we choose the sign of $\lambda$ such that $\det R=1$, which is possible because the dimension is odd.
So $R\in\mathbf{J}$.
For every $A'\in L(\Gamma')$, the matrix $AA'\in L(\Gamma)$ has the eigenvalue $1$, so $\det(AA'-1)=0$.
This equation extends to all $A'\in\mathbf{J}$.
For $A'=R^{-1}$, it says that $(\lambda-1)^3=0$.
So $\lambda=1$ and $A\in\mathbf{J}$.

Hence $L(\Gamma)\subset\mathrm{SO}(Q)$, and $L(\Gamma)$ is Zariski dense in $\mathrm{SO}(Q)$ because its subgroup $L(\Gamma')$ is.
A change of coordinates that maps the quadratic form of $Q$ to the standard form gives \ref{it:structure-linear}.

\emph{Step 7 (hypothesis \textup{(H)}).}
Let $\C^3$ be identified with $V$ as in \ref{it:structure-hypothesis}.
By \ref{it:structure-linear}, the Zariski closure of $L(\Gamma)$ has dimension three.
As $\mathrm{SO}(V,\Delta)$ is connected of dimension three, $L(\Gamma)$ is Zariski dense in it.

Let $\widetilde\Gamma_0\subset\mathrm{SL}(2,\C)$ be the group of the linear parts of the inverse image $\widetilde\Gamma$ of $\Gamma$.
Every element of $\Gamma$ is the image of two elements of $\widetilde\Gamma$, which act on $V$ by the same map.
So $\widetilde\Gamma$ acts properly discontinuously on $V$, and it is discrete in $G$ by \cref{lem:discrete}.
The Zariski closure of $\widetilde\Gamma_0$ maps onto $\mathrm{SO}(V,\Delta)$, so it has dimension three and is equal to $\mathrm{SL}(2,\C)$.
By \cref{lem:loxodromic-discrete}\ref{it:loxodromic-group}, there is a loxodromic element $\gamma\in\widetilde\Gamma$.

The group $\widetilde\Gamma$ does not act freely, because it contains $(-1,0)$, which acts trivially on $V$.
But the linear part of $\gamma$ is different from $\pm1$, so $\gamma$ acts on $V$ as an element of $\Gamma$ different from $1$.
It has no fixed point in $V$, because $\Gamma$ acts freely, and $\alpha(\gamma)\ne0$ by \cref{lem:invariant}\ref{it:invariant-fixed-point}.
By \cref{lem:dense-invariance}, $\widetilde\Gamma_0$ has no finite orbit on $\mathbb{P}^1$, and \cref{lem:forms} gives hypothesis (H) in case (N).
\end{proof}

\begin{lemma}\label{lem:inverse-image}
Let $\Gamma\subset G_1$ be a subgroup that acts freely and properly discontinuously on $V$ and is not virtually solvable.
Then its inverse image $\widetilde\Gamma\subset G$ satisfies hypothesis \textup{(H)} in case \textup{(N)}, and it is Zariski dense in $G$.
If $\Gamma$ is free, then $G\to G_1$ maps some subgroup of $G$ isomorphically to $\Gamma$, and every such subgroup has the same two properties.
\end{lemma}

\begin{proof}
The first property of $\widetilde\Gamma$ is \cref{prop:affine-structure}\ref{it:structure-hypothesis}, and the second follows from it by \cref{lem:zariski}.

Let $\Gamma$ be free.
If we choose for each element of a free basis of $\Gamma$ an element of $G$ that $G\to G_1$ maps to it, then the chosen elements generate a subgroup that $G\to G_1$ maps isomorphically to $\Gamma$.
Let $\Gamma^*\subset G$ be any subgroup that $G\to G_1$ maps isomorphically to $\Gamma$.
Then $\widetilde\Gamma$ consists of the elements of $\Gamma^*$ and their products with $(-1,0)$.
Multiplication by $(-1,0)$ only changes the sign of the linear part, so it preserves the loxodromic elements and the actions on $V$ and on $\mathbb{P}^1$.
So $\Gamma^*$ satisfies hypothesis (H) in case (N), because $\widetilde\Gamma$ does, and it is Zariski dense in $G$ by \cref{lem:zariski}.
\end{proof}

\subsection{Proof of the theorem on affine quotients}\label{subsec:proof-affine}

We prove \cref{thm:affine}, and we show that in dimensions one and two every group of affine maps that acts freely is virtually solvable.

\begin{proof}[Proof of \cref{thm:affine}]
Suppose that $\Gamma$ is not virtually solvable.
We identify $\C^3$ with $V$ as in \cref{prop:affine-structure}\ref{it:structure-hypothesis}, so that $\Gamma\subset G_1$ and the inverse image of $\Gamma$ in $G$ satisfies hypothesis (H).
By \cref{cor:orthogonal}\ref{it:orthogonal-psh}, every plurisubharmonic function on $X$ is constant, and $X$ is not Stein.
\end{proof}

\begin{remark}\label{rem:low-dimensions}
In dimensions one and two, every group $\Gamma$ of complex affine maps that acts freely is virtually solvable.
The group $\mathrm{Aff}(\C)$ is solvable.
Suppose that $\Gamma\subset\mathrm{Aff}(\C^2)$ acts freely and is not virtually solvable.
As in Step 1 of the proof of \cref{prop:affine-structure}, a subgroup $\Gamma'\subset\Gamma$ has linear parts whose Zariski closure is connected, not solvable and contained in $\mathrm{SL}(2,\C)$, so it is $\mathrm{SL}(2,\C)$.
As in Step 5, all linear parts have the eigenvalue $1$, so $\det(A-1)=0$ for all $A\in\mathrm{SL}(2,\C)$, a contradiction.
\end{remark}

\subsection{Holomorphic maps and tensor fields}\label{subsec:maps}

Let $\Gamma$ be as in \cref{thm:affine} and not virtually solvable.
We show that every nonconstant holomorphic map from $\C^3/\Gamma$ to an affine quotient of dimension at most three is induced by an affine map, and that the holomorphic tensor fields on $\C^3/\Gamma$ lift to constant tensors on $\C^3$.

\begin{corollary}\label{cor:maps}
Let $\Gamma\subset\mathrm{Aff}(\C^3)$ act freely and properly discontinuously on $\C^3$, and suppose that $\Gamma$ is not virtually solvable.
Let $m\le3$, and let $\Lambda\subset\mathrm{Aff}(\C^m)$ act freely and properly discontinuously on $\C^m$.
If there is a nonconstant holomorphic map $\C^3/\Gamma\to\C^m/\Lambda$, then $m=3$, and every such map is a covering that lifts to an invertible affine map $\C^3\to\C^3$.
\end{corollary}

\begin{proof}
We identify $\C^3$ with $V$ as in \cref{prop:affine-structure}\ref{it:structure-hypothesis}, so that $\Gamma\subset G_1$.
Then the inverse image $\widetilde\Gamma\subset G$ is Zariski dense in $G$ by \cref{lem:inverse-image}.
As $V$ is simply connected, a nonconstant holomorphic map $V/\Gamma\to\C^m/\Lambda$ lifts to a holomorphic map $F=(F_1,\dots,F_m)\colon V\to\C^m$.
For $\gamma\in\Gamma$, the maps $F\circ\gamma$ and $F$ lift the same map, so there is $\theta(\gamma)\in\Lambda$ with $F\circ\gamma=\theta(\gamma)\circ F$.
As $\theta(\gamma)$ is affine, the span $U$ of the functions $1,F_1,\dots,F_m$ satisfies the assumption of \cref{lem:finite-polynomial} for $\widetilde\Gamma$.
So $U$ consists of polynomials, and $f\circ g\in U$ for all $f\in U$ and $g\in G$.

Since $F$ is not constant, $U$ contains all affine functions on $V$ by \cref{lem:finite-polynomial}.
They form a space of dimension four, and $\dim U\le m+1\le4$.
So $m=3$, and $1,F_1,F_2,F_3$ is a basis of the space of affine functions.
Hence $F$ is an affine map with invertible linear part.
The group $F\Gamma F^{-1}$ is contained in $\Lambda$, and the given map is the composition of the biholomorphic map $V/\Gamma\to\C^3/F\Gamma F^{-1}$ with the covering $\C^3/F\Gamma F^{-1}\to\C^3/\Lambda$.
\end{proof}

\Cref{cor:maps} fails for $m=4$.
Indeed, let $\Gamma$ be as there, with $\C^3$ identified with $V$ such that $\Gamma\subset G_1$, and let $\gamma\in\Gamma$ act on $V\times\C$ by $(z,t)\mapsto(\gamma z,\,t+\Delta(\gamma z)-\Delta(z))$.
These maps are affine, because $\Delta(\gamma z)-\Delta(z)$ has degree at most one in $z$, and the action is free and properly discontinuous, because the action on $V$ is.
The map $z\mapsto(z,\Delta(z))$ is equivariant, so it induces a holomorphic map $V/\Gamma\to(V\times\C)/\Gamma$, whose lifts are not affine.

\begin{corollary}\label{cor:tensors}
Let $\Gamma\subset G_1=\mathrm{SO}(3,\C)\ltimes\C^3$ act freely and properly discontinuously on $\C^3$, suppose that $\Gamma$ is not virtually solvable, and let $X=\C^3/\Gamma$.
Let $p,q\ge0$, and let $T$ be a holomorphic section of $T_X^{\otimes p}\otimes(T_X^*)^{\otimes q}$, where $T_X$ is the holomorphic tangent bundle.
Then the pullback of $T$ to $\C^3$ is a constant tensor that is invariant under $\mathrm{SO}(3,\C)$.
In particular, every holomorphic vector field and every holomorphic one-form on $X$ is $0$.
\end{corollary}

By \cref{prop:affine-structure}\ref{it:structure-linear}, every group that satisfies the other assumptions lies in $G_1$ after a linear change of coordinates.

\begin{proof}
We identify $\C^3$ with $V$ such that $\mathrm{SO}(3,\C)$ becomes $\mathrm{SO}(V,\Delta)$.
Then the inverse image $\widetilde\Gamma\subset G$ is Zariski dense in $G$ by \cref{lem:inverse-image}.
Let $\pi_{p,q}$ be the representation of $\mathrm{SL}(2,\C)$ on $W=V^{\otimes p}\otimes(V^*)^{\otimes q}$, which is algebraic.
The pullback of $T$ is a holomorphic map $\hat T\colon V\to W$ with
\begin{equation}\label{eq:tensor}
\hat T(\gamma z)=\pi_{p,q}(h_\gamma)\hat T(z)
\end{equation}
for all $z\in V$ and all $\gamma\in\widetilde\Gamma$, where $h_\gamma$ is the linear part of $\gamma$.
By \cref{thm:dense}\ref{it:dense-equivariant}, $\hat T$ is a polynomial map.
So for fixed $z$ both sides of \eqref{eq:tensor} are regular functions of $\gamma\in G$, and \eqref{eq:tensor} holds for all $\gamma\in G$.
For translations, it says that $\hat T$ is constant, and for $\gamma\in\mathrm{SL}(2,\C)$ it says that this constant is invariant.
The irreducible representations $V$ and $V^*$ have no nonzero invariant vector, which gives the last statement.
\end{proof}

Conversely, every tensor on $\C^3$ that is constant and invariant under $\mathrm{SO}(3,\C)$ defines a holomorphic tensor field on $X$.
Examples are the invariant quadratic form and the volume form.

\subsection{Cohomology}\label{subsec:cohomology}

We show that $H^1$ of every flat holomorphic vector bundle of positive rank on $V/\Gamma$ has infinite dimension if $\Gamma$ is a free non-abelian group of affine maps.
We use several times that a free non-abelian group is not virtually solvable, because its subgroups of finite index are free and non-abelian and hence not solvable.

Let $\Gamma$ be a group that acts freely and properly discontinuously on $V$ by biholomorphic maps, and let $X=V/\Gamma$.
As $V$ is simply connected, every flat holomorphic vector bundle $E$ on $X$ is of the form $(V\times W)/\Gamma$.
Here $\pi$ is a representation of $\Gamma$ on a complex vector space $W$ of finite dimension, and $\Gamma$ acts on $V\times W$ as in \cref{subsec:equivariant-maps}.
The group $\Gamma$ acts on the space $\cO(V)\otimes W$ of holomorphic maps $f\colon V\to W$ by
\begin{equation}\label{eq:action-on-maps}
\gamma\cdot f=\pi(\gamma)\circ f\circ\gamma^{-1}.
\end{equation}
We write $H^q(X,E)$ for the cohomology of the sheaf of holomorphic sections of $E$.

\begin{lemma}\label{lem:cohomology}
Let $\Gamma$ be a group that acts freely and properly discontinuously on $V$ by biholomorphic maps, let $X=V/\Gamma$, and let $E=(V\times W)/\Gamma$ be a flat holomorphic vector bundle on $X$.
Then $H^q(X,E)\cong H^q(\Gamma,\cO(V)\otimes W)$ for all $q\ge0$.
\end{lemma}

\begin{proof}
The pullback of $E$ to $V$ is the trivial bundle with fiber $W$.
We use the spectral sequence $H^p(\Gamma,H^q(V,\cO)\otimes W)\Rightarrow H^{p+q}(X,E)$ of the covering $V\to X$ \cite[Chapter~V, Theorem~5.3.1, Corollary~3]{Gro57}.
It has only the terms with $q=0$, because $H^q(V,\cO)=0$ for $q\ge1$ by Cartan's Theorem~B \cite[Theorem~2.6.1]{For17}.
\end{proof}

For $d\ge0$, let $\mathrm{Pol}_d$ be the space of polynomials of degree at most $d$ on $V$, and let $N_d=\dim\mathrm{Pol}_d=\binom{d+3}{3}$.

\begin{proposition}\label{prop:flat-cohomology}
Let $\Gamma\subset\mathrm{Aff}(\C^3)$ be a free non-abelian group, not necessarily finitely generated, that acts freely and properly discontinuously on $\C^3$, and let $X=\C^3/\Gamma$.
Then every flat holomorphic vector bundle $E$ of positive rank on $X$ satisfies
\[
\dim H^1(X,E)=\infty\qquad\text{and}\qquad H^j(X,E)=0\quad\text{for }j\ge2.
\]
\end{proposition}

\begin{proof}
We compare the cohomology of $\Gamma$ with values in all holomorphic maps with that in polynomial maps of degree at most $d$, and let $d$ tend to infinity.

We identify $\C^3$ with $V$ as in \cref{prop:affine-structure}\ref{it:structure-hypothesis}, so that $\Gamma\subset G_1$.
Then the inverse image $\widetilde\Gamma\subset G$ is Zariski dense in $G$ by \cref{lem:inverse-image}.
Let $E=(V\times W)/\Gamma$ with the representation $\pi$ of $\Gamma$ on $W$, let $s=\dim W>0$, and put $M=\cO(V)\otimes W$ and $M_d=\mathrm{Pol}_d\otimes W$.
As the elements of $\Gamma$ are affine maps, $M_d$ is a $\Gamma$-invariant subspace of $M$, of dimension $sN_d$.
By \cref{lem:cohomology}, $H^j(X,E)\cong H^j(\Gamma,M)$.
The augmentation ideal of the group ring of a free group is a free module, so $H^j(\Gamma,M)=0$ for $j\ge2$ \cite[Corollary~6.2.7]{Wei94}.

\emph{Step 1 (invariants of the quotient).}
We claim that
\begin{equation}\label{eq:quotient-invariants}
\dim(M/M_d)^\Gamma\le s(N_{d+s}-N_d).
\end{equation}
Let $f\in M$ represent an element of $(M/M_d)^\Gamma$, and let $U\subset\cO(V)$ be the span of $\mathrm{Pol}_d$ and the functions $l\circ f$ with $l\in W^*$.
For $\gamma\in\Gamma$ and $l\in W^*$, \eqref{eq:action-on-maps} gives
\[
l\circ f\circ\gamma^{-1}=l'\circ(\gamma\cdot f)=l'\circ f+l'\circ(\gamma\cdot f-f),\qquad l'=l\circ\pi(\gamma)^{-1},
\]
and the last term is in $\mathrm{Pol}_d$.
So $U$ satisfies the assumption of \cref{lem:finite-polynomial} for $\widetilde\Gamma$.
Hence it consists of polynomials and is invariant under translations.
If $U$ contains a polynomial of degree $e>d$, then it contains polynomials of the degrees $d+1,\dots,e$ by \cref{lem:degrees}.
They are linearly independent modulo $\mathrm{Pol}_d$, so $e-d\le\dim U/\mathrm{Pol}_d\le s$.
Hence $f\in M_{d+s}$, and \eqref{eq:quotient-invariants} follows.

\emph{Step 2 (cocycles).}
A $1$-cocycle of $\Gamma$ with values in $M_d$ is given by arbitrary values on a free basis of $\Gamma$.
This basis has at least two elements.
The cocycles that vanish on all basis elements except two fixed ones form a space of dimension $2sN_d$.
The coboundaries with values in $M_d$ form a space of dimension at most $\dim M_d=sN_d$.
So the classes of these cocycles span a subspace of dimension at least $sN_d$ in $H^1(\Gamma,M_d)$.
By the long exact sequence of $0\to M_d\to M\to M/M_d\to0$, the kernel of $H^1(\Gamma,M_d)\to H^1(\Gamma,M)$ is a quotient of $(M/M_d)^\Gamma$.
Hence \eqref{eq:quotient-invariants} gives
\[
\dim H^1(\Gamma,M)\ge sN_d-s(N_{d+s}-N_d)
\]
for all $d\ge0$.
As $N_d$ is a polynomial of degree three in $d$ with positive leading coefficient and $N_{d+s}-N_d$ is a polynomial of degree two in $d$, the right side tends to infinity with $d$.
\end{proof}

For the trivial line bundle, the part of $H^1(X,\cO)$ that comes from polynomials of degree at most $d$ can be determined exactly.

\begin{corollary}\label{cor:first-cohomology}
Let $\Gamma\subset G$ be a free non-abelian group that acts freely and properly discontinuously on $V$, let $X=V/\Gamma$, and let $d\ge0$.
\begin{enumerate}
\item\label{it:cohomology-kernel} The kernel of the natural map $H^1(\Gamma,\mathrm{Pol}_d)\to H^1(\Gamma,\cO(V))\cong H^1(X,\cO)$ is isomorphic to $(\cO(V)/\mathrm{Pol}_d)^\Gamma$. If $d$ is odd, this space has dimension one and is spanned by the class of $\Delta^{(d+1)/2}$. If $d$ is even, it is $0$.
\item\label{it:cohomology-dimension} If $\Gamma$ has finite rank $r$, then the image of this map has dimension $(r-1)N_d$ if $d$ is odd, and $(r-1)N_d+1$ if $d$ is even.
\end{enumerate}
\end{corollary}

For $d=0$, part \ref{it:cohomology-kernel} says that $\operatorname{Hom}(\Gamma,\C)\to H^1(X,\cO)$ is injective.

\begin{proof}
As $\Gamma$ has no torsion, it does not contain $(-1,0)$, so $G\to G_1$ maps it isomorphically to a free non-abelian group, which acts on $V$ by the same maps and is not virtually solvable.
By \cref{lem:inverse-image}, $\Gamma$ is Zariski dense in $G$.

\ref{it:cohomology-kernel}
By \cref{lem:finite-polynomial} for $U=\C f$, every $\Gamma$-invariant $f\ne0$ in $\cO(V)$ is constant, so $\cO(V)^\Gamma=\C\subset\mathrm{Pol}_d$.
Hence the long exact cohomology sequence of
\[
0\to\mathrm{Pol}_d\to\cO(V)\to\cO(V)/\mathrm{Pol}_d\to0
\]
identifies $(\cO(V)/\mathrm{Pol}_d)^\Gamma$ with the kernel of the map $H^1(\Gamma,\mathrm{Pol}_d)\to H^1(\Gamma,\cO(V))$.
Here $H^1(\Gamma,\cO(V))\cong H^1(X,\cO)$ by \cref{lem:cohomology}.

Let $f\in\cO(V)$ represent an element of this space, so that $f\circ\gamma-f\in\mathrm{Pol}_d$ for all $\gamma\in\Gamma$.
Then $U=\mathrm{Pol}_d+\C f$ satisfies the assumption of \cref{lem:finite-polynomial}.
So $f$ is a polynomial, and its degree is at most $d+1$ by \cref{lem:degrees}, because $\dim U/\mathrm{Pol}_d\le1$.
The condition $f\circ g-f\in\mathrm{Pol}_d$ is algebraic in $g\in G$, and $\Gamma$ is Zariski dense, so it holds for all $g\in G$.
For $g\in\mathrm{SL}(2,\C)$, it says that the homogeneous component $f_{d+1}$ of $f$ of degree $d+1$ is invariant under $\mathrm{SL}(2,\C)$.
Every $z\in V$ with $\Delta(z)\ne0$ has two different roots in $\mathbb{P}^1$, so $z=h_*(tx)$ for some $h\in\mathrm{SL}(2,\C)$ and $t\in\C$ with $t^2=\Delta(z)$.
Hence $f_{d+1}(z)=t^{d+1}f_{d+1}(x)$.
Let $j\in\mathrm{SL}(2,\C)$ have the M\"obius map $x\mapsto-1/x$.
By \eqref{eq:push-forward}, $j_*x=-x$, so $f_{d+1}(x)=(-1)^{d+1}f_{d+1}(x)$.
So $f_{d+1}$ is a multiple of $\Delta^{(d+1)/2}$ if $d$ is odd, and $0$ if $d$ is even, first where $\Delta\ne0$ and then on $V$ by continuity.

Conversely, let $d$ be odd and let $g\in G$.
As $\Delta$ is invariant under the linear part of $g$, the polynomials $\Delta^{(d+1)/2}\circ g$ and $\Delta^{(d+1)/2}$ have the same component of degree $d+1$.
So $\Delta^{(d+1)/2}$ represents a nonzero element of $(\cO(V)/\mathrm{Pol}_d)^\Gamma$.

\ref{it:cohomology-dimension}
A $1$-cocycle of $\Gamma$ with values in $\mathrm{Pol}_d$ is given by arbitrary values on $r$ free generators.
The space of coboundaries is isomorphic to $\mathrm{Pol}_d/\mathrm{Pol}_d^\Gamma$, and $\mathrm{Pol}_d^\Gamma=\C$.
So $\dim H^1(\Gamma,\mathrm{Pol}_d)=(r-1)N_d+1$, and the assertion follows from \ref{it:cohomology-kernel}.
\end{proof}

\subsection{The groups of Margulis}\label{subsec:margulis}

We apply these results to the groups of Margulis.
The space $\mathfrak{sl}(2,\R)\cong\R^3$ is contained in $V$, and $V$ is its complexification.
So $\mathrm{SO}_0(2,1)\cong\mathrm{PSL}(2,\R)$ is a subgroup of $\mathrm{SO}(V,\Delta)$, and $\mathrm{SO}_0(2,1)\ltimes\R^3$ is a subgroup of $G_1$.

\begin{corollary}\label{cor:margulis}
Let $\Gamma\subset\mathrm{SO}_0(2,1)\ltimes\R^3$ be a free non-abelian group that acts properly discontinuously on $\R^3$.
Then $\Gamma$ acts freely and properly discontinuously on $\C^3$, and for $X=\C^3/\Gamma$:
\begin{enumerate}
\item\label{it:margulis-psh} every plurisubharmonic function on $X$ is constant, and $X$ is not Stein;
\item\label{it:margulis-group} every holomorphic function on $\Gamma\backslash(\mathrm{SO}(3,\C)\ltimes\C^3)$ is constant;
\item\label{it:margulis-cohomology} $H^1(X,\cO)$ has infinite dimension.
\end{enumerate}
\end{corollary}

\begin{proof}
The group $\Gamma$ acts freely on $\R^3$, because point stabilizers are finite by proper discontinuity and $\Gamma$ has no torsion.
The map $\C^3\to\R^3$, $z\mapsto\operatorname{Re}z$, is continuous and commutes with the action of $\Gamma$, because the elements of $\Gamma$ are real affine maps.
It maps fixed points to fixed points, and if $\gamma K$ meets $K$ for a compact set $K\subset\C^3$, then $\gamma\operatorname{Re}K$ meets $\operatorname{Re}K$.
Hence $\Gamma$ acts freely and properly discontinuously on $\C^3$.
Since $\Gamma$ is not virtually solvable (\cref{subsec:cohomology}), its inverse image $\widetilde\Gamma$ in $G$ satisfies hypothesis (H) in case (N) by \cref{lem:inverse-image}.

\ref{it:margulis-psh}
This is \cref{thm:affine}.

\ref{it:margulis-group}
By \cref{lem:discrete}, $\Gamma$ is discrete in $\mathrm{Aff}(\C^3)$ and hence in $G_1$.
So \cref{cor:orthogonal}\ref{it:orthogonal-functions} gives the assertion.

\ref{it:margulis-cohomology}
This is \cref{prop:flat-cohomology} for the trivial line bundle.
\end{proof}

\begin{remark}\label{rem:margulis-lift}
By \cref{cor:margulis,lem:inverse-image}, every group $\Gamma$ of Margulis lifts to a subgroup of $G$, and every such lift satisfies hypothesis (H) in case (N).
\end{remark}
\section{Examples and questions}\label{sec:examples}

This section gives examples with and without hypothesis (H), which show that neither condition of the hypothesis can be omitted in \cref{thm:psh,thm:group} (\cref{ex:cyclic,ex:linear}).
It also proves that the groups in case (P) are not discrete and states three open questions.

\subsection{Examples}\label{subsec:examples}

In the examples, $0<\lvert\kappa\rvert<1$, and M\"obius maps stand for matrices in $\mathrm{SL}(2,\C)$ that induce them.

\begin{example}[Cyclic group]\label{ex:cyclic}
Let $\Gamma$ be generated by $a$ with $a(x)=\kappa x$ and $u_a=x$.
Then $\alpha(a)=1$, so condition \ref{it:hyp-loxodromic} of \cref{def:hypothesis} holds, but $\Gamma_0$ preserves $\{0,\infty\}$.
By \eqref{eq:linear-action} and $u_a=x$, $a(q_2,q_1,q_0)=(\kappa^{-1}q_2,q_1+1,\kappa q_0)$.
Fix a logarithm $\log\kappa$.
The functions
\[
q_2e^{q_1\log\kappa},\qquad e^{2\pi iq_1},\qquad q_0e^{-q_1\log\kappa}
\]
are $\Gamma$-invariant and define a locally biholomorphic map from $V$ onto $\C\times\C^*\times\C$.
If two points have the same image, their coordinates $q_1$ differ by an integer $k$, and then $a^k$ maps one point to the other.
So $V/\Gamma$ is biholomorphic to $\C\times\C^*\times\C$, which is a Stein manifold.
The holomorphic function $e^{2\pi iq_1}$ on $V$ is $\Gamma$-invariant and not a polynomial.
Its pullback under the map $G\to V$, $g\mapsto g(0)$, is left $\Gamma$-invariant and not constant.
So the conclusions of \cref{thm:psh,thm:group} fail for $\Gamma$.
\end{example}

\begin{example}[Linear groups]\label{ex:linear}
Let $\Gamma\subset\mathrm{SL}(2,\C)$, so that all translation parts are $0$.
Every element of $\Gamma$ fixes $0\in V$, so condition \ref{it:hyp-loxodromic} of \cref{def:hypothesis} fails, while condition \ref{it:hyp-pairs} holds if $\Gamma_0$ has no finite orbit on $\mathbb{P}^1$.
The holomorphic functions $\Delta$ and $e^\Delta$ on $V$ are $\Gamma$-invariant and not constant, and $e^\Delta$ is not a polynomial.
The function $g\mapsto\Delta(g(0))$ on $G$ is left $\Gamma$-invariant and not constant.
So the conclusions of \cref{thm:psh,thm:group} fail for $\Gamma$.
\end{example}

\begin{example}[Linear parts with a common fixed point]\label{ex:fixed-point}
Let $\Gamma$ be generated by $a$ with $a(x)=\kappa x$, $u_a=x$, and $c$ with $c(x)=x+1$, $u_c=0$.
Then $\alpha(a)=1$.
The group $\Gamma_0$ fixes $\infty$, and $c(0)=1$ is not a fixed point of $a$.
So $\Gamma$ satisfies hypothesis (H) in case (P) by \cref{lem:forms}, and \cref{thm:psh,thm:group} apply to $\Gamma$.
\end{example}

\subsection{Groups in case (P)}\label{subsec:case-p}

No group in case (P) is discrete in $G$.

\begin{proposition}\label{prop:not-discrete}
Let $\Gamma\subset G$ be a subgroup that satisfies hypothesis \textup{(H)} in case \textup{(P)}.
Then $\Gamma$ is not discrete in $G$.
In particular, $\Gamma$ does not act properly discontinuously on $V$.
\end{proposition}

\begin{proof}
We conjugate a commutator by powers of a loxodromic element and obtain different elements of $\Gamma$ that converge in $G$.

Normalize $\Gamma$ as in \cref{lem:normalization}, so that $\Gamma_0$ fixes $\infty$.
Then $a(x)=\kappa x$ and $u_a=x$, and $c(x)=\kappa_cx+b$ with $b\ne0$.
For $s\in\C$, let $\mathbf{n}_s$ be the matrix of \cref{lem:zariski-fixed}, with the M\"obius map $x\mapsto x+s$.
The commutator $w=cac^{-1}a^{-1}$ has the linear part $\mathbf{n}_{b'}$ with $b'=(1-\kappa)b\ne0$.
Let $(u_2,u_1,u_0)$ be its translation part.
Then $w_k=a^kwa^{-k}$ has the linear part $\mathbf{n}_{\kappa^kb'}$ and the translation part $(\kappa^{-k}u_2,\,u_1,\,\kappa^ku_0+k\kappa^kb')$, because $a^{-k}(0)=-kx$ and $(\mathbf{n}_{b'})_*x=x-b'$.

If $u_2=0$, the pairwise different elements $w_k$ converge in $G$ for $k\to+\infty$, so $\Gamma$ is not discrete.

Let $u_2\ne0$.
The linear parts of $w$ and $w_1$ commute, so the commutator of $w$ and $w_1$ is a translation.
Its vector is
\[
\bigl((\mathbf{n}_{b'})_*-1\bigr)(\kappa^{-1}u_2,\,u_1,\,\kappa u_0+\kappa b')-\bigl((\mathbf{n}_{\kappa b'})_*-1\bigr)(u_2,u_1,u_0).
\]
By \eqref{eq:unipotent-action}, this vector is $m_1x+m_0$ with $m_1=-2b'u_2(\kappa^{-1}-\kappa)\ne0$ and some $m_0\in\C$.
The commutator of $w$ and this translation is the translation by the constant $-b'm_1\ne0$.
Conjugation by $a^k$ gives the translations by $-\kappa^kb'm_1$, which are different from $0$ and tend to $0$ for $k\to+\infty$.
So $\Gamma$ is not discrete.

The last statement follows from \cref{lem:discrete}.
\end{proof}

Hence the assumptions of \cref{cor:quotient} can hold only in case (N).

\subsection{Questions}\label{subsec:questions}

We leave three questions open.

\begin{question}\label{q:kaehler}
Let $\Gamma\subset G$ be a free non-abelian subgroup whose elements $(h,u)$ have real $h$ and $u$, and suppose that $\Gamma$ acts properly discontinuously on $\R^3$.
Does the complex manifold $\Gamma\backslash G$ admit a K\"ahler metric?
\end{question}

Gilligan, Miebach and Oeljeklaus \cite[p.~2]{GMO11} consider free groups with two generators that Margulis constructed in $\mathrm{SL}(2,\R)\ltimes\R^3$.
They state that $\Gamma\backslash G$ is not K\"ahler if such a group $\Gamma$ does not act properly discontinuously on $\R^3$, and they call the question difficult if it does.
By \cref{thm:group}\ref{it:group-functions} and \cref{rem:margulis-lift}, all holomorphic functions on $\Gamma\backslash G$ are constant for the groups of \cref{q:kaehler}, but this does not decide the question.

\begin{question}\label{q:representations}
Let $\mathrm{SL}(2,\C)$ act linearly on a complex vector space $W$ of finite dimension, for example on a direct sum of several copies of $V$, and let $\Gamma\subset\mathrm{SL}(2,\C)\ltimes W$ be a subgroup.
Under which conditions on $\Gamma$ is every $\Gamma$-invariant plurisubharmonic function on $W$ constant?
\end{question}

The proof of \cref{thm:psh} does not extend directly, because the curves of \cref{prop:curves} are built from quadratic polynomials.

\begin{question}\label{q:stein-oka}
Is there a Stein Oka manifold with a free non-abelian fundamental group?
\end{question}

Guo, Kusakabe and Wang ask whether every countable CW complex of finite dimension is homotopy equivalent to a Stein Oka manifold \cite[Problem~6.10]{GKW}.
A positive answer, applied to a wedge of two circles, would give such a manifold.
The manifolds $X$ of \cref{cor:margulis} have free fundamental groups and are Oka \cite[Theorem~1]{Rit13}, but they are not Stein.

\end{document}